\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm,top=26mm,bottom=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[nopatch]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,enumitem}
\usepackage{tikz}
\usepackage{comment}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A polynomial-time algorithm for treewidth of planar graphs},
 pdfauthor={Tom C. van der Zanden},pdfsubject={Graph algorithms and tree decompositions},
 pdfkeywords={treewidth, planar graphs, brambles, dynamic programming}}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt,leftmargin=2em}
\newcommand{\topic}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\tikzset{point/.style={circle,fill=black,inner sep=1.65pt},
         face/.style={rectangle,draw,fill=white,inner sep=1.75pt},
         site/.style={circle,draw,thick,fill=white,inner sep=1.85pt}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\DeclareMathOperator{\tw}{tw}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\cc}{cc}
\newcommand{\sites}{\mathcal{S}}
\newcommand{\lastgroup}{B_{\mathrm{f}}}
\newcommand{\perm}{\mathcal P}
\newcommand{\one}{\mathbf 1}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\title{A polynomial-time algorithm for treewidth of planar graphs}
\author{Tom C. van der Zanden\\[4pt]
\small Department of Data Analytics and Digitalisation, School of Business and Economics,\\
\small Maastricht University, Maastricht, The Netherlands}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
We show that the treewidth of a planar graph can be computed in
polynomial time. The algorithm also constructs a tree decomposition of
minimum width. We consider partitions of the edge set of a plane graph.
For a partition into three classes, we have to bound the number of
vertices incident with edges in different classes. We show that it
suffices to consider polynomially many descriptions of cuts of small
order, together with sequences of changes between such cuts. The
intermediate cuts in a sequence may have large order. We give a
dynamic programming algorithm that finds a sequence ending at a cut
of smaller cost, if one exists. A comparison of paths in the plane
dual bounds the number of entries we have to keep.
\end{abstract}

\begingroup\small
\paragraph{AI use.}
The polynomial-time algorithm was found by ChatGPT~6.3 Astra, building on earlier work \cite{vdzone,vdz,VZ} that involved ChatGPT~6.2/6.3 and Claude Fable~5.1/5.2/Opus 5.5. ChatGPT~6.3 was used in persistent mode, and this work consumed several times the weekly limit of the Pro plan.
\par\endgroup


\section{Introduction}\label{sec:intro}

The complexity of determining the treewidth of a planar graph has
been a long-standing open problem (see, e.g.,~\cite{cubic,gktz}).
Let $G=(V(G),E(G))$ be the input graph and let $n=|V(G)|$.
We write $\tw(G)$ for its treewidth. For arbitrary graphs the
corresponding decision problem is
NP-complete, as was shown by Arnborg, Corneil and
Proskurowski~\cite{acp}. It remains NP-complete for cubic
graphs~\cite{cubic}. For each fixed $k$, one can decide in linear
time whether a graph has treewidth at most $k$, and, if so, find a
tree decomposition of width at most $k$~\cite{bod}.

In this paper we give the following result.

\begin{theorem}\label{thm:main}
There is a deterministic algorithm that, given a planar
graph $G$ on $n$ vertices, computes $\tw(G)$ and constructs a tree decomposition of
minimum width in time $n^{O(1)}$.
\end{theorem}

The exponent in the running time is a large constant.

\subsection{Earlier work}

A closely related graph parameter is branchwidth. A branch
decomposition of $G$ is a tree with the edges of the graph as leaves and
with all internal nodes of degree three. Deleting a tree edge
partitions the edges of the graph into two sets. The order of the
tree edge is the number of vertices incident with edges in both sets.
The branchwidth $\operatorname{bw}(G)$ is the minimum, over all such trees, of the maximum
order. For graphs with at least two edges, Robertson and
Seymour~\cite{gm10} showed that
\[
  \operatorname{bw}(G)\le \tw(G)+1
  \le \max\{2,\lfloor 3\operatorname{bw}(G)/2\rfloor\}.
\]
Seymour and Thomas~\cite{ratcatcher} gave a polynomial-time algorithm
for branchwidth on planar graphs. Gu and Tamaki~\cite{gutamaki}
gave an $O(n^3)$-time algorithm for constructing an optimal branch
decomposition. The distinction between bounding the order of a tree
edge and bounding the size of the bag at a tree node will be important
throughout this paper.

An $n$-vertex planar graph has treewidth $O(\sqrt n)$ (see,
e.g.,~\cite{ft}). Together with the algorithm of Arnborg, Corneil
and Proskurowski~\cite{acp}, this gives a running time of
$2^{O(\sqrt n\log n)}$. Another approach uses the dynamic programming
algorithm of Bouchitt\'e and Todinca~\cite{bt} on potential maximal
cliques, i.e., maximal cliques of minimal chordal completions.
For planar graphs, the work of Bouchitt\'e, Mazoit and
Todinca~\cite{bmt}, Mazoit~\cite{mazoit} and Grigoriev, Kobayashi,
Tamaki and van der Zanden~\cite{gktz} relates separators and potential
maximal cliques to curves in a fixed embedding. The last paper gives
a polynomial-delay enumeration algorithm for the potential maximal
cliques of a triconnected planar graph.

Using short descriptions of curves in the radial graph, van der
Zanden~\cite{vdzone,vdz} obtained running times of
$2^{O(\sqrt n\log\log n)}$ and $2^{O(\sqrt n)}$, respectively.
Subsequently, a polynomial-time approximation scheme and an exact
algorithm with running time $2^{O(n^{1/4}\log n)}$ were
given in~\cite{VZ}. We use the representation of a tree decomposition
by a tree of disks, the interpretation of a cut by a bramble, and
the planar self-reduction of~\cite{VZ}. We give the arguments we need
here. In the exact algorithm of~\cite{VZ} a system of linear equations
relates descriptions of cuts. Here we derive statements about sets
of edges by two closure rules and a reachability algorithm.

\subsection{An outline of the algorithm}

We ask whether there is a tree decomposition in which each bag
contains at most $K$ vertices. Suppose first that we are given a
branch decomposition. At an internal node the three branches give a
partition of the edge set into, say, $A$, $B$ and $C$. Write
$\partial_G A$ for the vertices incident with an edge in $A$ and an
edge outside $A$. The bag at this node consists of
\[
                  \partial_G A\cup\partial_G B.
\]
Thus knowing the three orders separately does not in general tell
us the size of the bag. For instance, a vertex incident with all
three classes contributes three to the sum of the orders, whereas
a vertex incident with two classes contributes two. Both occur
once in the bag.

There is a useful way to read the same bag. Suppose that we have
already dealt with the edges in $A$, and that we now deal with all
edges in $B$ in one step. The vertices needed just before and just
after the step form the sets $\partial_G A$ and $\partial_G(A\cup B)$.
Their union is precisely the bag at the node. We can apply this
observation to a path in the tree. At successive nodes we add the
sets of edges in the branches leaving the path.

We make use of planarity twice. First, if the required decomposition
exists, we may assume that each of the three classes at a node is
bounded by a simple closed curve in the radial graph~\cite{VZ}.
We distinguish tree edges of low and high order, with the dividing
line at approximately $4K/5$. The high edges form disjoint paths.
We give polynomially many descriptions that suffice for the low
edges. A description fixes membership on a bounded number of
connected sets of edges and leaves the remainder unspecified.
For a high path we need only decide whether we can pass from one
end to the other by a sequence of steps of the type described above.

How can we recognise that the descriptions suffice? By the duality
theorem of Seymour and Thomas~\cite{st93}, a negative answer to the
treewidth question is witnessed by a bramble of order greater
than $K$. Such a bramble selects one side of each cut with at most
$K$ boundary vertices. The algorithm considers possible sets meeting
the bramble. For each such set it marks descriptions of sides which
the bramble cannot select. We show that, if no further mark can be
made, either two complementary descriptions have been marked or the
required tree decomposition does not exist. This use of an
obstruction is related to the ratcatcher algorithm~\cite{ratcatcher},
where the obstruction to a carving is an antipodality.

It remains to find the sequences of steps. For this purpose we
charge for changes between consecutive edges in the cyclic order
at a vertex, as well as for the vertex itself. The first charge is
an edge cut in the medial graph. The second is a cut of a hyperedge.
By submodularity, it suffices to find a sequence ending at
\emph{any} cheaper cut. We call such a sequence a gain. A gain can
be chosen without specifying its last cut and without destroying the
possibility of completing the sequence.

The second use of planarity is in finding a gain. We order the
steps of a sequence by decreasing cost, breaking ties in a fixed
way, and minimise the resulting list lexicographically. Along a
sequence chosen in this way, the first improvement from any
position is itself optimal. Splitting at the cheapest intermediate
position therefore gives two smaller problems, one in each direction.
The dynamic programming table stores the order in which the sets
are added, omitting the last set. The same order can be used at
many different starting positions.

There are two difficulties. Even a single boundary can be long,
and there may be many orders giving rise to the same boundary.
We compare candidate boundaries by following common subpaths in
the dual graph. Too many departures from a common subpath on the
same side would give a cheaper sequence. This bounds the number
of boundaries. For each remaining boundary we give a comparison of
orders that can be carried out without knowing the starting cut.
The bound on the size of the new table depends only on the input
graph. A bound polynomial in the size of the preceding table would
be insufficient, as we use a quadratic number of rounds.

\subsection{Organisation of the paper}

Section~\ref{sec:outer} gives the preliminaries. In
Section~\ref{sec:reduce} we reduce the treewidth problem to a
reachability problem. Section~\ref{sec:sweep} reduces the latter
problem to finding a gain. Sections~\ref{sec:chrono}
and~\ref{sec:geometry} give the structure of the sequences used
in the dynamic programming algorithm. We construct candidate orders
in Section~\ref{sec:orders}, bound the number of different boundaries
in Section~\ref{sec:boundaries} and select the orders to be kept in
Section~\ref{sec:choose}. Section~\ref{sec:result} combines the
algorithms and gives the construction of an optimal tree decomposition.

\section{Preliminaries}\label{sec:outer}

All graphs are finite and undirected, except for the networks used
to compute minimum cuts. For a graph $G$ and $X\subseteq V(G)$ we
write $G[X]$ for the subgraph induced by $X$, $G-X$ for
$G[V(G)-X]$, and $N(X)$ for the set of vertices outside $X$ that
have a neighbour in $X$. We identify a connected set with the
subgraph it induces. We write $X+Y$ for the union of disjoint sets.
For $X\subseteq Y$, let $[X,Y]=\{Z\mid X\subseteq Z\subseteq Y\}$.

A \emph{tree decomposition} of a graph $G$ is a pair
$(\{X_i\mid i\in I\},T)$, where $T=(I,F)$ is a tree, each
$X_i$ is a subset of $V(G)$, and
\begin{enumerate}
\item $\bigcup_{i\in I}X_i=V(G)$,
\item for each edge $vw$ of $G$ there is an $i\in I$ with $v,w\in X_i$, and
\item if $j$ lies on the path from $i$ to $k$ in $T$, then
      $X_i\cap X_k\subseteq X_j$.
\end{enumerate}
Here $I$ and $F$ are the node and edge sets of $T$, respectively.
The sets $X_i$ are called \emph{bags}. The \emph{width} of the
decomposition is $\max_{i\in I}|X_i|-1$. The \emph{treewidth}
$\tw(G)$ of $G$ is the minimum width of a tree decomposition of $G$.
For the empty graph we use width zero and one empty bag.

We use three elementary properties of tree decompositions. The nodes
whose bags meet a connected set induce a subtree, by the second and
third conditions. Also, pairwise intersecting subtrees of a tree
have a common node. To see the latter, root the tree. Of the nodes
nearest the root in the different subtrees, choose one of maximum
depth, say $i$. For any other subtree, choose a node in its intersection with
the subtree for which we chose $i$. The path from the root to that
node contains the nearest nodes of both subtrees. Hence $i$ lies
in both. In particular, every clique is contained
in a bag. Finally, treewidth cannot increase when taking a minor.
For a contraction of $uv$, replace $u$ and $v$ by the new vertex
in all bags. The two subtrees intersect since $uv$ is an edge.

\subsection{Reduction to triconnected plane graphs}

We consider the following decision problem.
\begin{quote}
\textnormal{\textsc{Planar Treewidth}}\\
\emph{Instance.} A planar graph $G$ and an integer $K$.\\
\emph{Question.} Is $\tw(G)<K$?
\end{quote}
The use of a strict inequality makes $K$ the maximum allowed bag
size. We may assume that $G$ is simple. Deleting loops and all
but one edge of each set of parallel edges does not affect the
answer. If such edges are allowed, we add the time to read the input.

We recall the standard reductions at separators of size at most two
(see also~\cite{bk06,VZ}). For a disconnected graph, take the
maximum of the treewidths of the components. Similarly we can split
at a cut vertex, as the decompositions of the parts can be joined
at bags containing the cut vertex.

Suppose that $G$ is biconnected and that $u,v$ separate it.
Divide the components of $G-\{u,v\}$ into two nonempty classes.
For each class take the graph induced by its vertices and $u,v$,
and add the edge $uv$ if necessary. Each component has a neighbour
of both $u$ and $v$. Hence each resulting graph is a minor of
$G$, by contracting a path through the other class. Conversely
we can join the two decompositions at bags containing $u,v$. It
follows that the treewidth is again the maximum of the two values.
Both pieces remain biconnected. After the deletion of a vertex,
a detour through the other piece can be replaced by $uv$, or
omitted if one of $u,v$ was deleted.

In the last split the sum of $|V(H)|-2$ over the pieces $H$
is unchanged.
There are thus polynomially many pieces. We handle graphs on at most
three vertices directly. We can find the triconnected components
and a plane embedding in polynomial time~\cite{ht,htplanar}.
We work on the sphere and call a graph with a fixed embedding a
\emph{plane graph}. On a nonempty piece the answer is no for
$K\le0$ and yes for $K>|V(G)|$.

\subsection{The algorithm for bounded treewidth}\label{sec:acp}

For $1\le K<10\,000$ we use the dynamic programming algorithm of
Arnborg, Corneil and Proskurowski~\cite{acp}. We recall it in a
form in which the separator is the actual neighbourhood of a
component and several vertices may be added to a bag at once.
The large fixed cutoff simplifies the estimates in
Section~\ref{sec:pins}.

For each $S\subseteq V(G)$ with $|S|\le K$, and each
component $C$ of $G-S$ with $N(C)=S$, let $D(S,C)$ be true
if $G[S\cup C]$ has a tree decomposition with bags of size
at most $K$ and with a bag containing $S$. We compute the entries
in order of increasing $|C|$. The recurrence is
\[
 D(S,C)=
 \bigvee_{\substack{S\subseteq B\subseteq S\cup C\\
                     B\cap C\ne\varnothing,\ |B|\le K}}
       \ \bigwedge_{C'\text{ a component of }C-B}
                      D(N(C'),C').
\]
Here an empty conjunction is true. Each $C'$ has its neighbourhood
in $B$, and is a component after deletion of this neighbourhood.
If $B$ witnesses the right hand side, take a bag $B$ and attach
the decompositions for the components $C'$ at bags containing
$N(C')$.

Conversely, root a decomposition witnessing $D(S,C)$ at a bag
containing $S$. The bags meeting $C$ form a subtree. Its node
nearest the root contains every vertex $s\in S$, as it lies on
the path from the root to a bag containing $s$ and a neighbour
in $C$. Take this bag for $B$. Restricting the decomposition to
$C'\cup N(C')$ proves the required entries. For a connected input
we read the answer at $D(\varnothing,V(G))$. Enumeration of
$S$ and $B$ gives a time bound of $n^{O(K)}$, which is polynomial
for the values considered here. In the remainder of the proof we
assume $10\,000\le K\le |V(G)|$.

\subsection{Two ways of measuring a cut}\label{sec:cuts}

From now on, $G$ denotes the triconnected piece currently being
considered, with its fixed embedding. We write
\[
             \sites=E(G),\qquad n_{\rm s}=|\sites|.
\]
We call the elements of $\sites$ \emph{sites}. In particular,
a set of sites is a set of edges of $G$, whereas a bag is a
subset of $V(G)$.
Draw the \emph{radial graph} by placing a vertex in each face of
$G$ and joining it to each incident vertex of $G$.
We call the edges thus drawn \emph{spokes}. Its faces are
quadrilaterals, one for each site. The dual of the radial graph
is the \emph{medial graph}, with vertex set $\sites$. It is connected and 4-regular. Two
consecutive edges at a vertex of $G$ give adjacent sites.

We call a subset $X$ of $\sites$ a \emph{mask}. Unless otherwise stated,
connectivity of masks refers to edges of the medial graph. We call
these edges \emph{ordinary edges}. We write $\cc(X)$ for the number
of connected components of the subgraph of the medial graph induced
by $X$, with $\cc(\varnothing)=0$. We call $X$ and $\sites-X$ the
two \emph{shores} of the cut. Let $\partial_G X$ be the
set of vertices of $G$ incident with sites in both $X$ and
$\sites-X$, and let $\delta(X)$ be the set of ordinary edges with
exactly one end in $X$. Put
\[
        f_1(X)=|\partial_G X|,\qquad
        \ell(X)=\tfrac12|\delta(X)|.
\]
We call $\ell(X)$ the \emph{order} of $X$. The spokes dual to
$\delta(X)$ form its \emph{interface}. The set of edges incident with a vertex of $G$ is its
\emph{star}. The corresponding sites form a cycle bounding a
face of the medial graph.
A star meeting both sides has a positive even number of changes
in its cyclic order. Thus $f_1(X)\le\ell(X)$.
Figure~\ref{fig:star} shows that the inequality may be strict.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \offset/\members/\counts in {0/{0,1,2}/{1,\ 1},6.6/{0,2,4}/{1,\ 3}}{
 \begin{scope}[xshift=\offset cm]
 \foreach \i in {0,...,5}{
  \draw[thin] (0,0)--(60*\i+30:1.55);
  \coordinate (x\i) at (60*\i+30:1.03);
 }
 \draw[thick] (x0)--(x1)--(x2)--(x3)--(x4)--(x5)--cycle;
 \node[point,label=right:$v$] at (0,0) {};
 \foreach \i in {0,...,5} \node[site] at (x\i) {};
 \foreach \i in \members \node[site,fill=black] at (x\i) {};
 \node at (0,-1.92) {$(\counts)$};
 \end{scope}}
\end{tikzpicture}
\caption{The sites of $X$ are black. At $v$ they form one interval
on the left and three intervals on the right. The ordered pair below each drawing gives the contributions of $v$
to $f_1(X)$ and $\ell(X)$, respectively.}\label{fig:star}
\end{figure}

Recall that a set function $h$ is \emph{symmetric} if
$h(X)=h(\sites-X)$ and \emph{submodular} if
\[
          h(X\cap Y)+h(X\cup Y)\le h(X)+h(Y).
\]
Both $f_1$ and $\ell$ are integer-valued symmetric submodular
functions. Indeed, the indicator that a fixed nonempty set meets
both sides is the sum of the indicators that it meets $X$ and
that it meets $\sites-X$, minus one. Both summands are submodular.
For disjoint $A,B$, write $e(A,B)$ for the number of ordinary
edges between $A$ and $B$, counting multiplicities.
Counting the disappearing edges gives
\[
             \ell(A+B)=\ell(A)+\ell(B)-e(A,B).
\]

A \emph{passage} from $X$ to $Y$ is a sequence
$X=X_0\subseteq X_1\subseteq\cdots\subseteq X_r=Y$ of masks. A consecutive pair
of masks is a \emph{step}, and the set of sites added at a step is
its \emph{movement}. For an increasing step $X\to Y$, colour the sites by
$X,Y-X,\sites-Y$. A star or an ordinary edge is \emph{mixed} if its sites receive
at least two colours. Write $d_1=d_1(X,Y)$ for the number of
mixed stars and $d_m=d_m(X,Y)$ for the number of mixed ordinary
edges. Each mixed star accounts for at least two changes in cyclic
order. Each mixed ordinary edge is counted in two of the three
cuts. Thus
\begin{equation}
 d_1=|\partial_G X\cup\partial_G Y|,\qquad
 2d_1\le d_m=\ell(X)+\ell(Y-X)+\ell(\sites-Y).
                                                              \label{eq:fork}
\end{equation}
Call the step \emph{affordable} when $d_1\le K$ and
$d_m\le2K+2$.

The first bound is the bag size condition. The second will
follow from the structure of a fork in a tree of disks. We give
priority to the second bound by assigning a sufficiently large
weight to each ordinary edge. The two thresholds $\Lambda$ and
$\lambda$ will distinguish cuts that can be described directly and
cuts that occur along paths of the tree.

Fix the constants
\begin{gather}
 \omega=4(K+1)+|V(G)|+1,\qquad C_u=(2\omega+1)u,\notag\\
 \Lambda=\floor{(4K+3)/5},\qquad \lambda=\ceil{\Lambda/2}.
                                                               \label{eq:constants}
\end{gather}
We call a mask $X$ \emph{low} if $\ell(X)\le\Lambda$, and
\emph{high} otherwise. The rounding gives
\begin{equation}
  2(K-\Lambda)\le\lambda\le5K/12,\qquad
  2\Lambda+\floor{\Lambda/2}\le2K+1.                            \label{eq:caps}
\end{equation}
Indeed $4K-1\le 5\Lambda\le4K+3$. For the
first inequality use $2(K-\Lambda)\le
(\Lambda+1)/2$ and integrality. For the last
take the floor of $5\Lambda/2$.

Give every ordinary edge weight $\omega$ and every star weight
one. The \emph{price} $c(X)$ of a mask $X$ is the total weight of
the ordinary edges and stars mixed on the cut. Hence
$c(X)=2\omega\ell(X)+f_1(X)$. Since $f_1(X)\le\ell(X)$ and
$\omega>K+1$, for every integer $0\le u\le K+1$ we have

\begin{equation}
                      c(X)\le C_u\iff\ell(X)\le u .           \label{eq:low}
\end{equation}
Similarly affordability is exactly $\omega d_m+d_1<C_{K+1}$.
Indeed $d_m\le 2K+1$ implies $d_1\le K$, at $d_m=2K+2$
one must exclude $d_1=K+1$, and $d_m\ge2K+3$ alone is
too expensive.

\subsection{Counting components of an interface}

The function $d_1$ is the usual count of vertices incident with
more than one class of an edge partition. For more general
partition functions in decomposition problems see~\cite{amnt,lmt}.
Here we also use the embedding to control how these classes meet.

The following fact applies to any connected graph drawn
on the sphere. Its vertices are the sites and a cell
is one class of a partition of the sites. Connectivity
within a cell uses the edges of the drawn graph, called
ordinary edges. The rim of a face is its boundary walk.
For the medial graph the binary case gives the radial
interface defined above.

For a partition into cells let the interface be the dual
subgraph of all edges between cells, with isolated dual
vertices discarded. All dual edges are drawn transversely.
For a face with repeated vertices use a separate corner for
each occurrence, or equivalently cut open its boundary walk
to obtain a disk.

\begin{lemma}\label{lem:dual}
If the cells together have $r$ ordinary connected components,
the interface has cycle rank $r-1$. Its nonzero degrees are
at least two, and are even for a binary cut. There are at most
$r-1$ components of the interface. The total degree at vertices
of degree at least three is at most $6(r-1)$, or $4(r-1)$ in
the binary case.
\end{lemma}
\begin{proof}
Its complementary regions correspond to the ordinary components
inside cells. Indeed the vertex neighbourhoods join through
the uncut edges, and each remaining sector of a face joins
only corners already connected by a rim interval. This also
covers a face with no transitions. Euler's formula gives the
rank, and a cyclic walk of cell labels cannot have a single
transition. Sum degree minus two. At degree at least three
the degree is at most three times its excess, at degree at
least four at most twice its excess.
\end{proof}

\subsection{Two branch decompositions}\label{sec:two}

We use two different trees. The first is obtained from a
decomposition of the required width and is used only in the
correctness proof. We compute the second in polynomial time.
Its bags may be too large, but will serve to locate a bramble.

A \emph{disk} is the set of sites on one side of a simple cycle
of the radial graph. A disk is connected in the medial graph.
Indeed, a curve in its interior between two quadrilaterals can be
chosen to cross spokes transversely and to avoid their endpoints.
The disk representation below is related to sphere cut
decompositions~\cite{ratcatcher,dpbf}. The bound at a node involves
the vertices on all three curves together.

\begin{lemma}[{\cite[Lemma~3.5]{VZ}}]\label{lem:disks}
If $\tw(G)<K$, then $G$ has a branch decomposition in
which the two sides of each tree edge are disks. At each internal
node, called a \emph{fork}, the interface of the three classes
consists of three internally disjoint paths with the same two
endpoints, and contains at most $K$ vertices of $G$.
\end{lemma}
\begin{proof}
Take a tree decomposition with bags of size at most $K$.
For each edge of $G$ add a leaf carrying its ends and attach
it to a bag containing both ends. Consider a disk with at least two
quadrilaterals whose original boundary vertices occur in one bag.
Initially take all quadrilaterals except one. The two original
boundary vertices are then the ends of the excluded edge.

Root the augmented decomposition at a bag containing all the
original boundary vertices. For each boundary spoke select the
leaf corresponding to the quadrilateral incident with the spoke
inside the disk. At least two distinct leaves are selected.
Otherwise the entire boundary cycle would be contained in the
boundary of a single quadrilateral on the inside, and the disk
would consist of this quadrilateral alone. Let $i$ be the lowest
common ancestor of the selected leaves. Each original vertex on
the boundary belongs to $X_i$, as the path from the root to a
leaf selected at a spoke incident with that vertex goes through $i$.

Choose a child of $i$ with a selected descendant. Colour each
quadrilateral of the disk according to whether its leaf descends
from this child. Both colours occur at the boundary. An internal
spoke separating two colours has its original endpoint in $X_i$,
by the path between the two corresponding leaves. In the graph of
these spokes, each internal vertex has even degree. The boundary
vertices of odd degree are precisely the changes of colour along
the boundary. Join two odd vertices in one component by a simple
path, and take a subpath between consecutive visits to the boundary.
This path splits the disk into two nonempty disks, both with their
original boundary vertices in $X_i$. Together with the two
boundary arcs it gives the three paths of the assertion.
Recursing on the two disks, and attaching the excluded leaf at the
first split, gives the required tree.
\end{proof}

We call such a tree a \emph{disk tree}. On each of its edge cuts,
$f_1=\ell\le K$. At a fork, count the spokes by their original
endpoints. If $j$ of the two ends of the three paths are original
vertices, we obtain
\[
                         d_m=2d_1+j\le 2K+2.
\]
Thus every ordering of the three classes as old, moving and
future gives an affordable step. See Figure~\ref{fig:fork}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\draw[thick] (0,0) -- (135:1.6) node[above] {$A$}
 (0,0) -- (225:1.6) node[below] {$B$}
 (0,0) -- (1.55,0) node[right] {$C$};
\node[point,label=above:$i$] at (0,0) {};
\foreach \pos in {135:1.6,225:1.6,0:1.55} \node[site] at (\pos) {};
\begin{scope}[xshift=4.2cm]
\draw[thick] (0,0) to[bend left=56] coordinate[pos=.25](a)
coordinate[pos=.5](b) coordinate[pos=.75](c) (5.7,0);
\draw[thick] (0,0)--coordinate[pos=.25](d) coordinate[pos=.5](e)
coordinate[pos=.75](f) (5.7,0);
\draw[thick] (0,0) to[bend right=56] coordinate[pos=.25](g)
coordinate[pos=.5](h) coordinate[pos=.75](i) (5.7,0);
\foreach \p in {a,c,d,f,g,i}\node[face] at (\p) {};
\foreach \p in {b,e,h}\node[point] at (\p) {};
\node[point,label=left:$u$] at (0,0) {};
\node[point,label=right:$v$] at (5.7,0) {};
\node at (2.85,.72) {$A$};
\node at (2.85,-.72) {$B$};
\node at (5.2,1.3) {$C$};
\end{scope}
\end{tikzpicture}
\caption{A fork and its interface in the radial graph. Dots denote
original vertices and squares denote faces. Each of the three paths
has four spokes. The three orders are four, whereas the bag at $i$
has five vertices. Both $u$ and $v$ have degree three in the
interface.}\label{fig:fork}
\end{figure}

A \emph{carving} of a graph is a tree with the vertices of the
graph as leaves and with internal nodes of degree three. Its width
is the largest number of graph edges crossing a cut given by a
tree edge. We use the following classical algorithm.

\begin{theorem}[Seymour and Thomas {\cite[(6.3), (9.1)]{ratcatcher}}]\label{thm:carving}
Given a connected plane graph with unit edge weights and an integer
$h$, one can decide in polynomial time whether it has a carving of
width less than $h$, and if so construct such a carving.
\end{theorem}

Apply Theorem~\ref{thm:carving} to the medial graph with $h=2K+1$.
If the test fails, then $\tw(G)\ge K$ by Lemma~\ref{lem:disks}.
Otherwise the algorithm gives a tree on the sites with $\ell\le K$
at every tree edge. At a fork take as bag the vertices of $G$
incident with edges in at least two branches. At a leaf take the
ends of the corresponding edge. The bags containing a vertex
induce the subtree spanned by its incident leaves. Thus we obtain
a tree decomposition. Each vertex of a fork bag is counted at
least twice in the sum of the three boundary sizes, so all bags
have size at most $3K/2$.

\subsection{Orienting cuts by a bramble}\label{sec:bramble}

Two sets of vertices \emph{touch} if they intersect or an edge has
an end in each of them. A \emph{bramble} is a family of pairwise
touching nonempty connected vertex sets. Its \emph{order} is the
minimum cardinality of a set meeting all its members.

\begin{theorem}[Seymour and Thomas~{\cite{st93}}]\label{thm:bramble}
A graph has treewidth at least $K$ if and only if it has a
bramble of order greater than $K$.
\end{theorem}

For completeness, we give a proof in Appendix~\ref{app:bramble}.
The easy direction also explains our use of the computed tree.
For each bramble member, the nodes whose bags meet it induce a
subtree. Two such subtrees intersect since the members touch.
It follows that \emph{some bag meets all members of the bramble}.
Thus it suffices to consider the bags $W$ of size greater than $K$
as initial candidates for a set meeting a bramble of order greater
than $K$. We never have to construct the bramble.

Let $\mathcal H$ be a bramble of order greater than $K$ met by
$W$. As in~\cite{VZ}, we associate a bit with each mask $X$ for
which $f_1(X)\le K$. This is related to orienting separations
towards a tangle~\cite{gm10,do}. For $H\in\mathcal H$, let $I(H)$
be the set of all edges of $G$ with at least one endpoint in $H$.
Put
\[
 y_X=\begin{cases}
  1 & \text{if $I(H)\subseteq X$ for some $H\in\mathcal H$,}\\
  0 & \text{otherwise.}
 \end{cases}
\]
We say that $X$ \emph{wins} if $y_X=1$ and \emph{loses} otherwise.
Some $H\in\mathcal H$ avoids $\partial_G X$. By connectivity,
$I(H)$ lies entirely in $X$ or entirely in $\sites-X$. Two members
of $\mathcal H$ cannot give opposite answers, since their sets of
incident edges intersect. Thus any member avoiding the boundary
determines the bit. In particular $y_{\sites-X}=1-y_X$, and
$y_X\le y_Y$ whenever $X\subseteq Y$ and both bits are defined.

More generally, if the union of the boundaries of several masks
has size at most $K$, we may choose one $H$ avoiding the union.
Any site in $I(H)$ then belongs to exactly those masks that win.
We call such a site a \emph{common reader}. For example, on a step
$X\to Y$ with $d_1\le K$, the masks $X,Y$ and $Y-X$ have a common
reader. If $Y-X$ loses, then $y_X=y_Y$.

Choose, for each vertex of $W$, one incident site as its
\emph{representative}. Write $\mu(X)$ for the number of these
representatives in $X$, with multiplicity. We call $\mu(X)$ the mass of $X$. A site has
mass at most two. If $X$ has bit one, $\partial_G X$
together with the vertices of $W$ represented in $X$
hit the whole bramble. Indeed every member missing
the boundary is entirely inside and meets $W$. Hence
\begin{equation}
                    f_1(X)+\mu(X)\le K\implies y_X=0 .
                                                               \label{eq:easy-loss}
\end{equation}

\subsection{Choosing the representatives}\label{sec:mass}

We want a cut of small order to leave few representatives on at
least one side. This is a form of cut well-linkedness
(cf.~\cite{cks}), restricted to small cuts and with multiplicities.
The requirement that we retain a set meeting each possible bramble
leads to the following replacement argument.

We use the freedom to replace a candidate by
another set hitting the same bramble. A replacement
need not be a decomposition bag. For every candidate we keep,
$K<\mu(\sites)\le3K/2$ and
\begin{equation}
   \ell(X)\le\lambda\quad\Longrightarrow\quad
      \min\{\mu(X),\mu(\sites-X)\}\le\ell(X).
                                                               \label{eq:mass}
\end{equation} The representatives will remain
fixed during all later computations at a candidate.

Look for a simple radial cycle of length $2j\le2\lambda$
for which both disks have mass greater than $j$.
If there is one, for a chosen disk $D$ write $I$
for the vertices of $G$ with all incident
sites in $D$. Replace $W$ by
\[
                        (W-I)\cup\partial_G D .
\]
This reduces its size by at least $\mu(D)-j>0$,
since every vertex represented in $D$ belongs
to $I\cup\partial_G D$. When $D$ loses for
a bramble hit by $W$ the replacement still hits
it. A missed member would meet $I$, avoid the
boundary and so be wholly on the losing side.

If the less massive disk $D$ has $j+\mu(D)\le K$,
use just its replacement. It loses by
\eqref{eq:easy-loss}. Otherwise make both replacements
as alternative candidates. For any relevant bramble
at least one preserves the hitting property, since
exactly one disk loses. In a two-way choice we have
\[
  \mu(\sites)>2(K-j)\ge 7K/6,\qquad
  \mu(D)-j>K-2j\ge K/6
\]
for either disk $D$, since $j\le \lambda\le5K/12$.
Discard sets of size at most $K$ and choose fresh
representatives after every replacement. The size
starts at most $3K/2$ and always drops. After two
two-way choices it is already below $7K/6$,
so there is no third. This gives at most four
leaves per initial bag and polynomially many
replacements. Every bramble of order above $K$
is still met by some
final candidate.

To implement the search fix a site and one
ordinary path from it to each representative,
with multiplicities. Give each directed radial
spoke the signed number of crossings by these
paths, positive for entering the left side.
On a directed simple cycle the sum modulo
$\mu(\sites)$ is its left mass, by telescoping
along each path. The smaller mass is the distance
of this residue to zero on the circle of residues.

Tabulate radial walks by start, end, length up
to $2\lambda$ and residue, keeping one witness for
each reachable entry. A closed walk whose residue
distance exceeds half its length splits
into directed simple cycles and backtracks. The
backtracks contribute zero, and circular distance
is subadditive. Some constituent cycle therefore
has the required property. Conversely any such
cycle supplies a qualifying entry. Finally,
orient the boundary of an arbitrary $X$ of order
at most $\lambda$ with $X$ on the left. It decomposes
into directed cycles, and its total residue is
again $\mu(X)$ by the same telescoping. Thus at
termination subadditivity proves \eqref{eq:mass}.

\section{From treewidth to reachability}\label{sec:reduce}

Fix a candidate $W$ and its representatives. Throughout this section
the \emph{bramble assumption} is that $W$ meets all members of some
bramble of order greater than $K$. All statements about the bits
are conditional on this assumption. Every test performed by the
algorithm uses only the graph, $W$ and the deductions already made.

Our first aim is to represent many cuts by one entry. We then
give two rules for marking entries with bit zero. The remaining
operation is to recognise when a sequence of affordable steps
implies a new mark. Theorem~\ref{thm:outer} shows that these
operations suffice.
\subsection{Connected pins for cuts and passages}\label{sec:pins}

Consider a disk of order at most $\Lambda$. We can specify a
bounded number of vertices of its boundary, as in the checkpoint
construction of~\cite{vdz,VZ}. Here we use neighbourhoods of the
specified vertices. We shall exhibit a bounded number of connected
sets of sites, each wholly inside or wholly outside the disk.
We call these sets \emph{pins}. The remaining sites form a set $T_0$.

Why do we insist on connectivity? Suppose that a union of several
components contains a pin. One of the components must contain the
entire pin. Thus in a dynamic programming step we can assign the
pin to a single component. We shall use this observation in
Section~\ref{sec:rules}. The other two properties we need are that
the pins determine the bramble bit and that the sites of $T_0$
can be moved to a minimum cut in small groups.

\begin{lemma}[Connected pins]\label{lem:pins}
In polynomial time one can list partitions
\[
             \sites=T_0+P^1+\cdots+P^q
\]
with each $P^i$ nonempty and connected and $q\le q_{\max}$
for an absolute constant $q_{\max}$. They have the
following properties.
\begin{enumerate}
\item For any low disk and also for $\varnothing,\sites$,
      some listed partition makes it constant on each pin.
\item In every listed partition, under the bramble
      assumption above,
      \begin{equation}
       \ell(X),\ell(Y)\le \Lambda,\quad X-Y\subseteq T_0
                    \implies y_X\le y_Y .                     \label{eq:compare}
      \end{equation}
\item In every listed partition suppose
      $\ell(P),\ell(M)\le \Lambda$, $P\subseteq M$,
      $M-P\subseteq T_0$, and removing any subset
      of $T_0$ from $M$ cannot decrease its order.
      There is an affordable increasing passage
      from $P$ to $M$ in which each movement lies
      in a mask $D\subseteq M\cap T_0$ with
      $\ell(D)\le K/4$ and $\mu(D)\le3K/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct a partition using a forest in the radial
graph. The unprescribed sites fall into connected sets
with small cuts. A second tree in the dual orders
movements through these sets, proving the third
assertion. Applying the passage in both directions
will then give the second assertion.

Let $a$ be the largest odd integer at most
$K/900$, and put $b=(a-1)/2$. Thus
$a>K/900-2$ and $b\ge 1$. The constants
here control the cost of the passage.
In particular the polynomial exponents in the listing
below can be very large.

\subsubsection{The partitions}

Enumerate nonempty sets of $s\le\ceil{2\Lambda/a}$
radial centres. Keep the induced radial graph
$H$ on all vertices at distance at most $b$ from the
centres, discarding the trial unless $H$ is connected.
Its faces, viewed as sets of sites, are the classes
connected across the omitted spokes. Indeed a path
inside a face can be perturbed away from nodes to
cross omitted spokes transversely. In particular
each class is medial-connected. Any mask whose
interface lies in $H$ is constant on every class.

The interface of a low disk is a cycle of length
at most $2\Lambda$. Sample centres along it at
spacing at most $2b+1=a$. Each cycle vertex
lies within distance $b$ of a sample, so every
spoke of the cycle is retained. The whole $H$
is connected since each vertex has a path to
the cycle in $H$. For a constant mask take
one arbitrary centre. Every trial has a
multi-source breadth-first forest $F_0$ in $H$
with $s$ roots and depth at most $b$. Since
$2\Lambda\le1.601K$ and $K\ge10\,000$, we have
$a\ge11$ and
\[
  s\le 2\Lambda/a+1
   \le 1.601\cdot 900(1+2/11)+1 <1\,750 .
\]
Thus enumeration remains polynomial.

Contract $F_0$ and take the dual $D$. This is precisely
the graph on the face classes keeping only dual edges
of nonforest spokes.
It is connected and has cycle rank $s-1$ by Euler's
formula, since the contracted plane graph has $s$ vertices.

For a cut of $D$ with at most two edges, let $B$ be the
sites on one side. The full dual cut gives spokes even
at every node. The nonforest spokes of the cut have
an even number of ends in each tree with multiplicity.
The forest part is exactly the modulo-two sum of the
root paths of these ends. It has the required parity,
and two different solutions would differ by an even
forest. Thus
\[
           2\ell(B)=|\delta(B)|\le 2+4b,\qquad \ell(B)\le a .
\]
All crossing spokes are retained.

We select at most $2s$ vertices of $D$ so that every
remaining component is a tree with at most two exits
and has at most half the total mass. Write $r=s-1$.
If $r=0$, take a mass centroid of the tree and stop.
For $r=1$ select one cycle vertex. For $r\ge2$ prune
leaves and select all vertices of degree at least
three in the remaining core, at most $2r-2$ vertices
by degree excess. The core is connected. What remains
after removing the selected vertices consists of
paths with trees attached, and trees attached directly
to selected vertices. Restoring all pruned vertices
therefore gives trees with at most two exits.

At most one remaining tree can have more than half
the total mass. If there is one, select its mass
centroid, and if there are two exits select also the
nearest point to the centroid on the path between the
two exit endpoints inside the tree. Each new tree
has at most half the mass and at most two exits.
Indeed attach a dummy leaf at each old exit. The
only possible branch vertex in the minimal tree
joining the dummy leaves and centroid is the nearest
point just selected. Three exits of one remaining
tree would require such a branch inside it. The
selection count is at most $1$ for $r=0$, $3$
for $r=1$ and $2r$ otherwise, hence at most $2s$.

We make the selected classes the pins. Thus the pins are
connected and every one of them lies on a single side of any
cut whose interface is in $H$. We may take $q_{\max}=3\,500$. This proves the first assertion
of Lemma~\ref{lem:pins}. Call the union of the classes
of each remaining tree a \emph{packet} $Q$. The packets
partition the remaining sites $T_0$. Each is connected
in the medial graph, and touches a pin there, since
edges of $D$ give medial adjacencies. By the preceding
parity bound and the centroid choice,
\begin{equation}
                 \ell(Q)\le a,\qquad
           \mu(Q)\le\mu(\sites)/2\le3K/4 .                        \label{eq:q-pin}
\end{equation}

\subsubsection{A tree on the packets}

We give a tree $L$ of maximum degree three with
one vertex for each packet and additional dummy
vertices. For any $d$ chosen vertices of $L$, let
$E$ consist of the ordinary edges between distinct
packets whose path in $L$ visits at least one of
these vertices, endpoints included. We claim that
\begin{equation}
                    |E|\le a(s/10+32d).                        \label{eq:treecuts}
\end{equation}
The first term will be paid just once along an
entire recursion branch. If there are no packets
we can take one dummy vertex.

\topic{A map with $s$ vertices}
In $H$ delete the nonforest spokes dual to edges
internal to the packet trees in $D$. This merges
two distinct faces at each deletion and leaves
the graph connected. Now contract $F_0$.
There is one face for each packet and one for
each pin. A packet face has length at most two,
by the exit count. Insert chords in the pin faces
of length greater than three until all faces have
length at most three. We allow loops and parallel
edges. Call this plane graph $C$.

We may equivalently insert the chords before
contracting $F_0$. On the cut-open boundary of
a pin face each corner after contraction corresponds
to a boundary interval of forest edges, possibly
of zero length. Choose one occurrence for all
chords to that corner. This gives a plane graph
$\widetilde H$ with $\widetilde H/F_0=C$. Each
ordinary edge between distinct packets is still
represented by its original spoke separating
the two packet faces of $\widetilde H$, since
the spoke was retained between classes and was
never deleted. Chords in pin faces cost nothing.
We need no assignment of pin sites to the new faces.

\topic{Distance levels}
Use distance levels from any vertex of $C$.
For any $i$, in each component $B$ of the subgraph
on levels at least $i$, the vertices at level $i$
induce a connected graph. Indeed the assertion
is immediate for $i=0$. Otherwise the complement
of $B$ is connected, since every other component
reaches the connected lower levels. The dual of
the cut of $B$ is a single cycle by
Lemma~\ref{lem:dual}. The ends of the cut edges
in $B$ are exactly its vertices at level $i$.
Consecutive cut edges around the dual cycle lie
on a common face of length at most three, so
these ends are equal or adjacent. This proves
the assertion.

Choose a least populous residue of levels modulo
$10$. At each selected level take spanning trees
of the connected sets just described. Together
these give a forest $R$ of at most $s/10$ edges.
Contract it, retaining the level of each vertex.
In $C/R$, each component on and above a selected
level now has just one vertex at that level.
Obtain a spanning tree $T'$ by joining each
nonroot vertex to any neighbour one level below.
Lift $T'$ and include $R$ to get a spanning tree
$T$ of $C$. Its complementary dual $L$ is a
tree by the same rank calculation as for $D$,
now with one root. It has the packet faces and
the remaining faces as vertices and maximum
degree three.

\topic{The cost at one face}
The cut of the full dual given by deleting one
edge of $L$ corresponds in $C$ to the fundamental
cycle of the primal edge $e$ with respect to $T$.
Indeed $e$ is the only one outside $T$, and
even parity forces the tree portion. Apart from
$R$ this costs only $e$ and the path in $T'$
between its contracted ends.

For all edges of $L$ incident with one chosen
vertex, the corresponding primal edges lie on
one face of length at most three. Its vertices
have levels differing by at most one. Let $j$
be the last selected level at or below their
minimum, using zero if there is none. Their
parent paths in $T'$ reach the same vertex at
level $j$, since they lie in one component on
and above $j$. Each such path has length at most
$10$ and at least one has length at most $9$,
since the minimum level is less than $j+10$.
Thus all the cycles for this vertex together
use at most $3+2\cdot10+9=32$ edges outside $R$.

For $d$ vertices the union of the cycles therefore
uses at most $s/10+32d$ edges of $C$. Lift the
dual cuts to the corresponding faces of
$\widetilde H$. Their nonforest edges are exactly
those of these cycles. By the forest parity argument
above, the remaining crossing spokes belong to
root paths in $F_0$ from ends of cycle edges.
The entire union thus costs at most $1+2b=a$
spokes per edge of $C$ used. Each ordinary edge
in $E$ belongs to one of the lifted cuts, since
its path between packets uses an edge incident
with a chosen vertex of $L$. This proves
\eqref{eq:treecuts}.

\subsubsection{Moving towards a minimum}

We prove the third assertion of Lemma~\ref{lem:pins}
in a slightly more general form. Suppose
\[
  \ell(P),\ell(P\cup M)\le \Lambda,\qquad
  M-P\subseteq T_0,\qquad
  \ell(M-Q)\ge\ell(M)\quad\text{for every packet }Q .
\]
We give an affordable increasing passage from $P$ to
$P\cup M$. Each movement will lie in a mask contained
in $M\cap T_0$ of order at most $K/4$ and mass at
most $3K/4$. We call such a mask a cover here. The
lemma follows in particular when $P\subseteq M$ and
deleting any subset of $T_0$ cannot help.

Put $F=M-P$. Give each packet $Q$ weight
\[
           \tfrac1{12}\mu(F\cap Q)+
           \tfrac12|\{e\in\delta(F):\text{the end in }F
                                      \text{ belongs to }Q\}| .
\]
The total is at most $K/8+2\Lambda<16K/9$ since every edge
of $\delta(F)$ crosses $P$ or $P\cup M$.
Use weight zero for dummy vertices of $L$.

\topic{A recursive partition}
Starting with $L$, divide any subtree whose
total weight exceeds $K/18$ at a weight centroid.
Such a vertex leaves branches each of at most
half the weight. One can follow any branch
heavier than half until there is none, since
a traversed edge cannot be used in reverse.
Use the centroid packet, if any, as a separate
terminal child. Use the remaining branches
as the other children and recurse on those that
are too heavy. After five divisions along a branch
the remaining weight is at most $(16K/9)/2^5=K/18$.

Each leaf prescribes one movement, the sites of
$F$ in its packets. Omit empty movements.
For any one leaf let $E$ be as in \eqref{eq:treecuts}
for the at most five centroids on its recursion
path. This includes every ordinary edge between
a packet of this leaf and a packet of any other
leaf. Indeed their path in $L$ passes through
the centroid that separated them. In particular
\begin{equation}
 \frac{|E|}K\le
 \frac{1.601+1/900}{10}+\frac{160}{900}
                  <0.339 .                                   \label{eq:pathbudget}
\end{equation}
For a leaf of weight at most $K/18$ use its
movement $B$ as its own cover. Each edge of its
cut belongs to $E$ or is counted in the weight
of that leaf. Thus
\[
         \mu(B)\le2K/3,\qquad
         2\ell(B)\le K/9+|E|<K/2 .
\]
For a single centroid packet $Q$, even if heavy,
use $L_Q=M\cap Q$ as cover. By the deletion condition,
\[
           \ell(L_Q)\le e(L_Q,M-Q)\le2\ell(Q)\le2a .
\]
This suffices by \eqref{eq:q-pin}. In every case
the rest of the cover is already old.

\topic{Ordering the children}
First ignore edges internal to $F$. For every part
the net change of the remaining cut contributed by
moving its sites is independent of the order.
At each division execute children with nonpositive
change first, then the others, each consecutively.
Induction on the partition tree shows that at every
gap the cut ignoring those edges is at most the
larger of its endpoint values, hence at most $2\Lambda$.
Indeed this holds at the boundaries between children
by the sign order and inside each child by induction.

For a leaf movement $B$ put
$l_1=e(P,B)$ and $l_2=e(B,\sites-(P\cup M))$.
Ignoring edges internal to $F$, the step pays
the larger adjacent gap cost plus $\min(l_1,l_2)$,
since the step counts both types of exits and
the two gaps count one type each. For a light
leaf $(l_1+l_2)/2\le K/18$ by its weight. For
a heavy packet $l_2\le 2\ell(L_Q)\le4a<K/18$
because these edges leave its cover $L_Q$.

Every mixed edge internal to
$F$ belongs to the $E$ of this leaf. Its ends are
in distinct leaves, and the division where they
separate is an ancestor of the current leaf since
every part is processed consecutively.
Consequently
\[
          d_m\le 2\Lambda+K/18+|E|
            \le 1.601K+K/18+0.339K<2K .
\]
This proves affordability by \eqref{eq:fork}.

\subsubsection{Comparing the bits}

Suppose $X,Y$ of order at most $\Lambda$ agree off $T_0$,
even if the common assignment is nonconstant within
a pin. Choose $M$ minimising $\ell$ over masks with
this assignment. Both $M$ and $\sites-M$ satisfy the
packet deletion condition by minimality and symmetry.
Also $\ell(X\cap M)\le\ell(X)$ by submodularity and
minimality against $X\cup M$.

Apply the preceding construction first to $\sites-X$ with
mask $\sites-M$, reaching $\sites-(X\cap M)$, then to $X\cap M$
with mask $M$, reaching $M$. Under the bramble
assumption all the covers lose by \eqref{eq:easy-loss}.
Every movement has a bit by affordability and loses
by containment. Thus every step preserves the bit.
Using complementation we obtain $y_X=y_M$, and
similarly $y_Y=y_M$.

Finally if $X-Y\subseteq T_0$, submodularity gives
$\min(\ell(X\cap Y),\ell(X\cup Y))\le \Lambda$.
In the first case $y_X=y_{X\cap Y}\le y_Y$,
in the second $y_X\le y_{X\cup Y}=y_Y$.
\end{proof}

\subsection{Names and deductions about cuts}\label{sec:rules}

\subsubsection{Polynomially many names}

The following description has two uses. It defines an interval
of masks, which permits the use of a minimum cut algorithm. At the
same time it determines one bit, even if the interval contains many
different low masks.

Let $\mathcal N$ consist of one of the partitions of
Lemma~\ref{lem:pins} and an assignment of zeros and ones to its
pins. Call a pin assigned $i$ an \emph{$i$-pin}, for $i=0,1$.
Let $P_{\mathcal N}$ be the union of the $1$-pins and let
$U_{\mathcal N}=P_{\mathcal N}+T_0$. We call $\mathcal N$ a
\emph{name} if $[P_{\mathcal N},U_{\mathcal N}]$ contains a low
mask. The low masks in this interval are its \emph{members}.
We use calligraphic letters $\mathcal L,\mathcal M,\mathcal N$
for names. Swapping the bits gives the complementary name
$\overline{\mathcal N}$, with
$P_{\overline{\mathcal N}}=\sites-U_{\mathcal N}$.
By~\eqref{eq:compare} all members of $\mathcal N$ have the same
bramble bit. Writing this bit $y_{\mathcal N}$, we obtain
\begin{equation}
 \ell(Z)\le \Lambda\implies
 \begin{cases}
  Z\subseteq U_{\mathcal N}\ \Rightarrow\ y_Z\le y_{\mathcal N},\\
  P_{\mathcal N}\subseteq Z\ \Rightarrow\ y_{\mathcal N}\le y_Z .
 \end{cases}                                                   \label{eq:name}
\end{equation}
This includes low masks outside the interval.
Complementary names have opposite bits.

\subsubsection{Global closure rules}

A mark on ${\mathcal N}$ asserts $y_{\mathcal N}=0$ under the bramble
assumption. Initialise marks by the test
\begin{equation}
    \min_{Z\supseteq P_{\mathcal N}}\{5\ell(Z)+4\mu(Z)\}<4(K+1).
                                                               \label{eq:init}
\end{equation}
An attaining mask passing the test has $\ell(Z)\le\Lambda$
and $\ell(Z)+\mu(Z)\le K$ by integrality. Thus the
rule is sound by \eqref{eq:easy-loss} and \eqref{eq:name}.
Every all-zero name is marked.

All these minima with lower and upper set constraints
are ordinary minimum cuts. For the order alone use
two opposite unit arcs per medial edge, large
capacities for forced labels, and divide by two.
For \eqref{eq:init} multiply the unit capacities
by five and add eight times the site mass to each
sink capacity before division by two.

Close the following two rules to exhaustion initially
and after each new deduction.

\topic{Cover}
To mark ${\mathcal N}$, temporarily assume also that $\overline{\mathcal N}$
loses. Choose a source ${\mathcal L}$ among the marked names
or $\overline{\mathcal N}$. Cover the $0$-pins of ${\mathcal L}$, each
assigned as a whole, by masks $Y_i\subseteq U_{{\mathcal M}_i}$
where each ${\mathcal M}_i$ is marked or equals $\overline{\mathcal N}$.
Repetition is allowed, and the masks can overlap.
Mark ${\mathcal N}$ if this is possible with
\[
                            \sum_i\ell(Y_i)\le\Lambda .
\]
Indeed under the temporary assumption all $Y_i$ lose.
The residual $\sites-\bigcup_iY_i$ is contained in $U_{\mathcal L}$
and is low by subadditivity, so it too loses.
The boundaries of the $Y_i$ contain between them
the boundary of the residual, and their union has
size at most $\Lambda\le K$. A common reader is
impossible since the sets cover $\sites$. Thus $\overline{\mathcal N}$
wins and ${\mathcal N}$ loses.

For the implementation index the $0$-pins of ${\mathcal L}$
by $[z]=\{1,\ldots,z\}$ and write $P(I)$ for the
union of those indexed by $I$. Compute for
$\varnothing\ne I\subseteq[z]$
\[
 a(I)=\min_{{\mathcal M}\ \mathrm{marked}}
                  \min_{P(I)\subseteq Y\subseteq U_{\mathcal M}}\ell(Y),
 \qquad
 b(I)=\min_{\varnothing\ne J\subseteq I}
                    \{a(J)+b(I-J)\},
\]
using $b(\varnothing)=0$ and infinite cost for
impossible intervals. The test is
\[
 \min_{I\subseteq[z]}\Big(
     b([z]-I)+\min_{P(I)\subseteq Z\subseteq \sites-P_{\mathcal N}}\ell(Z)
                        \Big)\le\Lambda .
\]
Indeed $b$ optimises over partitions of the indices
assigned to marked names. All masks assigned to
$\overline{\mathcal N}$ can be united without increasing total
order, giving the single mask $Z$. With $m_1$ names,
a full scan uses $O(m_1^2 2^{q_{\max}})$ cuts and
associated comparisons, plus $O(m_1 3^{q_{\max}})$
subset operations. Compute $b$ once per source.

\topic{Fork}
Consider two disjoint masks $B$ and $C$ whose bits are known
to be zero. If many ordinary edges join $B$ to $C$, summing the
two orders counts their common boundary twice in the corresponding
sum of cut sizes. At a fork we can count each edge just once.
We use the parity description of the three interfaces
(cf.~\cite{VZ}) to search for such a fork without guessing $B$
and $C$.

Try two marked names ${\mathcal L},{\mathcal M}$ and a target ${\mathcal N}$.
We use pairs of bits, i.e., vectors in $\mathbb F_2^2$, with
addition modulo two and with the three
linear forms $x,y,x+y$. We seek site labels with
\[
  x=0\text{ on }\sites-U_{\mathcal L},\qquad
  y=0\text{ on }\sites-U_{\mathcal M},\qquad
  x+y=1\text{ on }P_{\mathcal N} .
\]
Each restriction applies to a whole pin at a time.
Mark ${\mathcal N}$ on finding the following certificate.

Use three radial walks from a common vertex $u$
to a common vertex $v\ne u$. Assign to the walks
the three distinct nonzero vectors. Require
total length at most $2K+1$ and length at most
$2\Lambda$ on every pair of walks.

Sum the vectors of all traversals of each spoke.
The resulting vector differences integrate to site
labels up to a common vector. Indeed the differences
sum to zero around every medial face. Each walk
contributes in pairs except at its ends, where
the three vectors sum to zero. This also gives
zero on every cycle by summing the faces enclosed.
Require the labels to obey the prescriptions above.
Fix an ordinary tree spanning each prescribed pin
within it. Forbid each walk with value one on
the prescribed form from crossing that tree.

These tests are polynomial. Use fixed ordinary
paths from a reference site to one representative
of each prescribed pin. There are at most
$3q_{\max}$ paths. For each vector and start,
breadth-first search with one crossing parity
per path gives a shortest allowed walk to every
attainable end and parity vector. Try triples
with common ends and all four reference labels.
The parities decide the equations at representatives,
and the tree restrictions propagate them through
each pin. Replacing a walk by a shortest one with
these data preserves the equations and can only
help the length tests.

Each form is one on just two of the three vectors.
Thus the supports of $x,y,x+y$ are low by the pair
bounds. The labels change on at most $2K+1$ ordinary
edges. At most $K$ original stars are mixed, each
requiring at least two changes. One reader therefore
suffices for all three supports. The first two
lose by \eqref{eq:name}, hence so does the third,
giving the mark on ${\mathcal N}$.

\begin{lemma}[Fork certificates]\label{lem:forkrule}
For marked ${\mathcal L},{\mathcal M}$ let $B\subseteq U_{\mathcal L}$, $C\subseteq U_{\mathcal M}$
be disjoint. Suppose the three parts $B,C,\sites-(B+C)$
are low, connected and pairwise adjacent, with at
most $2K+1$ mixed ordinary edges. The fork rule
marks every name ${\mathcal N}$ with $P_{\mathcal N}\subseteq B+C$.
\end{lemma}
\begin{proof}
Each part has connected complement, so each binary
interface is a simple cycle. Thus the three-colour
interface has at each branch vertex exactly three
transitions, one of each pair. A degree-two vertex
uses just one pair. The interface has rank two by
Lemma~\ref{lem:dual}. It cannot consist of two
disjoint cycles since all three pairs occur.
Hence it is connected with two branch vertices.
For each pair its path cannot return to its
starting branch vertex since the pair occurs
only once there. We obtain three paths between
the two branch vertices.

Label the parts by $(1,0),(0,1),(0,0)$ respectively.
The differences along the three paths are the
three nonzero vectors. Each prescribed scalar
is constant on its trees, so no forbidden crossing
occurs. Each pair of paths has length twice the
order of one part, and the total length is the
number of mixed edges.
\end{proof}

A conflict is a marked name with marked complement,
including a marked self-complementary name. By soundness
a candidate with a conflict cannot hit a bramble of
order above $K$.

\subsection{Direct masks and progress}\label{sec:closure}

\subsubsection{Consequences of saturation}

We call the rules \emph{saturated} when neither rule can add a
mark. In what follows we use directness as a test the algorithm
can perform on an arbitrary set of sites, even if the set has
no name of its own.

Assume one candidate has been closed under the two
rules of Section~\ref{sec:rules}. A mask is \emph{direct}
if it is low and contained in $U_{\mathcal L}$ for some marked ${\mathcal L}$.
A low subset of a direct mask is direct. In particular
every component of a direct mask is direct, since the
orders of the components of any mask sum to its order.
If every component of a low mask $Z$ is direct then
every name ${\mathcal N}$ with $P_{\mathcal N}\subseteq Z$ is marked. Each
$1$-pin is connected and can be assigned to its
component. Use $\overline{\mathcal N}$ as the source in the
cover rule, taking the assigned components
themselves as the masks $Y_i$. Their total order
is at most $\ell(Z)$. In particular two complementary
direct masks give a conflict. For if $X\subseteq U_{\mathcal L}$
for a marked ${\mathcal L}$ then $P_{\overline{\mathcal L}}\subseteq \sites-X$,
so directness of $\sites-X$ marks $\overline{\mathcal L}$.

For the components $D_i$ of $\sites-B$, called exterior
components of $B$, we have
\begin{equation}
 \sum_i\ell(D_i)=\ell(B),\qquad
 \ell\Big(B\cup\bigcup_{i\in I}D_i\Big)
                       =\ell(B)-\sum_{i\in I}\ell(D_i) .
                                                                \label{eq:fill}
\end{equation}
These identities use the absence of edges between
distinct components. Each exterior component
has connected complement
when $B$ is nonempty and connected, since every other
exterior component touches $B$.

\begin{lemma}[Initialisation and filling]\label{lem:easy}
A connected low mask $B$ has at most one exterior
component that is not direct. It is itself direct if
$5\ell(B)+4\mu(B)<4(K+1)$. In particular this
holds if $\ell(B)\le\lambda$ and $\mu(B)\le\mu(\sites)/2$.
If $B$ is direct, one may fill any selection of
its direct exterior components and the result is
direct.
\end{lemma}
\begin{proof}
First suppose the mask and its complement are
connected, so its interface is a single cycle.
If its order is at most $\lambda$ and its mass
at most half, its mass is at most its order by
\eqref{eq:mass}. Thus $5\ell+4\mu\le9\lambda<
4(K+1)$. It has a name by Lemma~\ref{lem:pins},
marked at initialisation by \eqref{eq:init}.

For general $B$, at most one exterior component
has order greater than $\lambda$. If any exterior
component of order at most $\lambda$ has more
than half the total mass, its complement is
direct by the first paragraph. That complement
contains $B$ and all other exterior components.
These are low, hence direct.

Otherwise every exterior component of order at
most $\lambda$ is direct by the first paragraph
and has mass at most its order. This proves the
exterior bound. When $5\ell(B)+4\mu(B)<4(K+1)$,
fill all such components. By \eqref{eq:fill}
the quantity $5\ell+4\mu$ does not increase.
The enlarged mask is proper since $\mu(\sites)>K$,
and has connected complement. A name of this
mask is marked at initialisation. Thus $B$ is
direct. The particular case follows again by
\eqref{eq:mass}. This includes all singletons,
of order two and mass at most two.

Now let $B$ be connected and direct. Fill all direct
exterior components to obtain $B'$. Take a name
${\mathcal N}$ of $B'$ and a marked ${\mathcal L}$ with $B\subseteq U_{\mathcal L}$.
Each $0$-pin of ${\mathcal L}$ is connected, hence contained
in one exterior component of $B$. Assign those in
unfilled components to $Z=\sites-B'$ with name $\overline{\mathcal N}$.
For each distinct
filled component containing a $0$-pin use that whole
component once as $Y_i$ with a marked name covering
it. This takes at most $q_{\max}$ names. The total
tested order is at most $\ell(B)$ by \eqref{eq:fill}.
Thus ${\mathcal N}$ is marked by the cover rule. Every partial filling
also lies in its upper mask and is low.
\end{proof}

\begin{lemma}[Joining direct sets]\label{lem:wrap}
Assume there is no conflict. Let $B,C$ be disjoint
connected direct sets with an ordinary edge between
them. If $B+C$ is low and the fork $(B,C,\sites-(B+C))$
has at most $2K+1$ mixed ordinary edges, then $B+C$
is direct.
\end{lemma}
\begin{proof}
We enlarge $B,C$ by whole direct exterior components
of their union. This keeps the union low and
connected. Every mixed edge of a new fork was mixed
in the old one.

If an exterior component of $B+C$ touches only
$B$, it is also an exterior component of $B$.
If it is not direct, the different exterior
component of $B$ containing $C$ is direct by
Lemma~\ref{lem:easy}. Fill that component into
$B$ and conclude by containment. The same holds
with the sides interchanged. Thus we can assume
that every exterior component touching only one
side is direct. Fill each into the side it touches.

Every remaining exterior component touches both
sides. There is at least one, or the two sides
are complementary and direct. While there are at
least two, one of them, say $D$, is direct by
Lemma~\ref{lem:easy}. Take
$e(D,B)\ge e(D,C)$ by interchanging the sides.
Then
\[
   \ell(B+D)-\ell(B)=(e(D,C)-e(D,B))/2\le0 .
\]
The complement of $B+D$ is connected through $C$.
The three parts $B,D,\sites-(B+D)$ are connected
and pairwise adjacent, and all their mixed edges
were mixed in the current fork. Thus $B+D$ is
a low disk with a name by Lemma~\ref{lem:pins},
marked by Lemma~\ref{lem:forkrule}. Replace
$B$ by $B+D$ and repeat.

With just one exterior component left the current
three parts again satisfy Lemma~\ref{lem:forkrule}.
The union is a low disk with a marked name.
The original union is direct by containment.
\end{proof}

\subsubsection{Progress along a path of the disk tree}

If $\sites$ is direct then a marked ${\mathcal L}$ has $U_{\mathcal L}=\sites$.
Its complement is initialised, a conflict. In the
absence of conflict make the following query, keeping
the marked names fixed for its duration.

\begin{definition}[Progress]\label{def:progress}
Find an affordable passage
\begin{equation}
 \varnothing=X_0\subsetneq X_1\subsetneq\cdots
       \subsetneq X_s=Z\subsetneq \sites,\qquad
 X_i-X_{i-1}\subseteq D_i\subseteq Z
 \quad\text{for direct }D_i ,                                 \label{eq:progress}
\end{equation}
where $Z$ is low and has a component that is not direct.
If no such passage exists, report this fact.
\end{definition}

\begin{theorem}\label{thm:outer}
If the problem of Definition~\ref{def:progress} can be solved in
polynomial time, then so can \textnormal{\textsc{Planar Treewidth}}. The reduction
uses polynomially many queries, each of polynomial size.
\end{theorem}
\begin{proof}
\emph{Adding a mark.} Under the bramble assumption every direct mask loses by
\eqref{eq:name}. Each movement has a bit since its mixed
stars are among those of the affordable step. It loses
by containment in $D_i$. The bit is thus preserved along
the passage and the returned $Z$ loses.

Take a component $C$ of $Z$ that is not direct. Each
of its mixed stars uses a transition of $\delta(Z)$,
so it has a bit, and it loses. Fill all direct exterior
components of $C$ to obtain $C'$. The boundaries of all
these masks are contained in $\partial_G C$ by
\eqref{eq:fill}, since every cut edge in question lies
in $\delta(C)$. One common reader proves loss of $C'$.
It is connected, low and has at most one exterior
component by Lemma~\ref{lem:easy}. It cannot be direct,
since then so would be its low subset $C$. Pick any name
of $C'$ and mark it. This is sound and supplies a new
mark. Close the rules again. This includes $C'=\sites$,
which gives a conflict.

\emph{When no further mark can be made.}
Suppose that, for some candidate, neither a conflict nor progress
is possible. Assume $\tw(G)<K$ for a contradiction.
Root the disk tree of Lemma~\ref{lem:disks}
at a centroid for the site masses of this candidate.
This is a fork since each leaf has mass at most two.
Every outward disk has mass at most $\mu(\sites)/2\le3K/4$.
Every such disk of order at most $\lambda$ is direct by
Lemma~\ref{lem:easy}.

Call an edge high when its order is above $\Lambda$. High
edges form vertex-disjoint paths since three high
orders would exceed $2K+2$ at a fork. A leaf edge
has order two. At a fork with two high edges the
third order is at most
\[
                        2K+2-2(\Lambda+1)=2(K-\Lambda)\le\lambda.
\]

Figure~\ref{fig:high} illustrates the reason for using passages.
We can process a whole path without finding a name for any of its
high cuts. Only the branches leaving the path have to be direct.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1.04cm,y=1cm]
\draw[line width=1.6pt] (0,0)--(8,0);
\foreach \x/\lab in {0/i_0,2/i_1,4/i_2,6/i_3,8/i_4}{
\node[point,label=below:$\lab$] at (\x,0) {};}
\foreach \x/\y/\a/\b/\n in {0/0/-1.2/1/1,0/0/-1.2/-1/2,2/0/2/1.35/3,4/0/4/1.35/4,6/0/6/1.35/5,8/0/9.2/1/6,8/0/9.2/-1/7}{
  \draw (\x,\y)--(\a,\b);
  \node[draw,circle,fill=white,inner sep=2pt] at (\a,\b) {$D_{\n}$};}
\draw[-{Stealth[length=2.2mm]}] (.45,-.96)--node[below]{order of the steps}(7.55,-.96);
\end{tikzpicture}
\caption{A maximal path of high edges, drawn thick. Each circle
stands for a low branch. Just before $D_4$ is added, the old set
is $D_1+D_2+D_3$. The cost of the step is given by the fork at
$i_2$. The first and last steps use only two classes.}\label{fig:high}
\end{figure}

We prove inductively that every low outward disk is
direct. This holds for leaves by the preceding bounds.
Two high children make the disk itself of order at
most $\lambda$. With two low children, move them in turn.
The first step pays just a binary cut, and the second
uses the affordable fork. With one high child, follow
the high path down to its far endpoint. Move the two
low children there first. Then move the side disks in
order back along the path and finally the low sibling
at the original fork. The two far children and the
sibling are direct by induction. All intervening side
disks have order at most $\lambda$ and are direct. After the
first binary move every step uses the fork whose
branches are the accumulated past, the moving disk
and the remaining sites. In both constructions every
movement certifies itself inside the resulting disk.
As the disk is connected, proper and low, failure of
directness would give progress.

At the root, if no incident edge is high, move its three
outward disks. Otherwise traverse the maximal high path
through the root, even if the root is one endpoint. Use
one pair of endpoint disks, the intervening side disks,
then the opposite pair. All of these disks are outward
and direct. The extreme steps use binary cuts and the
others use forks. Just before the last group $\lastgroup$,
the state $\sites-\lastgroup$ is proper and low, and all its movements
certify themselves inside it. In the absence of progress
the disk $\sites-\lastgroup$ is therefore direct. Take a marked
${\mathcal L}$ covering $\lastgroup$. Then $P_{\overline{\mathcal L}}\subseteq \sites-\lastgroup$,
so the cover rule marks $\overline{\mathcal L}$, a conflict.

\emph{Correctness of the reduction.}
Consequently any candidate stopping without conflict
and without progress proves $\tw(G)\ge K$.
Conversely if a bramble above $K$ exists, the carving
test fails or one candidate hits it. At that candidate
all deductions certify losses, so it cannot encounter
conflict. Thus if the carving succeeds and all candidates
reach conflict, then $\tw(G)<K$. There are
polynomially many candidates and names, and at most
one more query per candidate than its number of names.
Each other operation takes polynomial time.
\end{proof}

\section{Sweeps and gains}\label{sec:sweep}

The definition of progress involves two choices. We have to choose
the last mask $Z$, and we have to find a passage to $Z$.
We shall show that a polynomial number of minimum cuts suffices
for the first choice. For the second, we start at $\sites-Z$, add
groups of sites, and stop as soon as the cut has become cheaper.
The following observation explains why it suffices to do this. If we have
reached a minimum among the sets between our starting and present
positions, we can add the present position to every remaining set
of a solution without increasing the cost of any step.
This is the union operation of Lemma~\ref{lem:projection}.

\subsection{States and steps}\label{sec:states}

We first give the definitions in a somewhat more general setting.
Let $\sites$ be a finite set of $n_{\rm s}$ sites. Let $P,T_*$ be disjoint sets of
sites, fixed on the old and future side, respectively. Put
$A=\sites-(P+T_*)$. The sites of $A$ are called \emph{free}.
A \emph{state} is the set of old sites. Thus the possible states
are the sets in $[P,\sites-T_*]$. A \emph{sweep} is a passage
from $P$ to $\sites-T_*$.

A \emph{demand} is a nonempty subset of $\sites$ with a positive integer
weight. Several demands can have the same set of sites. The sites of
a demand are also called its \emph{arguments}. We say that a
demand \emph{sees} a set if it has an argument in that set, and
that it sees several sets if it sees each of them. A demand
is mixed at $X$ if it meets $X$ and $\sites-X$. It is mixed on a step
$X\to Y$ if it meets at least two of
\[
                            X,\quad Y-X,\quad \sites-Y.
\]
Write $c(X)$ for the sum of the weights of the demands mixed
at $X$. The cost of a step is the weight of the union of the two
sets of mixed demands at its ends. We are given a hereditary
family $\perm\subseteq 2^A$ of allowed groups. That is, if
$B\in\perm$ and $B'\subseteq B$, then $B'\in\perm$. Each movement
$Y-X$ must belong to $\perm$. We omit empty steps. Whenever we
optimise over full sweeps, every singleton is allowed.

For the application, the demands consist of the pairs of sites
joined by ordinary edges, and the sets of sites on certain facial
rims. A related geometric problem asks for a sweep between curves
of minimum possible maximum length, the homotopy height
problem~\cite{cdo,op}. Here a state can have several boundary
components, and a single step can move many sites at once.

\subsubsection{Breaking ties}

We shall compare passages in more than one direction. For this
reason we use two successive refinements of the integer costs.
The first distinguishes cuts. The second distinguishes steps,
including the identities of the sites that move.

We assume that the ordinary graph is connected, that every ordinary
edge has positive weight, and that at least one site remains fixed.
Order the nonloop ordinary edges, giving parallel edges separate
coordinates. With $[\,\cdot\,]$ denoting a truth value in
$\{0,1\}$, define the following \emph{refined prices}, ordered
lexicographically.

\[
 \begin{split}
 f(X)&=\big(c(X),([\text{$e$ cut at $X$}])_e\big),\\
 d(X,Y)&=\big(\text{total integer step cost},
                   ([\text{$e$ mixed on the step}])_e\big).
 \end{split}
\]
Equivalently each ordinary weight carries an extra unit
in its own coordinate. Faces have no extra coordinates.
All sums, differences and inequalities on these prices
use the ordered additive group of such vectors. Cut
symmetry includes the extra coordinates. Knowing the
ordinary cut of $X$ determines all its bits after fixing
one of them, by connectedness. Thus the only different
sets of the same refined price are complements. In
particular different comparable states of any interval
used here have different refined prices. The same holds
for a group and any proper allowed enlargement.

Let $\operatorname{index}$ be a bijection from $\sites$ to
$\{0,\ldots,n_{\rm s}-1\}$, fixed throughout the algorithm for the
piece. Put
$\nu(S)=\sum_{v\in S}3^{\operatorname{index}(v)}$,
and choose a sign $\sigma\in\{+1,-1\}$. Our
\emph{signed prices} append one last coordinate.
For $B=Y-X$ take
\begin{equation}
 \begin{split}
  w(X)&=(f(X),\sigma\nu(X)),\\
  d_s(X,Y)&=
  \begin{cases}
     (d(X,Y), \nu(Y)+\nu(B))&(\sigma=+1),\\
     (d(X,Y),-\nu(X)+\nu(B))&(\sigma=-1).
  \end{cases}
 \end{split}                                                   \label{eq:prices}
\end{equation}
We call $d_s(X,Y)$ the \emph{key} of the step $X\to Y$.
A stationary step has $d_s(X,X)=w(X)$. In the last coordinate
the digits of a future, old and moving site, in that order, are $0,1,2$ in positive sign and $0,-1,1$ in
negative sign. The highest numbered site with
different digits decides a comparison in this
coordinate, also with negative digits. In
particular a key identifies a step.

Reversing a passage and complementing its states
exchanges the signs and shifts all signed prices
by the constant $-\sigma\nu(\sites)$ in the last
coordinate. For a price function $g$ we use $g(X)$ for the state price
and $d_g(X,Y)$ for the step price. This convention also applies
when $g$ is not symmetric. The reversed prices at $Z\subseteq Z'$ are
$g(\sites-Z)$ for the state and $d_g(\sites-Z',\sites-Z)$ for
the step. Under reversal the intersection and union operations exchange roles.
Adding
the same disjoint set to every state also shifts
the site code by a constant. We keep track of
common shifts when changing coordinates.
For $B\ne\varnothing$ the key of a step is strictly larger than
the signed prices of both endpoints. Indeed, the step pays all
demands mixed at either endpoint, and the last coordinate breaks
any remaining tie. A \emph{gap} is a visited
state, including either end. A \emph{peak}
is the unique step of largest key on a nonempty
passage.

All price computations use polynomially many bits.
When a directed cut or a length computation requires
a scalar, take successive coordinates as digits with
a base larger than twice the sum of absolute bounds
on all the relevant coefficients, allowing negative
digits. In a cut computation one can take these
bounds over every configuration of the cut variables.
Enumeration will use only bounded portions of prices.
In particular, we never loop over all refined
values or over all site codes.

\subsection{Projecting a passage}

The next lemma is an uncrossing argument. Related arguments occur
in monotonicity proofs for graph searching~\cite{bs,st93}, in the
proof of the existence of linked tree decompositions~\cite{thomas,bd}
and in shifting separations~\cite{do}. The inequalities for the
mixed demands are the sweep inequalities of~\cite[Corollary~3.2]{VZ}
in the present notation. We also need them for the coordinates
used to distinguish steps.

\begin{lemma}[Projections]\label{lem:projection}
The state price $w$ is submodular. Projecting each step down
by intersection or up by union preserves permission, and
\begin{align}
 d_s(X\cap Z,Y\cap Z)&\le d_s(X,Y)+w(Z)-w(Y\cup Z),\label{eq:meet}\\
 d_s(X\cup Z,Y\cup Z)&\le d_s(X,Y)+w(Z)-w(X\cap Z).\label{eq:join}
\end{align}
This holds also before appending the last coordinate.
\end{lemma}
\begin{proof}
A demand on a state costs its weight times the maximum bit
minus the minimum bit. Both the maximum and the negative of
the minimum are submodular. A step pays the upper cut plus
the demands contained in $Y$ meeting both $X$ and $Y-X$.
Each such extra term after intersection was already present.
This and submodularity at $Y,Z$ give \eqref{eq:meet} for the
refined price. Use the lower cut and the extra demands wholly
outside $X$ for \eqref{eq:join}. For the last coordinate the signed state term is modular,
i.e., its submodularity inequality is an equality. Evaluating it on a step
at its larger value preserves both inequalities.
For example under intersection the increase of
$-\nu(X)$ is at most that of $-\nu(Y)$ since
$X-Z\subseteq Y-Z$. Under union use
$Z-Y\subseteq Z-X$ for the positive sign.
The moving set only shrinks, and its term is zero
on states. This also proves heredity of permission
under projection for a hereditary family.
\end{proof}

Every state minimum on an interval is unique. Indeed minimisers
are closed under meet and join and distinct comparable states
have different prices. To compute a minimum we use Lawler's reduction of a hypergraph cut
to a directed cut~\cite{lawler}. Represent each site by a node,
with membership in the source side denoting one. For a demand $e$
introduce nodes $a_e,b_e$ and arcs $x a_e$ and $b_e x$ of large
capacity for every $x\in e$. Give the arc $a_e b_e$ the weight of
$e$. If $e$ meets both sides this arc crosses the cut. Otherwise
both auxiliary nodes can be put on the side containing $e$.
Prescribed bits are enforced by arcs from the source or to the
sink. Here a large capacity exceeds the sum of all finite charges.
Linear terms of either sign can be added by source or sink arcs,
up to an additive constant. This deals also with the site
coordinate. The network need not be planar.

The projections apply unchanged
to fixed-argument demands. In particular with a fixed
old argument a mixed charge is $1-[D\subseteq X]$,
using the lower state on a step. With a fixed future
argument it is $[D\cap X\ne\varnothing]$, using the
upper state. Here $D$ denotes the remaining arguments
and prices are in units of the weight.

\subsubsection{An example}

Consider the path in Figure~\ref{fig:projection}. Only $s$ is fixed
old and only $t$ is fixed future. We charge the four ordinary edges
with the weights shown. For brevity we omit $s$ when writing a
state and show only the integer costs. The minimum cut is
$M=\{a,c\}$, of price one. Suppose the sites are moved in the
order $b,a,c$. Intersecting the successive states with $M$ gives
the movements $a,c$, and taking the union with $M$ gives the
movement $b$. We obtain a sweep through $M$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1.36cm,y=1cm,>=Stealth]
\foreach \x/\lab in {0/s,1/a,2/c,3/b,4/t}
  \node[draw,circle,inner sep=0pt,minimum size=17pt] (n\x) at (\x,0) {$\lab$};
\foreach \x/\y/\w in {0/1/5,1/2/4,2/3/1,3/4/6}
  \draw (n\x)--node[above]{$\w$}(n\y);
\draw[dashed] (2.5,-.4)--(2.5,.65);
\begin{scope}[xshift=-1.85cm,yshift=-1.38cm,x=2.54cm]
\node[anchor=east] at (-.35,0) {original};
\node[anchor=east] at (-.35,-1.06) {through $M$};
\foreach \x/\lab/\aux in {0/\varnothing/\varnothing,1/{\{b\}}/{\{a\}},2/{\{a,b\}}/{\{a,c\}},3/{\{a,b,c\}}/{\{a,b,c\}}}{
  \node (u\x) at (\x,0) {$\lab$};
  \node (l\x) at (\x,-1.06) {$\aux$};
}
\foreach \x/\y/\orig/\new in {0/1/12/9,1/2/16/5,2/3/11/7}{
  \draw[->] (u\x)--node[above] {$\orig$}(u\y);
  \draw[->] (l\x)--node[above] {$\new$}(l\y);
}
\draw[decorate,decoration={brace,mirror,amplitude=3pt}] (0,-1.36)--(2,-1.36)
 node[midway,below=4pt] {intersection with $M$};
\draw[decorate,decoration={brace,mirror,amplitude=3pt}] (2.05,-1.36)--(3,-1.36)
 node[midway,below=4pt] {union with $M$};
\end{scope}
\end{tikzpicture}
\caption{Projecting a sweep through a minimum cut. Edge labels on
the path are weights. Labels on the arrows are step costs. The
largest step cost decreases from $16$ to $9$.}\label{fig:projection}
\end{figure}

For example, the step that moves $a$ in the original sweep pays
for all four edges. Indeed $s,b$ are old, $a$ moves, and $c,t$ are future.
After intersection the same movement pays only for $sa$ and $ac$.

\subsection{Reachable minima}\label{sec:support}

A \emph{cap} is an upper bound on the price of each step. Unless we
specify a strict inequality, a step at the cap is permitted. A
passage is \emph{permitted} if each of its movements is allowed.
A \emph{gain} at $S$ is a permitted passage starting at $S$ and
ending at a state of
strictly smaller \emph{refined} price. We say $S$ is \emph{fixed}
in a direction at a stated bound if there is no such
gain in that direction respecting the bound. A set
$U$ is \emph{supported from $S$} at a given cap if it
is reachable under the cap and minimises on $[S,U]$.
We specify whether we use the refined or the signed price.
To say that a state \emph{minimises on} an interval means that its
price is minimum among all states of that interval. At a fixed starting position
a relative price means that the starting state price
has been subtracted.

\begin{lemma}[Supported union]\label{lem:supported}
If a passage from $S$ at cap $B$ reaches $W$, intersecting it
with the minimum $M$ on $[S,W]$ supports $M$. This operation
retains every $I\in[S,W]$ minimising on $[S,I]$, in the sense
that $I\subseteq M$. Supported positions at a common base and
cap are closed under union. Also, if $I$ minimises on $[S,I]$
and $U$ on $[I,U]$, then $U$ minimises on $[S,U]$.
\end{lemma}
\begin{proof}
Use \eqref{eq:meet}, since every subtracted union has cost at
least $w(M)$. For retention,
\[
 w(M\cup I)-w(M)\le w(I)-w(M\cap I)\le0 .
\]
Uniqueness gives the inclusion. Given supported $U,U'$, follow
the first passage, then unite the second with $U$. The subtracted
meets in \eqref{eq:join} belong to $[S,U]$. The minimum up to
$U\cup U'$ contains both by retention. Finally, for $Z\in[S,U]$
use
$w(Z)\ge w(Z\cap I)+w(Z\cup I)-w(I)\ge w(U)$.
\end{proof}

\subsection{A canonical order for gains}

We want to combine parts of optimal sweeps. There is a related
issue in the use of typical sequences by Lagergren and
Arnborg~\cite{la} and Bodlaender and Kloks~\cite{bk}, and in the
merge dominator lemma of Bodlaender, Jaffke and Telle~\cite{bjt}.
There the sequences describe sizes of bags or cuts and can be
extended by repeating terms. Here the identity of a step matters.
The property of passing through a minimum has a counterpart in
the dominant schedules of Jin et al.~\cite[Lemma~3.13]{jin} for
peak memory minimisation. We shall also need optimality when the
first position of smaller price is unspecified.

Sort the keys of a passage in decreasing order. Compare the resulting lists lexicographically,
preferring the shorter after an equal prefix.
We call the minimising passage a \emph{sorted optimum}.
A list determines the
passage since its steps can be put in chronological
order by inclusion. Every fixed subpassage of a sorted
optimum is sorted optimal between its ends. Indeed
comparison of the sorted lists is preserved under
adding a common multiset. The primary reason for
using these keys is the following assertion about
\emph{variable} ends.

The following lemma applies also to other refined
prices satisfying the two projections, using the
same last coordinate. It allows ties between
comparable states before that coordinate. In such
a case use signed prices for interval minima and
refined prices for savings.

\begin{lemma}[Canonical gains]\label{lem:gaps}
In an increasing interval starting at $S_0$,
consider either of the following optimisation problems.
\begin{enumerate}
\item Go to the prescribed upper endpoint.
\item Go to any position of refined price strictly
below $\theta$, where $\theta\le f(S_0)$.
\end{enumerate}
Whenever feasible, the sorted optimum visits the
minimum on the interval between any two of its
gaps. From any gap $S$ before the target, if
a gain exists in the remaining domain, the passage
to the first cheaper gap $R$ is the unique least
gain from $S$. Also $R$ minimises on $[S,R]$
and $S$ minimises the refined price up to the
predecessor of $R$.

Consequently any sequence of successive least gains
reaching the prescribed end in the first problem,
or stopping at its first crossing of the threshold
in the second, is itself the sorted optimum.
For a full sweep the gap assertions apply in both
directions.
\end{lemma}
\begin{proof}
Every subpassage is optimal for its fixed ends.
If an interval minimum $M$ is absent, intersect
the subpassage with $M$ and follow by uniting it
with $M$. A step $X\to Y$ with $Y\subseteq M$ or
$M\subseteq X$ is kept once. Otherwise both copies
drop strictly in signed price by \eqref{eq:meet}
and \eqref{eq:join}, since $Y\cup M\supsetneq M$
and $X\cap M\subsetneq M$. At least one step has
this latter property. This contradicts optimality.

In the first problem, if a gain exists then
the minimum up to the upper endpoint is cheaper
than $S$. In the second the passage itself must
still save, since an optimal passage stops when
it first meets its target. Hence $R$ exists.
The assertion about $R$ follows from the minimum
just proved. Before $R$ no state in the interval
from $S$ to the predecessor of $R$ can have smaller
refined price than $S$. For the original cut prices
this gives the stated minimum at $S$.

Let $\pi$ be the passage from $S$ to $R$.
Take a least gain $\gamma$ from $S$, with end $M$.
This end minimises on $[S,M]$. Otherwise project
$\gamma$ by intersection with that minimum. The
result still saves, and every step with changed
upper end drops strictly in signed price or is
deleted, by \eqref{eq:meet}.

Insert $\gamma$ at $S$ and follow the old suffix
united with $M$. In the first problem this preserves
the endpoint. In the second the old end $Z$ gives
a new end with
\[
 f(Z\cup M)\le f(Z)+f(M)-f(Z\cap M)\le f(Z)<\theta .
\]
Every replayed step whose lower end changes
drops strictly or is deleted, by \eqref{eq:join}.
This includes every step of $\pi$, since no gap
through the predecessor of $R$ contains $M$.

Suppose $\gamma$ has smaller sorted list than
$\pi$. Cancel their common initial keys in sorted
order. Each cancelled step is identical in the two
passages. Its upper end is contained in $M$, so
its replay is stationary and deleted. The inserted
copy merely replaces it. The largest remaining key
of $\pi$ exists and exceeds all remaining inserted
keys. All remaining keys of $\pi$ drop strictly
or disappear on replay. The steps after $R$ can
only improve. This contradicts optimality and proves
that $\pi=\gamma$.

Iteration gives the assertion about successive
least gains. Reversal and complementation give
the other direction for fixed ends.
\end{proof}

We refer to the first saving from a gap and its
passage as a \emph{departure}. Suppose we follow
successive departures as long as every step of
each departure is strictly below a fixed refined
cap. Their endpoints minimise all the way back to
the initial gap, by composition. At the final such
endpoint no further gain is possible below that cap,
by Lemma~\ref{lem:gaps}.

\subsection{The gain problem and its groups}\label{sec:instances}

Fix a closed candidate without a conflict as in
Section~\ref{sec:closure}. The sites are the edges
of the original graph and the demands are the
ordinary medial edges and the charged star faces.
Use the weights in \eqref{eq:constants}. In
particular $\omega$ exceeds the total number of charged
faces, so the number of paid ordinary edges has
priority even at states far above the width bound.

\begin{definition}[Marked gain search]\label{def:search}
Let $P_0$ be a nonempty set of sites connected by ordinary edges.
The sites in $P_0$ are \emph{immutable}, i.e., they cannot move.
Initially $P=P_0$ is fixed old, no sites are fixed future, and
$A_0=\sites-P_0$ is the set of free sites.
Use positive sign. For each movement $B$ require
\begin{equation}
  B\subseteq D\subseteq A_0\cap U_{\mathcal N},\qquad
          c(D)\le C_{\Lambda}\quad\text{for some marked }{\mathcal N} .
                                                           \label{eq:marked}
\end{equation}
Find any gain from $P$ with every step affordable,
or certify absence. Equivalently, on refined steps
use the strict cap $\mathfrak b=(C_{K+1},\mathbf0)$.
\end{definition}

A step of integer cost $C_{K+1}$ has a nonnegative vector of
ordinary edge coordinates. Consequently the strict cap excludes
every such step. A set $D$ witnessing~\eqref{eq:marked} is called a \emph{cover}
of $B$. Thus the allowed family $\perm$ consists of all subsets of
direct sets contained in $A_0$. In particular, permission
is hereditary. It includes every direct free set
and hence every free singleton. For each marked
name a minimum cut in $[B,A_0\cap U_{\mathcal N}]$ suffices
to test its condition, when this interval exists.
During one search we keep these same tests
throughout, including in all smaller domains.
In a domain $D'$ only movements contained in
$D'$ are possible, but their covers may use all
of $A_0$.

\subsubsection{The initial calls}

Every component added at a minimum above an old set
connects to that set if it has an exterior edge. Indeed
deleting a detached component saves its entire ordinary
boundary. A monochromatic old rim touching it lies wholly
inside it, so no face newly charges. We use this argument
also in reverse.
We work with the original drawing. Each component
of $P$ may be contracted along an ordinary tree
for a drawing argument, keeping loops to separate
faces and retaining the original identifiers for
cost and permission tests. Such a component will
always stay together, even when it changes label.
The same is true of its ordinary tree in each
boundary construction.

\begin{lemma}\label{lem:shrink}
At a supported advance in a marked search the restriction
of permission to the remaining sites equals permission
recomputed with the remaining free set.
\end{lemma}
\begin{proof}
Let $Y$ minimise on $[P,Y]$ and let $D$ be a cover
disjoint from $P$. Apply submodularity to $D,\sites-Y$.
By symmetry and priority of the integer coordinate,
\begin{equation}
            c(D-Y)\le c(D)+c(Y)-c(Y-D)\le c(D).             \label{eq:posi}
\end{equation}
Here $Y-D\in[P,Y]$. The smaller cover stays in the
same upper mask, and the reverse implication uses the
original cover unchanged.
\end{proof}

If $A_0=\varnothing$ or $c(P)\ge C_{K+1}$, there is no
affordable gain. Otherwise try each whole ordinary
component of $A_0$ that is allowed. Moving it gives
a gain with no refined step surcharge. A wholly future
rim stays in one such component and an ordinary exit
to $P$ disappears. Thus after these tests we may
suppose no such component is allowed.

\subsubsection{Groups in a restricted problem}

\begin{lemma}\label{lem:groups}
In a sorted optimum on any interval, each movement
$B$ is connected and strictly minimises $f$ among
its allowed supersets within the interval's free set.
\end{lemma}
\begin{proof}
Use positive chronology, reversing and complementing
if necessary.
Split any disconnected group into its ordinary components.
A formerly monochromatic moving rim stays together along
ordinary edges, so no new demand is paid. In \eqref{eq:prices}
the upper set only shrinks, and every new moving
set is a proper subset of the old one. Hence each
new key is strictly smaller, proving connectedness.

Write $L,B,C$ for the past, group and remaining future.
Suppose $U\supsetneq B$ minimises the refined cost on $[B,U]$
strictly against every proper subset in that interval,
and $U$ is free and allowed. Intersect the earlier portion
with $\sites-U$, move $U$ and unite the suffix with $U$. On any
changed prefix step with upper end $S$, the refined price
change is at most
\[
                        f(U)-f(U-S)<0 ,
\]
by \eqref{eq:meet} and symmetry. On a changed suffix step
with lower end $S$ it is at most $f(U)-f(U\cap S)<0$.
On the group step the change is at most $f(U)-f(B)$.
Indeed a newly charged demand becomes cut by $U$ and
was uncut by $B$, and a demand ceasing to be cut by the
group is now wholly moving. This is a contradiction.

Any cheaper allowed superset would give such a $U$
by taking a minimum on the interval between $B$ and
that superset. The minimum is unique and the family
of permitted movements is hereditary. There is no
refined tie on proper inclusion since every allowed
superset misses the original immutable sites.
\end{proof}

\begin{lemma}[Erasure]\label{lem:erasure}
In either time direction at a gap of a sorted optimum on
an interval, let $D$ be a whole ordinary component of the
old shore, within the interval's free sites and allowed.
The next group $B$ has no ordinary edge to the rest of
the old shore.
\end{lemma}
\begin{proof}
Suppose it has such an edge. Then $D$ has an edge to
the remaining future. Otherwise every exit of $D$ is
to $B$. Filling it into $B$ strictly decreases $f(B)$
by the rim argument. To see that $B+D$ is allowed,
take a connected direct cover $E$ of $B$ in $A_0$,
using the component containing $B$ in any cover.
Every component of $\sites-E$ meeting $D$ lies entirely
inside $D$. It is low by \eqref{eq:fill} and direct
by containment in a direct cover of $D$. Fill all
these components into $E$ by Lemma~\ref{lem:easy}.
The new cover is still in $A_0$. The movement $B+D$
itself is free in the interval, contradicting
Lemma~\ref{lem:groups}.

Erase $D$ from the history up to this gap, move $B$, then
move $D$. Every changed earlier step saves an ordinary edge.
From an already old or moving site of $D$ follow a path in
$D$ to the stated future exit. The path including that exit
is now wholly future and had a mixed edge before. Any
monochromatic demand affected by erasure was wholly in the
old shore at the given gap. Its connected rim is in a single
old component, and it stays monochromatic. The same check
applies on the two replacement steps. Moving $B$ now saves
the edge of $D$ to the future, and moving $D$ saves the edge
of $B$ to the rest of the old shore. Both are strict refined
drops below the former step of $B$. The permissions hold
by heredity and the assumption on $D$. This is a contradiction.
\end{proof}

\subsubsection{Uniform bounds from the original marks}

Say that a number is \emph{bounded} if it is at most
an absolute constant. In particular it must be independent
of the number of times we restrict the domain.

\begin{lemma}\label{lem:small-free}
On a shore of order at most $2(K+1)$ there are at
most three disallowed components contained in $A_0$.
\end{lemma}
\begin{proof}
Each such component has $5\ell+4\mu\ge4(K+1)$,
by Lemma~\ref{lem:easy} for a low component
and by the definition of $\Lambda$ otherwise.
Four are impossible since the total is at most
\[
           10(K+1)+6K < 16(K+1).
\]
\end{proof}

\begin{lemma}[Small additions at direct sets]\label{lem:group-pack}
Let $B\subseteq A_0$ be a connected direct set which
minimises $f$ among all its allowed supersets in $A_0$.
It has at most two exterior components. In any family
of pairwise disjoint sets in $A_0-B$, for all but at
most three members, every nonempty subset $Y$ of that
member satisfies
\[
                            f(B+Y)>f(B).
\]
\end{lemma}
\begin{proof}
Any direct exterior component missing the original
fixed set $P$ could be filled into $B$ at strict
saving by Lemma~\ref{lem:easy}. At most one component
meets $P$ and at most one is not direct.

For each failure take a nonempty witness $Y$.
By refinement $f(B+Y)<f(B)$, so
$\ell(B+Y)\le\ell(B)$. Consequently
\[
                \ell(Y)\le e(B,Y),\qquad
                \sum_Y\ell(Y)\le2\ell(B)\le2\Lambda .
\]
Thus at most three witnesses can have order
greater than $\Lambda/2$.

Suppose some witness $Y$ has order at most
$\Lambda/2$. First assume all its components
are direct. Their order increments on addition
to $B$ are independent, since they are pairwise
nonadjacent. A component $C$ of negative increment
gives a cheaper allowed enlargement by
Lemma~\ref{lem:wrap}. Indeed it touches $B$,
$B+C$ is low and
\[
        \ell(B)+\ell(C)+\ell(B+C)\le
              2\Lambda+\floor{\Lambda/2}\le2K+1.
\]
Thus all increments must vanish by their
nonpositive sum. Adjoin the components in turn.
Each touches $B$ and the same calculation at
unchanged order gives directness at each step.
This contradicts $f(B+Y)<f(B)$.

It remains that some component $D$ of $Y$ is
not direct. Its mass exceeds half the total
by Lemma~\ref{lem:easy}, so each of its exterior
components has less than half and order at most
$\lambda$, hence is direct. There can be no
other witness $Y'$. The component of $B+Y'$
containing $B$ misses $D$, hence lies in one
of these direct masks. It is low and no more expensive
than $B+Y'$, since removing the other components
strictly decreases order whenever any are removed.
Thus it is an originally allowed strict improvement
over $B$, a contradiction.
\end{proof}

\subsection{Finding a progress terminal by a minimum cut}\label{sec:progress}

We now show that an algorithm for marked gain search suffices.
We first eliminate the apparent need to try all possible last masks
of a passage. The extra excluded site $t_0$ below ensures that a
minimum cannot be the whole set of sites.

For the original medial graph use positive sign
and $w(X)=(f(X),\nu(X))$. All passages in this
section have refined steps strictly below
$\mathfrak b$, precisely the affordable ones.
A progress passage is as in
Definition~\ref{def:progress}. In particular each
movement must have a direct cover \emph{inside} the
chosen endpoint. We first list possible endpoints,
without testing reachability.

\begin{theorem}\label{thm:terminal}
If progress is possible, an endpoint $Z$ of minimum
$w$ among all progress passages is a disk. It is the unique
minimum of $w$ in an interval
\begin{equation}
                      [P_{\mathcal N},U_{\mathcal N}-\{t_0\}]                     \label{eq:terminal}
\end{equation}
for an unmarked name ${\mathcal N}$ and one site $t_0$.
In particular polynomially many minimum cuts suffice
to list candidates including this endpoint.
\end{theorem}
\begin{proof}
We first record a projection rule. If $I\subseteq Z$
minimises $w$ on $[I,Z]$, intersect a passage to $Z$
with $I$. Inequality~\eqref{eq:meet} preserves the
cap since every subtracted union is in $[I,Z]$.
For every old certificate $D_i\subseteq Z$, use
$D_i\cap I$. This remains within its marked upper
mask and is low since
\[
          c(D_i\cap I)
       \le c(D_i)+c(I)-c(D_i\cup I)\le c(D_i)
\]
by priority of the integer coordinate. Suppress repetitions.

If $Z$ is disconnected, take a component $C$ that
is not direct. It is low and strictly cheaper than $Z$.
It minimises on $[C,Z]$. Indeed each other component
has its exits to the exterior of $Z$, and deleting any
whole such component from $Z$ cannot create a mixed
rim. More generally, at $C$ a mixed rim cannot meet
a different component of $Z$ without also meeting the
exterior, where sites remain future. Thus no charge
at $C$ disappears on $[C,Z]$. The projection onto $C$
contradicts the choice of $Z$.

If $Z$ has at least two exterior components and one
is direct, add that component in a single step.
No formerly unmixed demand becomes mixed on this
step. A rim wholly outside $Z$ stays within one
exterior component. The binary cut at the end strictly
decreases in refined price, by an ordinary exit.
The new terminal is still proper and low and cannot
be direct, since its low subset $Z$ would then be
direct. It is connected, contradicting minimality.
By Lemma~\ref{lem:easy} at most one exterior
component can be left. Thus both shores are
connected and their interface is a single cycle
by Lemma~\ref{lem:dual}.

Take a name ${\mathcal N}$ of $Z$ by Lemma~\ref{lem:pins}.
It is unmarked. Choose $t_0\in \sites-Z$. Let $M$ be the
unique minimum in \eqref{eq:terminal}. It is low by
the feasible competitor $Z$. Put $I=Z\cap M$.
For any $I\subseteq A\subseteq Z$ we have $A\cap M=I$
and $A\cup M$ in \eqref{eq:terminal}. Submodularity
gives
\[
           w(I)-w(A)\le w(M)-w(A\cup M)\le0 .
\]
Thus we can project to $I$, which is also low.

Since $M-I\subseteq T_0$, use the third assertion of
Lemma~\ref{lem:pins} to continue from $I$ to $M$.
Indeed deleting any subset of $T_0$ from $M$ stays
in the interval and a strict decrease in order would
strictly decrease $w$ by priority of order. Each new movement has a low cover in
$M\cap T_0$, direct by the all-zero name. The old
certificates after projection are contained in $I$.
The resulting end $M$ is proper by $t_0$, and if all
its components were direct, the cover rule would
mark ${\mathcal N}$. It is therefore a progress terminal. By
the choice of $Z$, $w(Z)\le w(M)$, so uniqueness
in the interval gives $M=Z$. The cut computation
was given in Section~\ref{sec:sweep}.
\end{proof}

\subsubsection{Verification from the complement}

Try every unmarked name and every excluded site,
skipping empty intervals. These interval minima
can be computed once per candidate before
any marks are made. When the name has a $0$-pin,
any one site of that pin suffices since the upper
mask already excludes it. Keep only the low disks
$Z$ that are not direct. For each, consider
moving from $P=\sites-Z$ to $\sites$. Reversal and complementation
preserve the refined price on each step. The site code
in the new direction is harmless because
affordability uses the full integer cap. A completion
with permission \eqref{eq:marked} is equivalent to
a passage to $Z$ with the certificates in
\eqref{eq:progress}.

If $P\ne \sites$, then $\sites$ is strictly cheaper, since
$P$ is nonempty and proper. Seek any gain under the
absolute cap using the marked gain algorithm of Theorem~\ref{thm:search} below. If there
is none, reject this candidate. Otherwise project
the gain to its interval minimum $P'$ by
Lemma~\ref{lem:supported}. Any affordable completion
from $P$ can be united with $P'$ at no increase in
peak by \eqref{eq:join}. The remaining movements
keep permission when the free set shrinks, by
Lemma~\ref{lem:shrink}. All components of $P'$
meet $P$, so $P'$ is connected. The
absolute cap stays the same.

Repeat from $P'$ until success or failure. Each
successful search strictly enlarges $P$, and all
its covers stay inside the original $Z$. On success,
reverse and complement the concatenated passage
and check it directly. If no candidate works, the
theorem proves absence of progress. This verification
uses only polynomially many marked gain searches.

\begin{corollary}\label{cor:decision}
If marked gain search has a polynomial-time algorithm, then
\textnormal{\textsc{Planar Treewidth}} has a polynomial-time algorithm.
\end{corollary}
\begin{proof}
For each progress query, Theorem~\ref{thm:terminal} gives
polynomially many choices for $Z$. Each application of the gain
algorithm either discards the current choice or adds at least one
site to $P$. Hence we use at most $|\sites|$ calls per choice. Now
apply Theorem~\ref{thm:outer}.
\end{proof}

\section{The structure of an optimal sweep}\label{sec:chrono}

Consider an instance of marked gain search. One could try to
compute an optimal gain for every possible starting set. Already
the number of starting sets presents a difficulty. Instead, we
shall store the order of the movements of a gain, with the last
movement omitted. In particular we do not store the starting set.

In this section we specify which orders we have to find. We do
this by considering optimal sweeps which need not be known to
the algorithm. We call data \emph{true} if they are the data of
the particular optimal sweep under consideration. For correctness
we shall prove that the corresponding entries occur in the table.
Other entries are allowed. A final test decides whether an entry
gives a gain for the instance we are solving.
As in Definition~\ref{def:search}, $P_0$ denotes the initial old
set. We reserve $P$ for a local position.
We keep the same $\sites,A_0,\perm$ and the same edge and
site indices. The free domain of an interval specifies
which sites may actually move. All its other sites
keep a fixed bit. In particular every component of
$P_0$ keeps one bit throughout any one reference.
The bit can change on passing to a new reference.

\subsection{References and departures}\label{sec:refs}

Let $L\subseteq N\subseteq\sites$ and fix a sign $\sigma$.
The \emph{reference} on $[L,N]$ is the full sorted optimum
from $L$ to $N$ for this sign. Its initial
direction is from $L$ to $N$. With a strict refined
cap $\beta$ we use the prefix of successive departures
from $L$ whose step prices are all below $\beta$.
Thus we stop just before the first ineligible departure,
or when there is no further saving. Call this the
\emph{capped prefix}. The reference itself continues
to $N$. Initially take $[P_0,\sites]$, positive sign and
$\beta=\mathfrak b$. If the query has a solution,
the first departure is in this prefix.

A departure from a position $J_0$ on this initial
chain in the capped prefix is called a \emph{base
departure}. We may take $J_0$ as a new starting set and use the suffix
$[J_0,N]$. Indeed $J_0$ minimises on $[L,J_0]$.
We call this operation \emph{rebasing}. We use the same starting
set for all subpassages of this base departure. Put
\[
             F=\sites-N,\qquad D=N-J_0,\qquad E=J_0+F.
\]
We call these the fixed future, free domain and exterior
at the rebase. All refer to the initial direction.
Within it we can orient a passage in either direction
by reversing and complementing. The sets $D,E$ are
unchanged. Reversed steps still have their original
signed price up to one common constant.

\subsection{The crossings of a base departure}\label{sec:crossings}

Consider a nonempty contiguous part of the base
departure on which both end gaps are cheaper
than every interior gap. Orient it towards the
cheaper end, complementing the gaps on reversal.
Call this a \emph{crossing}. Thus crossings are
exactly the departures within the base departure,
in either direction. They include the base
departure itself and every single step, since
comparable gaps have distinct refined prices.

In expressions for a passage we use $X\to Y$ for a single step and
$X\leadsto Y$ for zero or more steps. Write $U,Y$ for the first
and last states in the chosen orientation. Let $A,Q$ be the states
just before and after the peak and $B=Q-A$ its group. Denote the
refined price of this step by $\kappa$ and its signed key by
$\kappa_s$. Thus the crossing has the form
\begin{equation}
      U\leadsto A\longrightarrow Q=A+B\leadsto Y,
            \qquad \kappa=d(A,Q),\quad \kappa_s=d_s(A,Q).                 \label{eq:peak}
\end{equation}
In particular $\kappa<\beta$.
Write $\lastgroup$ for the final movement, $H=Y-\lastgroup$ for
its starting state, $I=H-U$ for the sites moved before this last
step, and $T=\sites-Y$ for the sites left over. The \emph{proper
prefix} of a crossing will always mean the part obtained by
omitting just the last movement. We have
\begin{equation}
          \sites=U+I+\lastgroup+T,\qquad U\leadsto H=U+I
                    \longrightarrow Y=\sites-T .                    \label{eq:cross}
\end{equation}
In particular $U\subseteq A\subseteq H$.
By Lemma~\ref{lem:gaps}, $U$ minimises on
$[U,H]$ and $Y$ on $[U,Y]$. Thus following
successive departures from $A$ backwards reaches
$U$, and from $Q$ forwards reaches $Y$. From
either shore $S=U,T$, going inwards, a first
cheaper gap if any requires the peak. Hence the
shore is fixed inwards at signed step prices
below $\kappa_s$. Use the coordinates with $S$ old
and shift the bound with the keys on reversal.
Write
\[
           a_S=\kappa-f(S)\quad\text{for its \emph{clearance}},
             \qquad 0\le a_U<a_T.
\]

\begin{lemma}[Binary split]\label{lem:cross}
If $I\ne\varnothing$, let $M$ be the cheapest
strictly interior gap. Then the passages from
$M$ back to $U$ and from $M$ forward to $Y$ are
both crossings. Their moving sets are disjoint,
nonempty and partition $I+\lastgroup$.
\end{lemma}
\begin{proof}
Both ends are cheaper than $M$, and all the other
interior gaps are more expensive. The left passage uses
$M-U$, the right one $Y-M$.
\end{proof}

Let $\pi_L$ and $\pi_R$ be the orders in the two smaller crossings,
both with the last group omitted. If $C_1$ is the first group in
the original crossing, then its order up to, but excluding, $\lastgroup$ is
$C_1$, followed by the reverse of $\pi_L$ and then by $\pi_R$.
Thus only $C_1$ has to be recovered when we combine two entries.
See Figure~\ref{fig:split}. The split is used only in the
completeness proof.
It need not be balanced. A base departure of $r$
steps has exactly $2r-1$ crossings. Besides the
$r$ single steps there is one for each interior
gap, obtained by taking the nearest cheaper gap
on each side.

\begin{figure}[htbp]
\centering
\resizebox{.88\linewidth}{!}{%
\begin{tikzpicture}[x=1.03cm,y=1cm,font=\small]
\fill[black!12] (0,0) rectangle (2.15,.82);
\fill[black!4] (2.15,0) rectangle (7.4,.82);
\fill[black!14] (7.4,0) rectangle (8.65,.82);
\fill[black!12] (8.65,0) rectangle (11,.82);
\draw[black] (0,0) rectangle (11,.82);
\foreach \x in {2.15,7.4,8.65} \draw[black] (\x,0)--(\x,.82);
\fill[black!20] (4.15,0) rectangle (5.45,.82);
\draw[black] (4.15,0) rectangle (5.45,.82);
\foreach \x/\lab in {1.07/U,4.8/B,8.02/\lastgroup,9.82/T}
  \node at (\x,.41) {$\lab$};
\draw[black!78,thick] (2.15,-.15)--(2.15,-.32)--(7.4,-.32)--(7.4,-.15);
\node[below] at (4.78,-.32) {$I$};
\draw[black,thick,dashed] (3.35,0)--(3.35,1.34);
\draw[->,black,thick] (3.35,1.23)--(2.15,1.23);
\draw[->,black,thick] (3.35,1.23)--(8.65,1.23);
\draw[black!58,dashed] (2.15,.82)--(2.15,1.23);
\draw[black!58,dashed] (8.65,.82)--(8.65,1.23);
\fill[black] (3.35,1.23) circle (.055);
\node[above,black] at (3.35,1.3) {$M$};
\node[above,black] at (6.1,1.3) {first saving to the right};
\end{tikzpicture}}
\caption{A crossing from $U$ to $U+I+\lastgroup$. The two arrows give the
crossings starting at the cheapest interior gap $M$. The peak group
$B$ may lie on either side of $M$ and may equal $\lastgroup$.
The movements are shown from left to right.}\label{fig:split}
\end{figure}

\subsection{The outer anchors}

The cheapest interior gap determines the two smaller crossings.
For bounding the number of entries we also use the most expensive
step. Starting at this step, how far can we go in either direction
before we encounter a step of at least the same price? On each
side we take a minimum in the resulting interval.

For $S=U$ or $T$ orient the full reference so
$S$ is old, using $A$ now for the near gap of
the peak. Take the longest run of steps ending
at $A$ with keys strictly below $\kappa_s$. Let $Z$
be its first gap, taking $Z=A$ for an empty run.
The run includes $S$ since all other steps of
the crossing are below the peak. Define
\[
        X_S=\mathop{\rm argmin}_{Z\subseteq W\subseteq A} f(W).
\]
This \emph{anchor} is a reference gap by
Lemma~\ref{lem:gaps}. Since $S$ minimises on
$[S,A]$, we have $X_S\subseteq S$. A first
cheaper gap outward from $X_S$ must precede $Z$.
Its departure would traverse a step at least as
dear as the peak. Thus Lemma~\ref{lem:gaps} gives
\begin{equation}
 \begin{gathered}
 X_S\text{ minimises on }[X_S,A],\qquad S\text{ minimises on }[S,A],\\
 X_S\leadsto S\leadsto A\ \text{has signed prices below } \kappa_s,\qquad
 X_S\ \text{is fixed outwards below } \kappa_s .
 \end{gathered}                                                \label{eq:anchors}
\end{equation}
Both anchors stay in the capped prefix, although
one can fall outside the base departure. Indeed
the anchor on the initial side cannot precede
$J_0$, the minimum up to that position. On the
other side, if the run reaches the end of the
capped prefix, that end is the cheapest gap so
far in the initial direction. Any first saving
beyond it would require a step of refined price
at least $\beta>\kappa$.

\subsection{Changing a fixed shore}\label{sec:aux}

We want to extend the order beyond a shore $S$, keeping a central
set $J$ together. We therefore look at an auxiliary sweep in which
the sites on the opposite shore $O$ have changed sides. It matters
whether we include the last group $\lastgroup$ in $J$. We first leave it
out. If this gives enough information to determine $\lastgroup$, we can
use the larger central set and extend the order on both sides.

For $I\ne\varnothing$ we have $a_U>0$. Otherwise
the first step of \eqref{eq:cross} would have no
ordinary edge from its group to the remaining future.
By rim connectivity no originally constant demand
could then charge, and the group has an ordinary
exit to $U$. This would already be a saving.
For such crossings use three choices of shore $S$,
opposite shore $O$ and centre $J$,
\begin{equation}
 (S,O,J)=(U,\lastgroup+T,I),\qquad (U,T,I+\lastgroup),\qquad (T,U,I+\lastgroup).
                                                               \label{eq:three}
\end{equation}
In the third choice orient the reference with $T$ old.
Then in each orientation $\sites-O=S+J$ is a gap at or
beyond the near peak gap. Call the first choice
\emph{held}, and the other two \emph{full}.
They determine auxiliary references with
\begin{equation}
   [L',N']=[J,J+(S-X_S)],\qquad
   \beta'=a_S+f(J),                                             \label{eq:reset}
\end{equation}
with sign opposite to that in the orientation with
$S$ old. The free domain is $S-X_S$. These are
deletion coordinates. The old set $J+(S-W)$ in
the auxiliary reference represents the position
$W$ in $[X_S,S]$. Its refined price and the
corresponding step price are
\[
  \psi(W)=f(W+O),\qquad d_\psi(W,W')=d(W+O,W'+O)
                         \quad (W\subseteq W'\subseteq S).
\]
Thus we changed the label of $O$ and reversed time.
Always use the full capped prefix of \eqref{eq:reset}
for the reference argument, even when the algorithm
needs only an initial portion of that prefix.

Write $\Delta_0(W)=f(W)-\psi(W)$. For $W\subseteq W'\subseteq S$,
\begin{equation}
  \Delta_0(W)\le\Delta_0(W'),\qquad
  d(W,W')-d_\psi(W,W')\le\Delta_0(S),\qquad
  \beta'=\kappa-\Delta_0(S).                                         \label{eq:delta}
\end{equation}
Indeed on a demand meeting $O$, with its remaining
arguments forming a nonempty set $D'$, the step
difference in units of its weight is
$[W'\cap D'\ne\varnothing]-[D'\not\subseteq W]$.
This also gives the monotonicity on states.

\begin{lemma}[Passages to an auxiliary minimum]\label{lem:earlier}
Take $X_S\subseteq W\subseteq S$. Suppose $W$
minimises $\psi$ on $[W,S]$ and a permitted passage
$W\leadsto S$ has $d_\psi<\beta'$ throughout.
This includes the successive endpoints of the capped
departures, in the coordinates above. Let $q_S(W)$ be the difference
between the cap and the price at $W$, called the \emph{allowance}.
Then
\begin{equation}
       q_S(W):=\beta'-\psi(W)\le \kappa-f(W)\le \kappa-f(X_S).
                                                               \label{eq:q}
\end{equation}
$W$ minimises $f$ up to $A$. There is a passage
$X_S\leadsto W\leadsto S\leadsto A$ below $\kappa_s$ in
the unchanged parent prices. At $W$ and at $S$
the following exclusion holds in the parent domain.
No permitted passage from $X_S$ below $\kappa_s$ can reach
a superset of the specified position strictly cheaper
than that position.
\end{lemma}
\begin{proof}
Use \eqref{eq:delta} and \eqref{eq:anchors} to obtain
\eqref{eq:q} and the minimum on $[W,S]$ in $f$,
hence on $[W,A]$. Intersect the reference passage
from $X_S$ to $S$ with $W$. Every union subtracted
in \eqref{eq:meet} competes for $W$, so we reach
$W$ below $\kappa_s$. Use the given passage to $S$,
whose steps have refined prices below $\kappa$ by
\eqref{eq:delta}, then the unchanged passage to $A$.

For $Z=W$ or $S$, suppose the asserted exclusion fails.
Take a minimum $M$ between $Z$ and the cheaper superset.
Intersect the proposed passage with $M$ to reach $M$
below $\kappa_s$. Every subtracted union competes for $M$.
In the full reference with the preceding substitution,
unite the continuation from $Z$ with $M$. Until its
lower end contains $M$ each changed step strictly
drops or disappears by \eqref{eq:join}. Since
$M\not\subseteq A$, this improves the peak.
Steps originally at or above $\kappa_s$ in signed price
had been unchanged in the substitution. Hence the
full sorted list improves, a contradiction.
\end{proof}

Here and below the allowance $q_S$ starts at $a_S$
and strictly increases at successive auxiliary departure
endpoints. We make no monotonicity assumption on the
other intermediate gaps.

\subsection{Which crossings are needed}

At the root we request the first base departure
if present. From a requested crossing with
$I\ne\varnothing$ request both crossings of
Lemma~\ref{lem:cross} and all successive base
departures in the capped prefixes of \eqref{eq:reset}.
This describes the true dependencies, without
asking the algorithm to name the references.

Write
$m=|N-L|$ for the free size of the full reference
and $b=|I|+|\lastgroup|$ for the number of sites of a
crossing. We have $1\le b\le m$. We will use the rank
\begin{equation}
       r(m,b)=\floor{(m-2)^2/4}+b
                        \le \floor{m^2/4}+1 .                 \label{eq:rank}
\end{equation}
In all three changes \eqref{eq:three} the new free
domain $S-X_S$ misses \emph{all} of $I+\lastgroup$.
Hence its size $m'$ satisfies $m'\le m-b$. When
we need auxiliary orders we have $I\ne\varnothing$,
so $b\ge2$ and every such crossing has rank at most
\[
             \floor{(m')^2/4}+1
        \le \floor{(m-2)^2/4}+1<r(m,b).
\]
Within one reference the binary split strictly
decreases $b$. There is no bound here on the
number of different references.

\subsection{The cost of moving exterior sites}\label{sec:pressure}

The algorithm will sometimes know the order in which the sites of
a set are moved without knowing the set of sites allowed to move.
Consequently a trial passage may use sites outside the intended
interval. We shall prove that such a passage can be projected back
to the interval. The hypothesis we need concerns the whole
exterior, even when some exterior sites are fixed old and others
fixed future. We use refined prices throughout this subsection.

\subsubsection{Projection onto the required domain}

Suppose a proposed passage makes some selections
outside the desired domain. We compare their cost
at a hypothetical base containing the entire domain.
If even there these selections cannot reach a
saving, we can remove them from the passage.

\begin{lemma}[Projection onto a prescribed set]\label{lem:clip}
Suppose $\phi$ satisfies the refined projection inequalities.
Let $s_0\subseteq F_1$ and write $s=x+a$ with
$x=s\cap F_1$, $a=s-F_1$. For the allowed extra
selections $a$ suppose a comparison with step price $b$
and state price $r(a)=b(a,a)$ satisfies
\begin{equation}
  b(a,a')\le d_\phi(F_1+a,F_1+a')-\phi(F_1),
       \qquad r(\varnothing)=0 .                              \label{eq:base}
\end{equation}
Suppose no selection reached from zero using
permitted extra movements with $b<h$ has $r<0$.
Then any gain from $s_0$ with relative steps below
$h$ gives one by intersecting with $F_1$ and stopping
at the first saving. Surviving steps do not increase
in refined price. If in addition $r>0$ for every
nonempty selection so reached, the decrease is
strict on each surviving step whose upper end changes.
\end{lemma}
\begin{proof}
Join and meet with $F_1$ give
\begin{align*}
 b(a,a')+\phi(x)&\le d_\phi(s,s'),\\
 r(a')+d_\phi(x,x')&\le d_\phi(s,s').
\end{align*}
Until the first saving after intersection, $\phi(x)$
is at least $\phi(s_0)$. Thus the first line keeps
$b<h$ on the extra selections. They form a permitted
passage by heredity, omitting repetitions. Hence
$r(a')\ge0$, strictly so for $a'\ne\varnothing$
under the additional hypothesis. The second line
proves the step assertion. On the final stationary
pair the same inequality forces a saving, if none
occurred earlier. Omit stationary steps. All required
permissions follow by heredity.
\end{proof}

The base $F_1$ in \eqref{eq:base} is hypothetical.
The passage need never reach it, and its sites need
not all be available. The comparison is needed only
on the extra selections that the passage can make.

\subsubsection{Pressure on one set}

For $D\subseteq \sites$ and $E=\sites-D$, consider selecting
sites of $E$ by an increasing sequence starting at
$\varnothing$. Use relative state and step prices
\begin{equation}
 \begin{split}
   p_E(C)&=f(E-C)-f(E),\\
   b_E(C,C')&=d(E-C',E-C)-f(E),\qquad C\subseteq C'\subseteq E.
 \end{split}                                                   \label{eq:pressure}
\end{equation}
On a demand $e$ crossing $E,D$ the step price in
units of the weight is $-[e\cap E\subseteq C]$.
Within $E$ it is the ordinary mixed indicator and
within $D$ it vanishes. We treat all of $E$ as one
colour, whatever its actual labels.

Write $\mathsf P(E,h)$, or say $E$ has \emph{pressure}
at $h>0$, if no such passage with originally permitted
movements and $b_E<h$ reaches $p_E<0$. This is an
invariant of certain true positions. It is never a
test on an unknown exterior. In our applications
$P_0\subseteq E$. If $p_E(C)\ge0$ for a nonempty
selection avoiding $P_0$, the inequality is strict
by refinement.

\begin{lemma}[Enlarging the exterior]\label{lem:enlarge}
Assume $\mathsf P(E,h)$ for an interval with varying
sites $D$. Take two states $X\subseteq W$ in it.
Suppose $X$ is fixed against decreases and $W$ against
increases within the interval, each at relative step
prices strictly below $h$. Then
\[
                        \mathsf P(\sites-(W-X),h)
\]
holds.
\end{lemma}
\begin{proof}
By complementation $\mathsf P(E,h)$ says that
there is no gain by additions at $D$ with relative
steps below $h$. A failure of the conclusion would
be just such a gain at $W-X$. Apply
Lemma~\ref{lem:clip} with $\phi=f$, intersecting
successively with
\[
                         D,\qquad W,\qquad \sites-X .
\]
Use as comparison each time the actual increment
at the intersecting set. At $D$ use pressure.
The remaining extras outside $W$ lie in $D-W$,
so use fixedness against increases at $W$. At
$\sites-X$ all extras lie in $X\cap D$, so use
fixedness against decreases at $X$ by complementation.
Each intersection preserves a gain, impossible
since these three sets intersect in $W-X$.
\end{proof}

The proof uses only heredity of permission, so the
lemma still holds if a prescribed set is forbidden
in all movements, both in the hypotheses and in
the conclusion.

\subsubsection{Pressure throughout a reference}

\begin{lemma}\label{lem:invariant}
On every reference $[L,N]$ of Section~\ref{sec:chrono}
let $Z$ be reachable from $L$ with refined steps below
its cap $\beta$, and $M$ the minimum on $[L,Z]$.
Then, whenever the indicated allowance is positive,
\begin{equation}
                \mathsf P\big(\sites-(N-M),\,\beta-f(M)\big).
                                                               \label{eq:invariant}
\end{equation}
This holds also for positions reached by substitute
passages.
\end{lemma}
\begin{proof}
At the root, pressure on the immutable sites holds
at every threshold. Apply Lemma~\ref{lem:enlarge}
at $M,N$. No decrease from $M$ can give a saving
and $N$ cannot increase.

For induction take a child as in \eqref{eq:reset}
and a reachable $Z'$ with minimum $M'$ on $[L',Z']$.
Intersect its passage with $M'$ to reach $M'$ under
the same cap. Write $M'=J+(S-W)$. By reversal, $W$
satisfies Lemma~\ref{lem:earlier}. We need
\[
             \mathsf P\big(\sites-(W-X_S),h\big),\qquad
       h=\beta'-f(M')\le \kappa-f(W)\le \kappa-f(X_S).
\]
Insert the passage through $W$ of that lemma into
the capped parent prefix. Reverse and complement
back if necessary. Its changed steps have signed
price below $\kappa_s$, hence refined price at most
$\kappa<\beta$. In the initial direction of the parent
take $Z$ to be the earlier of the gaps corresponding
to $X_S,W$. It is reachable below $\beta$. The
minimum $M$ up to $Z$ costs at most $f(W)$.
The parent assertion therefore gives pressure
on $\sites-(N-M)$ at $h$.

Both gaps belong to $[M,N]$. In the coordinates
with $S$ old, $X_S$ is fixed outwards below $\kappa_s$,
and $W$ fixed inwards below $\kappa_s$ by
Lemma~\ref{lem:earlier}. These statements apply in
the full parent domain. In particular they hold for
refined steps with relative price below $h$ in
$[M,N]$. The order of the two statements exchanges
under reversal. Apply Lemma~\ref{lem:enlarge} in
$[M,N]$. The difference of the two gaps is exactly
$W-X_S$.
\end{proof}

\begin{corollary}[Coverage at a rebase]\label{cor:coverage}
At a base departure use the exterior $E=J_0+F$.
It has pressure at $\beta-f(J_0)$. For every crossing
inside this departure,
\begin{equation}
        a_U\le \kappa-f(J_0)<\beta-f(J_0).
                                                               \label{eq:covered}
\end{equation}
Of the shores $U,T$ let $S_f$ be the one whose
old side is old also in the initial direction of
the reference. In either applicable choice of
\eqref{eq:three} all attained allowances on that side
satisfy $q_{S_f}(W)\le \kappa-f(J_0)$.
\end{corollary}
\begin{proof}
Use \eqref{eq:invariant} with $Z=M=J_0$. The anchor
of the initial side lies at or after $J_0$ and before
the saving ending the base departure, since a peak
step intervenes. It therefore costs at least $f(J_0)$.
Use \eqref{eq:q} and $a_U<a_T$. The same reasoning
bounds $a_U$ when no auxiliary order is needed.
\end{proof}

This bound is deliberately one-sided. In particular
the other anchor may lie beyond the saving ending
the base departure. We will stop reading the auxiliary
order on that side as soon as its allowance exceeds
the one needed on the first.

\subsubsection{Uniform order bounds}

The price cap $\beta'$ can exceed the physical cap.
The following statement instead uses the way a
reference is obtained. Raw positions will mean the
actual full sets in these references, with their
fixed labels, before any changes used in counting
components.

\begin{lemma}[Physical positions]\label{lem:lift}
Every gap of a capped prefix satisfies
$\ell\le2(K+1)$ and $f_1\le 2K$. On every step there
$d_m\le4(K+1)$ and $d_1\le2K$. The exterior $E=\sites-(N-J_0)$
at any rebase has $\ell(E)\le2(K+1)$.
\end{lemma}
\begin{proof}
Work on one branch of requests, with an affordable
passage in the original problem called a physical
passage. Each capped prefix, with any permitted
replacement between its ends below its own cap, can
be placed consecutively on such a passage, possibly
in reverse order. Its varying bits agree with the
physical ones, up to simultaneous complementation.
Other sites have constant labels along the portion
in each model. Each raw position, up to complement,
is a physical position or a difference of two nested
physical positions on this passage. In a difference
one physical position is common to the entire portion.

This is immediate at the root. To pass to a child
take its terminal capped position in $W$ coordinates.
The minimum and passage hypotheses of
Lemma~\ref{lem:earlier} hold even with the stated
replacement. Use that lemma to insert the reversed
child passage between $X_S$ and $S$ in the parent,
retaining the suffix through $S+J=\sites-O$. All changed
steps are below the signed peak, so the modified
parent prefix fits its strict refined cap. Even if
the child has empty capped prefix, its initial
position still has this interpretation. At any
child gap the new old set is
\[
                     J+(S-W')=(S+J)-W'.
\]
Here $W'$ and $S+J$ are gaps on that same modified
parent passage. They agree on all parent fixed bits.
The difference is exactly the difference of the
corresponding physical gaps, in the appropriate
order. It contains no contribution from earlier
fixed labels. The gap corresponding to $S+J$ serves
as common anchor. This proves the induction. Only
this branch is placed, with no simultaneous requirement
on alternatives.

Physical gaps use order at most $K+1$ and at most
$K$ mixed stars. This follows from affordability,
including the initial test. Every mixed demand at
a raw gap is mixed at its physical position or at
the common anchor. Likewise a mixed step demand
is mixed on the physical step or the anchor.
For the exterior at the root use the physical
gap $J_0$. In a child $J_0=J+(S-W)$ and
$N-J_0=W-X_S$. Both $X_S,W$ occur on the same
modified parent passage and again the fixed
bits cancel. These facts give all the bounds.
\end{proof}

\subsubsection{Permission in the original domain}

\begin{lemma}[Global group minimum]\label{lem:global}
Every movement $B_1$ of a capped prefix strictly
minimises $f$ among its originally allowed supersets
in $A_0$. Hence $B_1$ is connected and direct and
Lemma~\ref{lem:group-pack} applies to it.
\end{lemma}
\begin{proof}
Suppose an originally allowed superset improves
$f(B_1)$. Choose $C\supsetneq B_1$ allowed and
strictly minimising against proper subsets on
$[B_1,C]$. We prove down the branch to $B_1$ that
$C$ stays inside each full free domain, starting
with $A_0$.

At any current reference consider the first change
of reference on that branch. Use its orientation
with $S$ old in \eqref{eq:three}. Insert all deeper
changes from the inside out as in Lemma~\ref{lem:lift},
leaving $B_1$ as an actual movement on the resulting
passage. All changes to the current reference occur
below its selected signed peak $\kappa_s$, and only replace
steps below $\kappa_s$. The original steps of key at least $\kappa_s$, including
the peak, are still there. Use the whole continuation
of the reference for this argument.

Suppose $C$ is free in the current full interval.
Move $C$ at $B_1$ on this modified passage as in
Lemma~\ref{lem:groups}. Every changed step strictly
drops in refined price or disappears. If any step
of signed price at least $\kappa_s$ changes, this improves
the full original sorted list, since no new step of such a key was introduced by the insertion. Consequently
$C\subseteq A$, or else the peak changes. In fact
$C\subseteq S$, since otherwise the minimum of $S$
up to $A$ would give
\[
          0\le f(S\cup C)-f(S)\le f(C)-f(C\cap S)<0 .
\]
Here $B_1\subseteq S-X_S$ since the movement
descends through this child.

Let $Z$ start the run defining $X_S$. Then $C$
misses $Z$, since otherwise the step of key at least $\kappa_s$ entering
$Z$ would change, or freeness fails if $Z$ is initial.
The minimum on $[Z,X_S]$ is $X_S$ by construction.
If $C$ met $X_S$, symmetry
and submodularity would give
\[
        0\le f(X_S-C)-f(X_S)\le f(C)-f(C-X_S)<0 .
\]
Thus $C\subseteq S-X_S$, the full child free domain.
At the last reference Lemma~\ref{lem:groups} now
rules out the improvement. Refinement rules out ties.

A certifying cover of $B_1$ in \eqref{eq:marked}
is itself originally allowed. Thus $B_1$ has integer
cost at most $C_{\Lambda}$, and it lies in the same upper
mask. Connectivity follows from Lemma~\ref{lem:groups}.
\end{proof}

\section{The number of components and the description of contacts}\label{sec:geometry}

We now use the embedding. For disjoint sets $A,B$, we shall have
to describe all ordinary edges joining $A$ to $B$ and to specify
which end belongs to $A$. Two different bounds are needed.
\begin{enumerate}
\item The number of connected components on either side of a cut
      must be bounded by an absolute constant, independent of the
      number of times we have changed the reference sweep. This is
      proved in Theorem~\ref{thm:uniform}.
\item Even one pair of components may have a long common boundary.
      When one of the sets is a group in an optimal sweep, we give
      a polynomial list of possibilities for the entire contact
      in Section~\ref{sec:short}.
\end{enumerate}
The first bound allows us to specify all branching points of a
boundary by a constant number of choices. The second deals with
what happens between these points.
\subsection{Geometry of contacts}\label{sec:geom}

The \emph{contact} $E_{\rm ord}(A,B)$ consists of the ordinary
edges between $A$ and $B$, with the two ends distinguished. Unless
indicated otherwise we use the original drawing. Its size includes
all incidences. In running time estimates we also count the sum of
the original integer weights, which is polynomial in the input size.

\subsubsection{Interfaces and pieces}

We use the interface of a partition and the degree bounds
from Lemma~\ref{lem:dual}. All the conventions there apply
also to the contracted drawings used in the search.

For each cut edge we distinguish its two ends by their classes.
Such a directed crossing, viewed as an edge of the dual with the
corresponding orientation, will be called a \emph{letter}. The
\emph{exits} of a set are its ordinary cut edges, directed from
the set to its complement. At a face we count a \emph{transition}
each time successive sites on the boundary walk have different
classes. A face with at least three transitions is exceptional
for the partition.

After splitting at branch vertices, every piece follows a pair
of cells. At an intervening face there are exactly two crossing
occurrences, and the rim consists of one interval of each cell.
These two intervals also specify connected joins between the
successive crossing ends on each side. At a dual loop take the
one crossing separately. For any cycle we may take a final
crossing separately to open it. We may additionally name every
edge incident with a branch vertex as a separate letter, when
the faces on both sides of each remaining edge must be ordinary
two-transition faces. All these conventions together cost
$O(1+r)$ pieces and letters. The exceptional face data, including
the locations of the transitions, can be guessed in
polynomially many ways for bounded $r$. We only prescribe the parts of a partition
needed at such faces.

\subsubsection{Counting changes around a family of trees}

\begin{lemma}[Changes]\label{lem:changes}
Let a plane bipartite multigraph have parts of
sizes $t,b$ and at least one edge. Around each
vertex of the first part, label the incident edges
by their other ends. The total number of changes
between cyclically consecutive labels, summed over
the first part, is at most
\[
                            2(t+b)-4 .
\]
\end{lemma}
\begin{proof}
Discard isolates. A face of degree two contributes
nothing, including when a bridge is traversed twice.
A face of degree $2s\ge4$ has only $s\le2s-2$
corners in the first part, counting all boundary
walks. Thus with $e$ edges, $f$ regions and $c$
connected components the total is at most
$2e-2f=2(t+b)-2c-2$ by Euler's formula.
\end{proof}

We may take $t$ disjoint trees and $b$ disjoint
connected exterior networks, with edges from trees
to networks in one plane drawing. Reduce each
network to a spanning tree and contract all the
trees. The rotation at each vertex of the first
part is just the order of exits along a contour of
the corresponding tree. This gives the following
two counts.

\topic{A circle}
For $j$ identities on a circle connected by disjoint
networks on one side, draw a star on the other side.
With $t=1$ the number of changes along the circle
is at most $2j-2$. In particular two identities
cannot alternate. Conversely a nonalternating
family of point sets can be joined in a disk by
disjoint trees within their convex hulls after
a round parametrization. The same count therefore
applies to any nonalternating cyclic sequence.

\topic{Three parts}
Disjoint connected sets each adjacent to three
disjoint exterior parts, with $b$ components
in those parts in total, number at most $2b$.
Retain one exit per set to each part. Each of the
$t$ sets gives three changes, so $3t\le2(t+b)-4$
when $t>0$. We call this the \emph{three-part count}.
A face centre can belong to a set or an exterior
part, with spokes to the required rim sites, provided
the contracted networks and the edges joining them
have the stated disjoint plane drawing.

\subsubsection{The labels on the exits of a known set}

\begin{lemma}[Classifying exits]\label{lem:exits}
Given a set of a bounded number of ordinary components and
a partition of its complement into a bounded number
of ordinary components in total, the assignment of
the other ends of its ordinary exits to parts of
the partition is on a polynomial list constructed
from the given set alone. At any exceptional face
one can also give all the incidence labels in
polynomially many ways, for a bounded number of
such faces.
\end{lemma}
\begin{proof}
Take spanning trees of the known components and
walk around their regular neighbourhoods. Each
complementary component connects its exits in
the exterior, disjointly from the others. If the
two sides have $t,b$ components, the total number
of label changes is at most $2(t+b)$ by
Lemma~\ref{lem:changes}. Guess their positions and
the labels of the resulting runs, including each
constant contour. For exceptional faces use
Lemma~\ref{lem:dual} to bound the number of rim
transitions. This works for a bounded number of
simultaneous partitions, even if their common
refinement has many components.
\end{proof}

\subsection{Components at a change of reference}\label{sec:rough}

We need absolute bounds for the original labels
throughout \eqref{eq:three}. A recurrence even doubling
a component bound at a change of reference would not
suffice. We first give a bound for one shore, together
with information on how the components of the other
shore can be joined in the drawing. The next two subsections
will turn this into a bound for both shores.

\subsubsection{Consequences of erasure}

Use a rebase at $J_0$ with fixed future $F$, domain $D$
and exterior $E$. Use a nonempty base departure and
keep the initial direction for the words old and future
in the following lemma.

\begin{lemma}\label{lem:rough}
All the following counts are bounded.
\begin{enumerate}
\item The components of $E$. At a gap of the capped
prefix from $J_0$ onwards, on either shore, the
components missing $E$ and having no ordinary edge
to $E$.
\item The components of $F$ and of the future shore
at each gap of the capped prefix.
\item The components of the old shore missing $J_0$
at each gap through the base departure.
\end{enumerate}
\end{lemma}
\begin{proof}
Use original permission throughout. By
Lemma~\ref{lem:lift}, the masks we count
have order at most $2(K+1)$. A shore contains
all of $P_0$ or misses it.
Thus at most one component meets $P_0$,
and by Lemma~\ref{lem:small-free} at most three
others are disallowed. The same applies to $E$.

A whole allowed component of $E$ could be deleted
at zero relative step price for a strict saving.
Indeed the rim of a monochromatic face stays in one
component and the component has an ordinary exit
because $D\ne\varnothing$. This contradicts
Corollary~\ref{cor:coverage}. Thus $E$ has at most
four components.

Read the full order in $[J_0,N]$ with the shore of
interest old. Each component in the second count
of item 1 must touch a subsequent movement since
its exits are to variable sites. Two allowed ones
are impossible. At the first contact of either,
erase the other by Lemma~\ref{lem:erasure}. The
movement at the contact may be outside the capped
prefix, which is why restricted erasure was needed.
Since the components miss $P_0$, the bound is
$1+3=4$.

At a change \eqref{eq:reset} consider both the
new fixed future $X_S+O$ and the new initial
future $S+O$. Each is a union of two shores
at capped gaps in the parent, including for
an extended anchor. Its complement is the
difference between these gaps. It has order at
most $2(K+1)$ since the same difference in physical
positions cancels the fixed labels, as in
Lemma~\ref{lem:lift}. Both unions contain the entire
parental $E$. Each allowed component misses $E$,
since otherwise by heredity it would contain
a whole allowed component of $E$. It therefore
contains an allowed component of at least one of
the two shores missing $E$ and having no edge
to $E$. By item 1 there is at most one such
allowed component per shore. Thus the initial
future has at most two allowed components.

The fixed future has at most one. Indeed no such
component can meet $X_S$. It would contain a
whole allowed component of $X_S$ missing the parent
exterior, so free to delete at $X_S$. Deleting it
would save strictly with step price $f(X_S)<\kappa$,
contrary to \eqref{eq:anchors}. The strict inequality
follows from $I\ne\varnothing$ at a change,
$a_T>a_U>0$ and $f(X_S)\le f(S)$. Thus the fixed
future has at most $1+1+3=5$ components. In the
held case this same proof applies to $X_S+T$.
At the root the fixed future is empty and the initial
future has no allowed component by the initial tests.

At any later capped gap read backwards to the
first gap of the \emph{full} reference. At most
one allowed future component meets the fixed
future, by heredity. If two miss it, neither
can touch a movement. At the first such contact
erase the other by Lemma~\ref{lem:erasure}.
Thus both persist as whole components to the
first gap. This is impossible at the root. In
a child each of these components of $S+O$ misses
$X_S+O$, so it is a component of the parental
$S$, missing the entire parental exterior and
with no edge to it. This contradicts item 1 at
that parental gap. Therefore at most one allowed
future component misses the fixed future. In
particular at most $1+3=4$ components miss it
in a child since it contains $P_0$. The future
has at most $2+1+3=6$ components in total.

For item 3 apply the same reasoning forward to
the end of the base departure. There each old
component meets $J_0$, since the endpoint minimises
above $J_0$. A detached component could be removed
to save its exits. Thus the bound in item 3 is four.
\end{proof}

In particular the bounds in this lemma use no
assumption about the number of components of $J_0$.

\subsubsection{Joins in the central set}

Consider a crossing $U,I,\lastgroup,T$ with old shore $U$ in
its own orientation. We will use the argument also
for any first saving inside the base departure, with
no anchors required. Let $O_1=\lastgroup+T$. Partition the
ordinary components of $I$ into \emph{classes}
by joining on every face missing $U$ or missing $O_1$.
Use a centre with spokes to the $I$ sites there.
Each class is thus a connected drawn network and
different classes are disjoint.

\begin{lemma}\label{lem:joins}
Each ordinary component of $I$ has an ordinary edge
to $O_1$. Each class has a contact to $\lastgroup$, and all
but a bounded number of classes have a contact to $T$.
Here a contact is an ordinary edge or a face.
On a face seeing $U$ a contact to $\lastgroup$ is required
to miss $T$, and one to $T$ to miss $\lastgroup$.
\end{lemma}
\begin{proof}
A component without an edge to $O_1$ could be
added to $U$ to save strictly, contradicting
the minimum at $U$ up to $H=U+I$.

A demand seeing two classes is constantly mixed
as the sites of $I$ move. Thus for a class $C_1$
independence and the same minimum give
\begin{equation}
 f(H-C_1)-f(H)= f(U)-f(U+C_1)<0.                              \label{eq:class}
\end{equation}
If the contact to $\lastgroup$ fails, the left side equals
the change on deleting $C_1$ from $Y=H+\lastgroup$,
contradicting its minimum above $U$. If the contact
to $T$ fails, it equals $f(\lastgroup+C_1)-f(\lastgroup)$ by
complementation. Both equalities can be checked
per demand meeting $C_1$. A demand also seeing the
missing terminal but failing the contact condition
sees $U,\lastgroup,T$, so stays mixed in either comparison.
For $\lastgroup$ use Lemmas~\ref{lem:global} and~\ref{lem:group-pack}
on the disjoint sets $C_1$ to bound the exceptions.
\end{proof}

On a face missing $U$, all $I$ sites there are
already joined through the centre, so it belongs
to that class and can be used for both contacts.
On a contact face seeing $U$ use the centre as
part of the one terminal involved, with spokes to
all relevant classes and to a terminal site.
For an individual path into a terminal stop on
first reaching that terminal. These drawings can
be made together. The interiors of contact faces
see $I$ and $O_1$.

\subsubsection{Two possible connections of the old shore}

Fix one transition \eqref{eq:three}. For the rest
of the geometry argument write
\[
 X=X_S,\qquad
 L_1=J+(S-W),\qquad C=X+O,\qquad D'=W-X ,
                                                               \tag{*}
\]
where $L_1$ is a base departure start in the child.
The symbol $L_1$ here represents the rebased old shore,
$C$ the child fixed future. The parent of this child
is rebased at $J_0$ and has fixed future $F$. Thus
$J_0+F\subseteq C$. By the minimum at $L_1$ over
$J$, every ordinary component of $L_1$ meets $J$.

In the held case put $C^0=\lastgroup$, $C^1=X+T$.
They have bounded component counts, since $\lastgroup$ is
connected and $X+T$ contains $J_0+F$, so the argument
of Lemma~\ref{lem:rough} item 2 applies to it alone.
Each component of $J=I$ has an ordinary edge to
$O$. By Lemma~\ref{lem:joins} the components of
$L_1$ can be joined to either $C^0$ or $C^1$ up
to a bounded number of extra connected networks.
More precisely start in any component, reach $J$
within $L_1$, and use a class there with its contacts.
Apart from classes exceptional for $T$ one obtains
paths to both parts, using only $L_1$ sites before
the anchor endpoints, and face centres and spokes.
An exceptional class itself serves as an extra root,
even if used by many components. All faces used have
an $L_1$ occurrence. Individual paths to both parts
may be drawn simultaneously until they reach the
parts. We can also use just one of the two systems
of paths throughout.

In either full case $J=I+\lastgroup$ forms a single network
using ordinary edges and faces missing $S$ or missing
$O$. Indeed the joins for $I$ and the contacts to $\lastgroup$
in Lemma~\ref{lem:joins} are all available, and $\lastgroup$
is connected. Thus $L_1$ joins within itself into one
network. Each ordinary component of $J$ has an edge
to $O$, with at most one exception. For $S=U$, take
any component not containing $\lastgroup$ and use the ordinary
edge to $\lastgroup+T$. For $S=T$ the minimum at $Y$ above
$U$ says in complementary coordinates that $T$
minimises up to $\sites-U$. This gives the edge to $U$
for every component.

It follows that in every parent, before trying
to bound the components of $L_1$, we have the
following information on $J_0,F$.
\begin{enumerate}
\item Either $J_0$ can be joined within itself
into a bounded number of networks using ordinary edges
and centres of faces seeing $J_0$,
\item or $F=F^0+F^1$ with a bounded number of components
in each part, and $J_0$ has the two systems of
connections just described to $F^0,F^1$, with
a bounded number of exceptional networks within $J_0$.
\end{enumerate}
This is the result at the transition creating the
parent. At the root use the first alternative,
since each component of the rebased old set
meets $P_0$. Neither alternative uses an ordinary
component bound on a previous centre.

\subsection{Counting contacts across a change of reference}\label{sec:join}

Suppose a crossing is drawn in a child reference.
We will need a bound on how many components of
the previous centre it can reach. The difficulty
is that the connections of the old shore in
Section~\ref{sec:rough} may use the very faces
needed to join the new centre. We handle the
two generations in separate drawings.

Here and below we use the following numbers
from Section~\ref{sec:rough}. Each fixed future
has at most five components, a future shore at
a capped gap at most six, and an old shore
through a base departure at most four components
missing the old set at the start of that departure.
There are at most three exceptional classes for
the contact with $T$ in Lemma~\ref{lem:joins},
by Lemma~\ref{lem:group-pack}.

\subsubsection{Two readings of the exterior}

Within any base departure consider a first saving
in either direction with partition $U,I,\lastgroup,T$.
Of $U,T$ let $A$ contain the rebased old set
$J_0$, and $B$ the fixed future $F$, in the
initial direction. Thus $A$ is an initial-direction
old shore and $B$ an initial-direction future.
This specifies the choices even if $F$ is empty.
We may include $\lastgroup$ as a separate exterior part
or leave it out. A \emph{reading} assigns the
exterior sites to connected networks disjoint
from each other, with sites in the same network
having the same label.

We can make two readings with $b_0+b_1\le 33$
networks in total. For each fixed $B$ site, one
reading separates its network from \emph{all} $A$
sites at once. When $\lastgroup$
is included it is separate in both. The only open
faces used by the networks are for the old
connections of Section~\ref{sec:rough}.

In the first alternative there, join $J_0$ into
one network and use ordinary trees
within the components of $A$ and $B$. Use this
reading twice. There are at most $1+4+6+1$
networks per reading.

Otherwise $F=F^0+F^1$ with at most $1+5=6$
components in the two parts together. Take an
ordinary spanning forest on $B$ rooted at those
components, with one extra root in each component
of $B$ missing $F$. Contract a tree in each
prescribed root and expand from all roots
simultaneously. Keep every tree in both readings.
In reading $i$ attach the components of $A$
meeting $J_0$ by the old connections to $F^i$
or to the exceptional networks. In reading zero,
the connections to $F^0$ are available for
\emph{every} class by the contact to the group
in Lemma~\ref{lem:joins}. Retain the
other components of $A$ as separate networks.
Combine networks meeting one another. Each
$B$ tree rooted at $F^{1-i}$ stays separate
from all $A$ sites in this reading, as do
the extra trees. This proves the separation
property. Counting unanchored $A$ components,
exceptional networks, the roots in $F$, the
at most four extra roots and $\lastgroup$ gives
\[
 b_0\le 4+0+6+4+1=15,\qquad
 b_1\le 4+3+6+4+1=18 .
\]

\subsubsection{A connected drawing in the child}

Use $(*)$ of Section~\ref{sec:rough}. The centre
in the parent is $J$, the anchor is $X\subseteq S$,
and the child fixed future is $C=X+O$. In the held
case $S=U$, $J=I$, $O=\lastgroup+T$. In the full cases
$J=I+\lastgroup$ and $S,O$ are $U,T$ in either order.

Take a connected drawing $D_1$ on sites of $S-X$,
using ordinary edges and face centres with spokes
to such sites. Require that
\begin{equation}
 \text{every face used by $D_1$ that meets $J$
                 misses $C$.}                                   \label{eq:oldface}
\end{equation}
On each such face include spokes to \emph{all}
its $S-X$ corners. Then include every ordinary
component of $S-X$ reached by the drawing.
This keeps the drawing connected and disjoint
from $C$. Select all ordinary components of $J$
with an ordinary edge to this enlarged $D_1$.
On a used face meeting $J$ every component of
$J$ present is selected. Indeed the rim has
only $J$ and $S-X$ sites and meets both.
Each $J$ run has a neighbour in the drawing.

We want one more selection property. On every
face meeting both $D_1$ and $J$, select at least
one component of $J$ occurring on the rim.
If none is yet selected, take a $D_1$ corner.
In each direction along the rim up to the
first $J$ corner there must be a $C$ corner
strictly between. Otherwise the ordinary
enlargement would have made a selection there.
In particular the face has not been used by $D_1$.

If the face meets $O$, reserve one such corner.
Take one of the two intervals avoiding this corner.
Draw an extra edge from the chosen $D_1$ site to
the $J$ end of this interval in a thin strip
beside it. Select the corresponding component.
Perform this at most once per face, only as needed.
These edges witness selections. They do not make
the face a used face of $D_1$.

All $J$ corners and the reserved $O$ corner remain
accessible from the centre. Moreover every gap
between consecutive $J$ corners containing a $C$
corner still has one accessible from the centre.
Indeed in the one affected gap the other interval
from the chosen $D_1$ site still supplies one, even
if the two approaches end at the same $J$ corner.

\begin{lemma}\label{lem:incident}
At most $81$ ordinary components of $J$ are selected.
\end{lemma}
\begin{proof}
Write $m$ for their number and assume $m>0$.
Join components of $J$ in faces missing $S$ or
missing $O$ to make classes. In a full transition
there is one class. In a held transition these
are the classes of Lemma~\ref{lem:joins}. Use only
the $s$ classes containing a selection. Allowing
just joins on faces unused by $D_1$ divides them
further into $a$ blocks. Every block contains a
selection. Indeed in a class with more than one
block each block meets a used joining face leading
to another block, where all components present
were selected.

\topic{A drawing of the blocks}
In each block take a tree connecting the ordinary
components by joining stars. Use one vertex per
component, a centre in each necessary face and
spokes to distinct components. Expand the vertices
to ordinary trees. In the held case keep access
to the terminal contacts of Lemma~\ref{lem:joins}.
A face for such a contact is unused by $D_1$
since it meets $J,O$. If it misses $S$, all
$J$ corners are in one block. Its centre can
belong to the block tree, adding it by a single
spoke if necessary. If it sees $S$, at most one
terminal can use the face. The centre then belongs
to that terminal, joined to the reserved $O$ corner
if there is one. The local properties above give
room for all these contacts together.

Let $N_0$ consist of the block trees, a spanning
tree of the enlarged $D_1$, and one witnessing
edge per selection, ordinary or added. Keep $C$
and the terminal connections outside $N_0$.
The graph is connected. Contracting the trees
gives a plane multigraph with a central vertex
joined by one or more edges to each block vertex.
This preserves the regions. Each ordinary
component of $C$ stays in just one region.

\topic{Terminal contacts and occupied regions}
In the held case put $p=\cc(X+T)\le5$. Let $R_0$
be the region containing the connected group $\lastgroup$,
and let $r$ count other regions containing sites
of $C$. If $p_0$ components of $X+T$ lie in
$R_0$, then $p_0+r\le p$.

Let $q_0$ count blocks having both terminal contacts.
Choose one of each kind there. For blocks whose
chosen $T$ contact ends in $R_0$, apply the three-part
count with $D_1,\lastgroup$ and the $p_0$ components.
Use one witnessing edge to $D_1$ per block.
Lemma~\ref{lem:changes} gives at most
$2(2+p_0)-4=2p_0$ such blocks. Every remaining
one of the $q_0$ is incident to $R_0$ and to another
occupied region. Two distinct block vertices cannot
be incident to the same two distinct regions. Indeed
two edges from the first vertex to the centre can
be chosen to separate those two corners in its
rotation. They form a simple closed curve separating
the regions and missing the other vertex.
Consequently
\[
                         q_0\le 2p_0+r\le2p-r .
\]

Let $h$ count classes with no block having both
contacts. Each has a selected component with an
ordinary $\lastgroup$ edge. Indeed a block reaching $\lastgroup$
in such a class lacks the $T$ contact, so all
of its components have ordinary $\lastgroup$ edges by
their ordinary $O$ exits. Hence $s\le q_0+h$.
Apart from at most three classes missing the
$T$ contact, each of the $h$ has both a block
with just a $\lastgroup$ contact and one with just a $T$
contact. Every block has one of the two kinds
of contacts since each of its components has
an ordinary $O$ exit.

In the full case take any region meeting $C$ for
$R_0$ and again count the other occupied regions
by $r$. Then $r\le\cc(C)-1\le4$ and $s=1$.

\topic{Splitting the stars}
In the block trees split each star at the $C$
corners of its rim. Keep together just the
spokes in each interval between consecutive such
corners. Do nothing if there is at most one
nonempty interval. Of the resulting trees let
$a+\delta$ contain selections. We claim
\[
                              \delta\le r .
\]
Indeed the cycle rank of $N_0$ was $m-a$ and
is now $m-a-\delta$. All trees bearing selections
are joined through $D_1$ by the witnessing edges.
The rest are detached trees. By Euler's formula
the number of regions has decreased by $\delta$.
Locally the split only merges regions, and every
region participating already contained a $C$
corner. To see this, separate the groups of spokes
inside a small disk at the centre. Only sectors
between the groups open to each other. Each leads
to a $C$ corner accessible from the centre, even
in a face with an extra witnessing edge. Splitting
in disjoint disks therefore merges only the
$r+1$ originally occupied regions. This proves
the claim.

Discard $D_1$, its witnesses and all terminal
connections. Restore enough joins in used faces
to span each class on its blocks. Every restored
spoke goes to a selected component, and these
faces miss $C$. Thus all $a-s$ mergers are
between trees bearing selections. Delete leaf
centres and retain the trees with selections.
Their number $t$ satisfies
\[
       t=s+\delta,\qquad t-h\le q_0+\delta\le2p\le10
                         \quad\text{in the held case}.
\]
In the full case $t\le5$.

\topic{Counting the selections}
Omit all $e$ trees without a star. Each has
exactly one selection and can cost at most one
of the $h$ preferred $\lastgroup$ exits. Every remaining star
lies in a face missing $O$. Indeed on a joining
face missing $S$, the spokes to different
ordinary components of $J$ are separated by
$O$ corners, so none stay together.

Use the two readings of the parent exterior,
with $\lastgroup$ separate in the held case. Add the
following exits to each remaining tree.
\begin{itemize}
\item From each selected component take one
ordinary edge to $O$ if possible, preferring
$\lastgroup$ in the held case. At most one selected
component lacks this exit, by
Section~\ref{sec:rough}.
\item In every sector of a star take an exit to
an $S$ corner between the two neighbouring spokes.
Such a corner exists since they lead to distinct
ordinary components of $J$ in a face missing $O$.
\end{itemize}

These exits can be drawn simultaneously in
either reading. On a face missing $O$, the old
connections used by a reading can only be between
$X$ corners. Indeed the parental $J_0$ is in
$O$ or in $X$, and in the latter orientation
the parental fixed future is in $O$. Thus on a
face without $X$ corners the whole interior is
free. On a face with $X$ corners keep the
stars in the narrow disks along the rim intervals
between these corners. In the outside sector
of such a star use a bounding $X$ corner for its
exit. With just one $X$ occurrence use two
approaches to that corner. This leaves a central
disk incident to all $X$ corners for the old
connections. Exits can meet at their end site. Choose the
same exit corners in both readings.

In the contour of a tree with stars, between
successive star exits we pass around just one
ordinary component, from a spoke to another or
back to the same one. Each component got at most
one ordinary exit to $O$. Thus each such exit is
flanked by two exits to $S$. At each of these two
corners there is a change in at least one of the
two readings, by their separation property.
No corner is counted twice. Each retained preferred
exit to $\lastgroup$ gives two further changes since it is
distinct from either neighbour in both readings.

In the held case all $m$ have exits to $O$. For
$t>e$, Lemma~\ref{lem:changes} gives
\[
  2(m-e)+2(h-e)\le4(t-e)+2(b_0+b_1)-8 .
\]
Thus $m-h\le 2(t-h)+33-4\le49$. This also holds
for $t=e$, when $m=t$. In the full case allow
one missing exit to $O$ and use $m-1\le 2t+33$,
which already suffices.

\topic{A bound on the remaining classes}
Return to the held case. Of the $h$ classes,
take the $l$ having blocks of both kinds.
In each such class a used joining face meets
a block of each kind, since these faces join
the blocks into the class. In a fresh drawing
take just two spokes in this face, to components
in these two blocks. Take the ordinary exits
to $\lastgroup$ and $T$ of the two components and an
exit to $S$ in each sector. Such corners exist
between the different components, and these
faces miss $C$ so have no old connections.
Different classes use disjoint trees.
The contour in each case reads $\lastgroup,S,T,S$
up to cyclic order and reversal. The $\lastgroup$ exit
gives four changes over the two readings, and
the $T$ exit gives at least two more.
For $l>0$ this gives
\[
                       6l\le4l+2\cdot33-8 ,
\]
so $l\le29$. Thus $h\le l+3\le32$ and
$m\le49+h\le81$.
\end{proof}

\subsection{A uniform bound for both shores}\label{sec:display}

We can now combine the two drawings. The point of bounding the
number of components of the preceding centre that can be reached
is that we need not carry the preceding bound on the number of
components into the next reference.

\begin{theorem}\label{thm:uniform}
Every gap of every capped prefix has at most
$194$ ordinary components on each shore.
At every first saving within a base departure,
in either direction, the set $I$ in
\eqref{eq:cross} has at most $189$ ordinary
components.
\end{theorem}

\begin{proof}
\topic{Reaching the preceding centre}
Consider a first saving $U,I,\lastgroup,T$ in a base
departure, with the original labels of its own
orientation. We want a bounded number of ordinary
components on the two outside shores $U,T$.
They should include every neighbour of $I$ there
and a representative on every face with both
$I$ and a site of that shore.

One shore is a future shore in the initial
direction, so has at most six components.
At the root keep every component of the other
shore. At most four miss the rebased old set
and all the others meet the connected $P_0$.
For a nonroot reference use the notation of
Section~\ref{sec:join} for the transition into
the present reference. In particular $J$ is
the \emph{preceding} centre, $L_1=J+(S-W)$
the present rebased old set, $C=X+O$ the fixed
future. One of $U,T$ contains $L_1$ and the
other contains $C$.

In this nonroot case draw $I+\lastgroup$ as a connected
network. Use the
joining stars of Lemma~\ref{lem:joins} and a
contact with $\lastgroup$ from each class. Every used
face misses $U$ or misses $T$. Since $J$
and $C$ are on opposite shores,
\eqref{eq:oldface} holds. The sites of the
drawing belong to $W-X\subseteq S-X$.
Enlarge this drawing by joining all the
$S-X$ corners on each face meeting $I$ and
missing at least one of $J,C$. It stays connected
since every such face meets $I$. If it already
uses the face, keep a single star there.
Apply Lemma~\ref{lem:incident} with this $D_1$.

At most four components of the initial-direction
old shore miss $L_1$. In each remaining one
take the path to the first $J$ site from each
ordinary neighbour of $I$ on that component.
Such a path exists since each
component of $L_1$ meets $J$. Until the first
$J$ site all sites are in $S-X$, since the
shore misses $C$. Thus the enlargement of $D_1$
selects this component of $J$. Different shore
components give different selections. Keep the
components missing $L_1$ and those containing
a selected component of $J$. Their number is
at most $81+4$.

This choice gives the facial representatives too.
If a face meeting $I$ contains $J$, a selection
is on its rim by construction. Otherwise every
site of this old shore on the face belongs to
$S-X$ and so is reached by the enlarged drawing.
If its component meets $L_1$, the same path to
the first $J$ site gives a selection.

Now use these ordinary components, all components
of the future shore, and $\lastgroup$ as exterior networks.
Their total satisfies
\[
                            b'\le 81+4+6+1=92 .
\]
No inherited connections are used for these
networks. Each ordinary component of $I$ has
an ordinary edge to $\lastgroup+T$ by
Lemma~\ref{lem:joins}. At most three lack an
ordinary edge to $U$. Indeed such a component
$D$ is a whole component of $H=U+I$, free
in the crossing. Every component of $Y=H+\lastgroup$
meets $U$ since $Y$ minimises above $U$ and
an unattached component could be dropped at
strict saving. Thus $\lastgroup$ has an ordinary edge
to $H-D$, since otherwise its component could
not reach $U$. By Lemma~\ref{lem:erasure}
at $H$, $D$ is disallowed. Apply
Lemma~\ref{lem:small-free} to $H$.

\topic{Classes with at least two ordinary components}
Use a tree for each such class. Take one vertex
per ordinary component and use joining stars
at face centres as in Section~\ref{sec:join}.
Take a spanning tree, deleting leaf centres, and
expand each ordinary component into a tree.
At each component take one ordinary exit to
$\lastgroup+T$ and one to $U$ when possible. At a
star in a face missing $\lastgroup+T$ put an exit to
$U$ in every sector between consecutive spokes.
Such corners exist since the two spokes reach
distinct ordinary components of $I$. At a star
in a face missing $U$ use exits to $\lastgroup+T$
in the same fashion. Choose a corner next to
an $I$ run, so that the network used is included
among the exterior ones above.

Walk around the tree. Each part of the contour
between successive star exits follows one ordinary
component, from a spoke to the next spoke or back
to the same one. Count changes of \emph{side}
on that part, including its two ends. For each
ordinary component concatenate just its parts
in cyclic order around the component. At a
concatenation we skip an excursion along one
spoke and back. The two star exits beside that
spoke have the same side, so the concatenation
adds no changes. The resulting cyclic list
contains both sides whenever the two ordinary
exits exist. Thus that component contributes at
least two changes. These are distinct changes
in the original contour, also when the exits
are labelled more finely by network.

In particular, for a class with $d\ge2$ ordinary
components, $u$ of them lacking an ordinary
$U$ exit, we have at least
\[
                  2(d-u)\ \ge\ d+2-2u
\]
changes. This treats both kinds of joining stars
in the same tree.

\topic{Classes consisting of one ordinary component}
Include those having an ordinary $U$ edge and
the specified contacts to $\lastgroup$ and $T$ of
Lemma~\ref{lem:joins}. In a facial contact to
$T$ take the representative supplied above.
Only the parts present on the rim matter for
the contact condition. Each such tree gives three
changes
by keeping three exits. On a face seeing $U$ the
contact centre belongs to the one terminal involved.
On a face missing $U$ all the $I$ sites are in
just one class, which can use the centre itself.
These drawings are simultaneous with the first
ones. A face used by a joining star in a class of
size at least two either misses both terminals,
or misses $U$ and so has no other class.

Let $w$ be the number of included trees of
either kind, $d_0$ their total number of ordinary
components and $u_0$ the sum of the $u$ above.
By Lemma~\ref{lem:changes},
\[
        d_0+2w-2u_0\le 2(w+92)-4,
          \qquad d_0\le 180+2u_0 .
\]
This holds trivially for $w=0$.
The omitted singletons number at most $u_1+3$,
where $u_1$ lack an ordinary $U$ edge and the
other omissions are exceptional for the $T$ contact.

\topic{Total}
As $u_0+u_1\le3$, we have
\begin{equation}
 \cc(I)\le180+2u_0+u_1+3\le189 .
                                                               \label{eq:ccI}
\end{equation}
A new centre has at most one more ordinary
component because it is $I$ or $I+\lastgroup$. In a
child \eqref{eq:reset} each old component
at a successive departure endpoint meets the
centre, by the minimum above that centre.
The same holds at the initial position. At every
intervening gap at most four further components
suffice by Lemma~\ref{lem:rough}. At the root
each old component at an endpoint meets $P_0$.
The future bounds were proved independently.
If the capped prefix is empty its only old
shore is $P_0$ or the preceding centre. Its
future bound follows from the initial tests or
the construction of $S+O$ in the proof of
Lemma~\ref{lem:rough}. This proves both
assertions without a recurrence on the
component bound.
\end{proof}

All gaps used at extended anchors are covered
since they stay within the capped prefix.
The theorem bounds in particular the component
counts of $U,I,\lastgroup,T$ and of the proper prefixes
of both crossings in Lemma~\ref{lem:cross}. For
a bounded number of such partitions, the union
of their exceptional rims has a bounded number of
transitions in all, by Lemma~\ref{lem:dual}.
On a rim exceptional for just one partition each
other partition contributes at most two transitions
unless it too branches there.

\subsection{Recovering contacts by minimum cuts}\label{sec:short}

The component bound gives only the endpoints and branching points
of a contact. To recover the rest, we put an integer label on each
incidence of a site with a demand. Adding a potential at a site
changes all its labels by the same amount. We can describe a class
of labellings up to these changes by prescribing a bounded amount
of data. We show that the contact we want is recovered by the
minimum cost member of such a class. We shall use the same
minimisation again in Section~\ref{sec:prices}, where some of
the contact is unknown.

\subsubsection{Integer labels on incidences}

For $A\subseteq\sites$, $\one_A$ denotes its indicator vector.
For each demand $e$ give integer labels $v_e(x)$
to its arguments $x\in e$. A site vector added
to these labels is restricted to every demand.
Write $\tau_e$ for the refined weight of $e$, and use the
subscript $\mathrm{int}$ for the first, integer coordinate of a
refined price. Put
\[
 \Phi(v)=\sum_e\tau_e\,\osc_e(v_e),\qquad
 \osc_e(v_e)=\max_{x\in e}v_e(x)-\min_{x\in e}v_e(x).
\]
Thus $\Phi(\one_A)=f(A)$ for a site set $A$.
Separate additive constants on the individual
demands are immaterial. We can minimise
\begin{equation}
          \Phi(v+z),\qquad z\in\mathbb Z^{\sites},\qquad
                   z|_{P_{\rm fix}}=0                         \label{eq:signed}
\end{equation}
in polynomial time for polynomially bounded
labels and a nonempty protected set $P_{\rm fix}$.

This is the steepest descent method for $L$-convex functions
of discrete convex analysis~\cite[Chapter~7]{murota}. We give
the argument, including the treatment of the refined weights.
Each iteration uses a cut network of size linear in the incidence
list. Identify the
protected sites in the \emph{potential} and
allow their common value to vary. Subtract it
at the end. On this lattice $F(z)=\Phi(v+z)$
is submodular, since a maximum and a negative
minimum are submodular, and is invariant under
adding a common constant. The range of any
solution no more expensive than $z=0$ is bounded by
\[
  \max z-\min z
      \le\sum_{xy\ \mathrm{ordinary}} |z(x)-z(y)|
      \le 2\Phi(v)_{\rm int}/\omega.
\]
Use connectivity and the triangle inequality
on ordinary differences. In particular a minimum
exists.

The minimiser is unique up to translation.
Indeed two minima have the same absolute incidence
difference at each ordinary edge by its own
coordinate. Modulo two the absolute value has
no effect, so the two potentials, normalised
to zero on the protected sites, agree modulo
two everywhere by connectivity. Their midpoint
is integral. If they differ, some ordinary edge
has different signed differences. At the midpoint
its oscillation strictly drops from the average
and none exceeds its average, a contradiction.

Start at $x=0$. Minimise $F(u)$ on
$x\le u\le x+\one$, where $\one$ is the constant
one vector. Write $u=x+\one_D$. On each demand
let $A,B$ be the sets of arguments of maximum
and minimum current label in $v+x$. By integrality
the change in oscillation is
\[
               [A\cap D\ne\varnothing]-[B\subseteq D].
\]
Use one minimum cut with two auxiliary nodes
per demand. Selection is membership on the
source side. Use arcs of large capacity from
every site of $A$ to the first node and from
the second node to every site of $B$. Add
arcs of capacity $\tau_e$ from the first node
to the sink and from the source to the second
node. This gives the weighted change plus
$\tau_e$. Use the scalar convention of
Section~\ref{sec:sweep}.

To see progress, translate a global minimiser
$y$ so that $\min(y-x)=0$. Suppose
$p=\max(y-x)>0$. For either $z=y$ or
$z=y-(p-1)\one$, submodularity gives
\[
                F(u\wedge z)+F(u\vee z)\le F(u)+F(z).
\]
For $z=y$ the meet stays in the box, so the
join is a global minimum. At a coordinate of
gap $p$ it agrees with $y$, hence equals $y$.
For the other $z$ the join stays in the box,
so the meet is a global minimum. At a coordinate
of gap zero it agrees with $z$, hence equals
$z$. Consequently
\[
               y-(p-1)\one\le u\le y .
\]
Thus every box minimiser increases all coordinates
of maximum gap by one and leaves those of gap
zero fixed. In particular $x$ itself cannot
minimise in this box. Replacing $x$ by $u$ drops
the gap range by exactly one. A cut with no strict
improvement therefore certifies optimality and
is reached after polynomially many cuts.

A \emph{representative} of $v$ for these protected
sites differs from $v$ by adding a site vector
zero on $P_{\rm fix}$, up to separate demand
constants. Starting from a representative gives
exactly the same collection of feasible incidence
differences by translation of $z$. We will always
use this minimisation to obtain differences, even
when we do not know $v$ itself.

\subsubsection{Confinement to a group}

Let $B$ be a true group of a capped prefix.
Use a collection of demands meeting both $B$ and
its complement. On them put label one outside
$B$ and zero inside it. Use all zeros on the other
demands. Call the resulting labels $\alpha$.
Choose one marked name ${\mathcal L}$ with $B\subseteq U_{\mathcal L}$,
which exists by Lemma~\ref{lem:global}. Protect
$P_0$ and all the $0$-pins of ${\mathcal L}$, and allow
arbitrary additional protection.

\begin{lemma}[Confinement]\label{lem:confine}
Every minimiser of
\eqref{eq:signed} for $v=\alpha$ has the form
$\one_A$ with $A\subseteq B$.
\end{lemma}
\begin{proof}
Let $z$ be a minimiser. Consider its nonempty
levels $D'$, meaning positive levels $\{z\ge i\}$
or negative sublevels $\{z\le-i\}$ for $i\ge1$,
counted with multiplicity over the thresholds.
All are in $A_0$. Whenever $D'-B\ne\varnothing$
we have
\begin{equation}
                      f(B\cup D')>f(B).                     \label{eq:confine}
\end{equation}
Indeed $B\cup D'$ would otherwise have order at
most $\ell(B)$, by the priority of order. It is
originally free and contained in $U_{\mathcal L}$ by the
protection. Thus it would be an originally
allowed enlargement contradicting
Lemma~\ref{lem:global}.

Clear $z$ to zero outside $B$. We claim that
the saving in $\Phi$ is at least
\[
          \sum_{D':\,D'-B\ne\varnothing}
                        \big(f(B\cup D')-f(B)\big).
\]
On a demand missing $B$ we save the entire
oscillation of $z$, exactly the sum of its
mixed indicators over these levels. On a
demand within $B$ both sides vanish. Otherwise
all exterior arguments have one common baseline
in $\alpha$, zero or one. Returning them all to
the baseline increases the oscillation by at
most the distance from that baseline to the
interval spanned by their previous values.
This counts exactly the levels containing all
exterior arguments, on which that demand ceases
to be mixed after enlargement of $B$. This
proves the claim. By \eqref{eq:confine}
the minimiser must already vanish outside $B$.

Clip the remaining values to $[0,1]$. This
cannot hurt any oscillation, as all labels within
$B$ are zero in $\alpha$ and the other labels
are bits. For any excess follow an ordinary path
inside connected $B$ and then one ordinary exit,
which exists since $P_0$ is nonempty. Somewhere
along this path an edge oscillation would strictly
decrease, a contradiction.
\end{proof}

\subsubsection{Data determining a representative}

Orient each ordinary edge once. For a site vector
$z$, let $\partial z$ denote its gradient. Write $(\partial z)_{uv}=z(u)-z(v)$. Rotate
oriented edges consistently to orient the dual,
so that a directed crossing from old to future
has the sign of old minus future in the primal.
The signed boundary at a dual vertex is the sum of incoming
values minus the sum of outgoing values.
A signed edge vector with zero signed boundary
in the dual is a gradient $\partial z$. Indeed
its signed sum on every facial walk vanishes,
and these walks generate the cycle space on the
sphere. Equivalently, integrate along a spanning
tree and sum the enclosed faces on each fundamental
cycle.

For an incidence vector take the difference
at the two arguments of each ordinary edge in
the order just fixed. Regard these differences
as a signed dual flow. At each occurrence of
an edge on a charged rim take the \emph{discrepancy}
between the successive facial labels and the
ordinary labels, subtracting the ordinary
difference from the facial one in the same
direction. A site shift changes neither the
signed boundary of the flow nor the discrepancies.

\begin{lemma}[Listing incidence differences]\label{lem:short}
Fix a bounded number of known connected
protected sets, at least one, allowing overlaps.
Choose an ordinary tree spanning each internally.
Consider incidence labels with polynomially
bounded integer differences such that
\begin{enumerate}
\item the ordinary flow vanishes on the chosen trees,
\item its signed boundary is nonzero at boundedly
      many dual vertices, and
\item the discrepancies are nonzero at boundedly
      many rim occurrences.
\end{enumerate}
With the union of the sets protected, the minimising incidence
differences in \eqref{eq:signed}, over \emph{all}
these inputs, belong to a polynomial list computable
from the protected sets and the stated bounds alone.
\end{lemma}
\begin{proof}
Guess the signed boundary and discrepancies,
including values. Choose a reference site on
one protected tree and fixed simple ordinary
paths from it to a site of each other tree.
Guess also the true signed sum of the ordinary
differences along each such path. The number
of integers guessed is bounded and each has
polynomial range.

Route the boundary on any dual spanning tree.
Reject if the boundary sum is nonzero. The
routed flow differs from the true flow by
an integral gradient $\partial z$. Compute
$z$ on the protected sites, normalising it to
zero at the reference site. Use the difference
between routed and guessed sums on the paths
and the routed differences alone on the trees.
Check consistency at overlaps. Extend these
values by zero elsewhere and subtract their
gradient. For true guesses what remains is the
true ordinary flow up to a site shift vanishing
on the protected sites.

Add the discrepancies along every charged rim
and integrate to get facial labels, checking
consistency. These use the very same site
shift up to individual demand constants. We
now have a representative of polynomial range,
so \eqref{eq:signed} gives the required differences
by uniqueness. This construction may include
extra answers. It needs no way to recognise
the true guesses.
\end{proof}

\subsubsection{Whole contacts}

Consider disjoint $B,T$ in a partition with
$r$ ordinary components in total, $r$ bounded,
where $B$ is a true group. Use for $\alpha$
\emph{all} demands contained in $B+T$ meeting
both sets, labelled one on $T$ and zero on $B$.
Their total refined weight is $\Phi(\alpha)$.

Use protection as in Lemma~\ref{lem:confine}
by trying all marked names for $B$. When $T$
is also a true group, add the same protection
for $T$. The number of connected sets is
bounded by $1+2q_{\max}$. On an ordinary tree
within any such set the true flow is zero,
since a nonzero edge must run between $B$ and
$T$ and the protected set misses at least one.

On a rim contained in $B+T$, the ordinary flow
telescopes, and when charged its entries are
the successive differences of the facial labels.
On a rim missing one of $B,T$ all differences
are zero. Thus both the signed boundary and
discrepancies are supported only at rims seeing
$B,T$ and a third part. The total transition
count there is at most $6(r-1)$ by
Lemma~\ref{lem:dual}. This proves all hypotheses
of Lemma~\ref{lem:short}.

Under either of the following conditions the
minimum with the true protection gives
\emph{exactly} the true incidence differences.
\begin{enumerate}
\item $T$ is also a true group. Negating the
labels and potential interchanges the two
sides, up to constants on demands. Confinement
then requires the potential to vanish outside
each of two disjoint sets.
\item Adding any nonempty $A\subseteq B$ at
$T$ cannot give a strict saving by a single step
of relative price below $h$, where
$\Phi(\alpha)\le h$. Suppose a minimising
correction $\one_A$ were nonzero. By uniqueness its objective
is strictly better than that of the zero correction.
But
\begin{align}
 f(T+A)-f(T)&\le\Phi(\alpha+\one_A)-\Phi(\alpha),\notag\\
 d(T,T+A)-f(T)&\le\Phi(\alpha+\one_A).                      \label{eq:arc-step}
\end{align}
On a demand of the collection the state change
is exactly the change in oscillation, and no new
charge can arise on the step since the demand
was already mixed. On every other demand a new
charge requires a mixed selection $A$. This
proves both inequalities. Hence $A$ gives the
excluded saving.
\end{enumerate}
Hence we obtain the ordinary contact directly
from the signed ordinary support. Include all
outputs of the required format in the list,
without testing the hypotheses about the unknown
group. Complete the incident labels as needed,
using the exceptional rim guesses of
Section~\ref{sec:geom}. On every other incident
rim the directed transitions specify the two
intervals. A charged contact with no ordinary
crossing between the parts on its rim must
itself be exceptional.

We will use the list in the following situations.
\begin{enumerate}
\item The ordinary contact of two distinct
disjoint true groups in a bounded-component
partition, by the first condition.
\item The contact $E_{\rm ord}(\lastgroup,T)$ in
\eqref{eq:cross}. Here $\Phi(\alpha)\le
d(H,Y)-f(H)\le a_U$, since the pure $\lastgroup,T$
demands first charge on the last step. Inward
from $T$, a cheaper gap first requires the peak.
Thus $T$ is fixed even below $a_T>a_U$, by
Lemma~\ref{lem:gaps}. Every subset of $\lastgroup$
is permitted there. Use the second condition
with $h=a_U$, taking the empty contact if
$a_U=0$. This covers one-step departures.
\item The contact $E_{\rm ord}(C_1,T)$ when
$C_1$ is the first group in a nonempty proper
prefix $I$ and forms part of a bounded-component
partition with $T$. Here $\Phi(\alpha)\le
d(U,U+C_1)-f(U)\le a_U$. Use the same fixedness
and permission for subsets of $C_1$.
\end{enumerate}

\section{Constructing candidate orders}\label{sec:orders}

We are now ready to describe a transition of the dynamic programming
algorithm. Recall that a crossing has the form
$U\leadsto U+I\to U+I+\lastgroup$, with $T$ the complement of the last set.
An entry consists of the ordered groups making up $I$. If we knew
$U$, the ordinary edges between $\lastgroup$ and $T$, and one site of $\lastgroup$,
we could recover $\lastgroup$ by a connected component computation. We
shall use this observation each time we read an entry.

It is useful to distinguish the information that is kept from one
round to the next from the information tried within a round.
Table~\ref{tab:data} summarises this distinction.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.17\linewidth}p{.77\linewidth}@{}}
\toprule
Object & Information specified\\
\midrule
Entry & The ordered list of movements on $I$, possibly empty.\\
Record & An entry, a sign, the contact of the last group with
the remaining future, and a site of that group.\\
Proposal & A record together with the labels at the exits of $I$
in the partition $(U,I,\lastgroup,T)$.\\
Source & The part of an extended order used to test a boundary,
with two breaks identifying the central portion
(Section~\ref{sec:shifted}).\\
\bottomrule
\end{tabular}
\caption{Only entries are kept between rounds. In particular the
table is not indexed by the initial shore $U$.}\label{tab:data}
\end{table}
\subsection{Reading and combining entries}\label{sec:read}

An order specifies a list of disjoint nonempty movements. For an order $\pi$ we denote by $\rev(\pi)$ the list in reverse
order, keeping each movement intact.

An entry contains just the ordered proper prefix, possibly empty. To \emph{read} it for a
given sign, try all contacts from the list of
Section~\ref{sec:short} for its missing last group
with the remaining future. Try every site as seed
of this last group. The true seed will be its
highest numbered site. Call the order with sign,
contact and seed a \emph{record}. On a given
interval and starting state check it directly.
Move the stated prefix. On the still available sites
delete the claimed contact edges and take the ordinary
component of the seed for the last group. This recovers
the true group on a true record by connectivity.
Check the entire passage for membership, permission,
prices and a strict saving.

For the crossing \eqref{eq:cross} use a \emph{proposal}
consisting of the record data for this crossing and
the labels at the exits of $I$ in the partition
$(U,I,\lastgroup,T)$. Include the full labels of incident
demands, using the bounded exceptions of
Section~\ref{sec:geom}. Indeed a face meeting $I$
with just two transitions has its other interval
specified by the ordinary exits. We will keep
such information only during a round. The shore $U$
and the parameters $\kappa,a_U,a_T$ need never be supplied.

\subsubsection{Combining two entries}
Consider the split of Lemma~\ref{lem:cross}.
Let the two ordered proper prefixes be
$\pi_L,\pi_R$, read from the split point outwards.
The two omitted groups are $C_1$, the first group
of the original crossing, and $\lastgroup$, respectively.
Thus the required order on $I$ is
\begin{equation}
                      C_1,\quad \rev(\pi_L),\quad\pi_R .
                                                               \label{eq:transition}
\end{equation}
Try every ordered pair of entries in the preceding
table with disjoint sites. This includes taking
two copies of the empty prefix. Temporarily remove
the sites of both from the ordinary graph. Guess
the three ordinary contacts of $C_1$ with $U,\lastgroup,T$
from the fixed list. They are on it for the
following reasons.
\begin{itemize}
\item $C_1,U$ form the last contact of the left
crossing, which is read in reverse.
\item $C_1,\lastgroup$ are disjoint true groups.
\item $C_1,T$ give the first-group application
at the end of Section~\ref{sec:short}.
\end{itemize}
All the required partitions have bounded component
counts by Theorem~\ref{thm:uniform} and connectivity
of the groups. Delete the three contacts and take
the component of a guessed site of $C_1$. With
the true guesses every other exit went to one of
the two removed prefixes. Thus we recover $C_1$
and can form \eqref{eq:transition}. Restore the
drawing and form proposals for this order, trying
both signs, the listed $\lastgroup,T$ contacts, seeds and
all exit classifications by Lemma~\ref{lem:exits}.
We never needed the actual starting gaps of the
two smaller crossings.

\subsection{Reading the auxiliary orders without the free domain}

Fix a choice $(S,O,J)$ of \eqref{eq:three}. Suppose
the centre $J$ and its labels on incident demands
are known. Put
\[
     Z_O=\bigcup_{e\cap J\ne\varnothing}(e\cap O),\qquad
     N'=J+(S-X_S),\qquad
     \widehat N=J+\big(A_0-(Z_O+J)\big).
\]
Here the union is over all demands. We know $\widehat N$
even without knowing $S$ or $X_S$. We have
$J\subseteq N'\subseteq\widehat N$.

\begin{lemma}[Insertion]\label{lem:insert}
At every attained auxiliary departure endpoint $W$,
including the start $S$, there is no gain from $S$
by additions in $D\cap O$ at relative refined step
prices strictly below $q_S(W)$.
\end{lemma}
\begin{proof}
Take $Z_0\subseteq Z_1\subseteq O$, $Z\subseteq O$
and $W\subseteq R\subseteq R'\subseteq S$. Intersect
the step $S+Z_0\to S+Z_1$ with $W+O$, and the
step $R+O\to R'+O$ with $S+Z$. In both cases the
subtracted union is $S+O$. Hence
\begin{align}
 d(W+Z_0,W+Z_1)&\le d(S+Z_0,S+Z_1)+\psi(W)-\psi(S),
                                                          \label{eq:insert}\\
 d(R+Z,R'+Z)&\le d_\psi(R,R')+f(S+Z)-\psi(S).             \label{eq:hold}
\end{align}
Suppose there were such a gain ending at $S+Z$.
Insert its additions at $W$ after the clipped
passage from $X_S$. By \eqref{eq:insert} these steps
cost strictly less than $\kappa$, since
$q_S(W)=\kappa-f(S)+\psi(S)-\psi(W)$.
Hold $Z$ through the return from $W$ to $S$.
By \eqref{eq:hold} the return still costs strictly
less than $\kappa$ on each step, since $d_\psi<\beta'$
and $f(S+Z)<f(S)$. This contradicts the exclusion
at $S$ in Lemma~\ref{lem:earlier}.
\end{proof}

\begin{lemma}[Reading a prefix]\label{lem:read}
At a successive departure start $J+(S-W)$ of the
auxiliary capped prefix assume $\mathsf P(E,q_S(W))$
in the rebased parent. If the next departure fits
the auxiliary cap it is the unique least gain also
in the enlarged interval up to $\widehat N$. If
none fits, none fits in the enlargement.
\end{lemma}
\begin{proof}
Write $q=q_S(W)$ and $X=X_S$.
For a gain fitting the auxiliary cap the relative
bound at this start is $q$. Apply Lemma~\ref{lem:clip}
with $\phi=f$ successively at
\[
                        D,\qquad \sites-X,\qquad S+J.
\]
Use the actual increment at each base. The first
comparison is pressure on $E$. In the second,
possible extras all lie in $D\cap X$. Use deletion
at $X$ by \eqref{eq:anchors} and \eqref{eq:q}.
In the third the extras lie in $D\cap(O-Z_O)$.
For such additions the relative prices at $S+J$
are identical to those at $S$. A demand seeing $J$
sees no added site, and other demands see identical
bits. Use Lemma~\ref{lem:insert}.

Each base contains $N'$, and together they intersect
in $N'$. All three comparisons have strictly positive
state cost on nonempty selections reached under
the bound, by refinement since the selections
avoid $P_0$. Thus we obtain a gain in $N'$ with no
larger list. Using any extras strictly worsens
the original list by the strict part of the lemma.
Hence an eligible enlarged gain cannot beat or
tie the true canonical gain unless it is that gain.
A better gain would
itself fit the cap by its maximum key. If the next
true departure does not fit, an eligible enlarged
gain would give an eligible true gain, impossible
by Lemma~\ref{lem:gaps}.
\end{proof}

To read an auxiliary order, start at $J$ and
expand each preceding entry into all its records
of the required sign. Check them from the current
position in $[J,\widehat N]$. Choose the least
sorted list among the passing gains and repeat
from its end. Emit every prefix through a gain,
including the empty choice, and stop if none
passes. There are at most $|\sites|+1$ choices. No cap
test is needed. When a true next gain is needed
it is present by induction, with the true last
movement recovered since every remaining neighbour
of that movement beyond it is across its stated
contact. The lemma makes that gain win even in
the presence of extraneous records. This proves
exact recovery through any requested endpoint
for which the hypotheses hold at all preceding
starts.

\subsection{Which portions to read}

Assume $I\ne\varnothing$. The proof will use
one of two cases, specified by comparisons of
allowances. The algorithm tries both, all prefix
choices and both orientations when applicable.

Start with the held choice $S=U$, $J=I$, $O=\lastgroup+T$.
If its terminal allowance is less than $a_T$,
use that entire capped sequence. Call this the
\emph{held case} and $P$ its terminal position
in $U$ coordinates. Otherwise read through the
first $P_1$ with $q_U(P_1)>a_T$. There is no
tie. In fact the ordinary coordinates of
\[
           \kappa-q_U(W)-f(T)=f(U)-f(I)+f(I+(U-W))-f(T)
\]
modulo two give precisely the cut of $W+T$.
Here we use that addition of cuts modulo two
takes symmetric difference of their shores.
This cut is nonempty since $W+T$ contains $P_0$
and misses $I$. Lemma~\ref{lem:read} applies
through the stated choice. When $U$ is on the
initial side use Corollary~\ref{cor:coverage}
on that side. When $T$ is on the initial side,
all starts actually needed have allowance below
$a_T\le \kappa-f(J_0)$. A step producing a much
larger allowance only needs the preceding one.

\begin{lemma}[Release]\label{lem:visible}
At the first held position $P_1$ with
$q_U(P_1)>a_T$, the contact $E_{\rm ord}(U,\lastgroup)$
belongs to the list of Section~\ref{sec:short}.
\end{lemma}
\begin{proof}
Use the second condition of that section on
the whole contact, with group $\lastgroup$ and
opposite shore $U$. The pure $U,\lastgroup$ demands
contribute at most $d(H,Y)-f(Y)\le a_T$,
since they all cease charging at $Y$.
By Lemma~\ref{lem:insert} no subset of $\lastgroup$
can give a gain at $U$ at relative prices
below $q_U(P_1)$. Indeed $\lastgroup\subseteq D\cap O$
in the held reading, and every subset is
permitted. This proves inclusion.
\end{proof}

The $I,\lastgroup$
contact is given on the proposal and the $\lastgroup,T$
contact is already listed. Recover $\lastgroup$ from all
its exits and the seed. We can now use both full
choices with centre $J=I+\lastgroup$, obtaining the needed
labels at $J$ from the proposal and the classifications
at the exits of $\lastgroup$.

The full left sequence still has terminal allowance
strictly greater than $a_T$. Indeed unite its earlier
held passage to $I+(U-P_1)$ with $\lastgroup$ throughout.
In \eqref{eq:join} the subtracted intersection with
$I+\lastgroup$ is always $I$, so no step relative to $I+\lastgroup$
is more expensive than before relative to $I$. Likewise
for the terminal relative state. The terminal state
of the full capped sequence is at least as cheap
as any attainable state below the common full cap.
Otherwise unite the cheaper state's passage with
that terminal state. The subtracted meets are no
cheaper than the terminal state by its minimum below
itself. This gives another gain under the cap, a
contradiction.

\topic{Full case}
Compare the terminal allowances of the two full
sequences. They are distinct, as are all cross-side
allowances. For positions $X_U\subseteq P\subseteq U$
and $X_T\subseteq P'\subseteq T$ compare
\[
         f(U)+f(J+(U-P))\quad\text{and}\quad
         f(T)+f(J+(T-P')) .
\]
The difference modulo two again contains a nonzero
ordinary coordinate, since it gives the cut of $P+P'$.
This set contains the immutable sites and misses $J$.

Orient the crossing with the side of smaller
terminal allowance first. Read that side through
its terminal position and the opposite side just
through its first position with allowance greater
than this smaller terminal value $q_*$. Such a
position exists strictly after the opposite initial
position. If the original left side comes first
use the strict inequality just proved. Otherwise
the new first side already starts with $a_T>a_U$.
By Corollary~\ref{cor:coverage},
$q_*\le \kappa-f(J_0)$, using whichever shore is on the
initial side. Thus Lemma~\ref{lem:read} applies
at every start needed, including on the opposite
side up to the crossing of $q_*$.

\subsection{The two orientations of the extended order}\label{sec:extended}

In the full case use $U,T$ afresh for the first
and opposite shores, $Y=\sites-T=U+J$, $O=T$.
The central order can have been reversed.
Keep the original notation in the held case,
so $J=I$, $H=U+J$, $O=\lastgroup+T$ and $Y=H+\lastgroup$.
Use $A\to Q=A+B$ for the peak in the chosen
orientation and $\sigma$ for its sign.
In both cases $U$ minimises up to $A$ and $Y$
minimises from $Q$. Write $X=X_U$ and let $P$
denote the terminal position of the chosen first
sequence, with
\begin{equation}
 \begin{gathered}
   R=U-P,\qquad L_*=R+J,\qquad \psi(W)=f(W+O),\\
   p=f(U)+\psi(P)-\psi(U),\qquad q=\kappa-p=q_U(P).
 \end{gathered}                                                \label{eq:pq}
\end{equation}
In both cases $q\le \kappa-f(J_0)<\beta-f(J_0)$.
In particular pressure on $E$ excludes selections
with all relative step prices even \emph{at most}
$q$ and a strictly negative end. We have
\begin{equation}
  \begin{array}{ll}
   f(Y)<p\le f(U)&\text{in the held case},\\
   p\le f(U),\quad p<f(Y)&\text{in the full case}.
  \end{array}                                                 \label{eq:ranges}
\end{equation}
The first sequence gives a proposed passage
$P\leadsto U$ by reversing its movements. In the
full case the opposite auxiliary sequence gives
a proposed passage after $Y$, shrinking the
opposite future. Its last group is the one crossing
the allowance $q$. All these ordered sets, including
$R$ and $J$, are supplied as trial data. Neither
$P$ nor $U$ need be supplied.

\subsection{A crossing that changes orientation}\label{sec:example}

The orientation used for comparing two orders can differ from the
orientation of the entry we wish to construct. We illustrate this
with the weighted path in Figure~\ref{fig:example}.
Use the abstract sweep model with five free sites on
a path, a fixed old end $s$, a fixed future end $t'$,
only singleton movements and no charged faces.
We show the integer coordinates, which decide all
the comparisons in the example.

\begin{figure}[htbp]
\centering
\resizebox{.88\linewidth}{!}{%
\begin{tikzpicture}[x=1.84cm,y=1cm,font=\small]
\draw[black!58,thick] (0,0)--(6,0);
\foreach \x/\lab in {0/s,1/1,2/2,3/3,4/4,5/5,6/t'}{
  \node[draw=black,fill=white,circle,minimum size=18pt,inner sep=0pt] at (\x,0) {$\lab$};}
\node[draw=black,fill=black!15,circle,minimum size=18pt,inner sep=0pt] at (4,0) {$4$};
\foreach \x/\weight/\gap in {.5/1002/0,1.5/1006/1,2.5/1003/2,3.5/1009/3,4.5/1008/4,5.5/1001/5}{
  \node[black,above] at (\x,.13) {$\weight$};
  \draw[black!78] (\x,-.12)--(\x,-.24);
  \node[black!78,below] at (\x,-.24) {$\gap$};}
\draw[->,black,thick] (3.5,.76)--(4.5,.76);
\node[above,black] at (4,.78) {peak};
\node[black!78,anchor=east] at (.03,-.46) {gap};
\end{tikzpicture}}
\caption{The weighted path. At gap $i$ the first $i$ free sites
are old. The number above each edge is its weight. The peak step
moves site $4$.}\label{fig:example}
\end{figure}

Moving left to right costs at most $2017$ per
step. The first out-of-order movement would pay
three edges. Thus the sorted optimum has just
the displayed gap order. Its first saving from
gap $0$ is gap $5$, and its peak moves site $4$.
The cheapest interior gap is $2$. Its two children
are the crossings $2\leadsto0$ and $2\leadsto5$. In the
latter the split at $4$ gives $4\leadsto2$ and $4\to5$.
For example, the step at site $4$ costs $1009+1008=2017$.
The clearance for the crossing $4\leadsto2$ is thus $2017-1008=1009$.
The following table gives all crossings containing this peak,
in order of increasing length.

\begin{center}\small
\begin{tabular}{@{}ccll@{}}
\toprule
Crossing & $a_U$ & Ordered proper prefix & Last site\\
\midrule
$3\to4$ & $1008$ & empty & $4$\\
$4\leadsto2$ & $1009$ & $4$ & $3$\\
$2\leadsto5$ & $1014$ & $3,4$ & $5$\\
$0\leadsto5$ & $1015$ & $1,2,3,4$ & $5$\\
\bottomrule
\end{tabular}
\end{center}

In each auxiliary reading the centre is an
interval, and the extra cut on its far side
is constant. It cancels in the allowance.
Consequently at gap $i$ the allowance is $2017$
minus its edge weight. Each reading below grows
the centre along its near side. As before a
first move out of order would pay two new edges.
All auxiliary steps shown fit their strict caps
since the adjacent edge sums used are below $2017$.

At $4\leadsto2$ the held reading moves site $5$
and reaches allowance $1016$, above $a_T=1014$.
We release site $3$. Of the two full readings
the right one again moves site $5$, reaching
$1016$. The left one moves $2,1$ in this order,
from gap $2$ through gap $1$ to gap $0$.
This is itself a two-step gain. It reaches
$1015$, the smaller terminal allowance, so
the extended order goes left to right. We
must reverse its central portion to recover
the desired crossing $4\leadsto2$.

At $2\leadsto5$ the held reading again uses $2,1$,
reaching $1015$. This time $a_T=1016$ so the
last group stays implicit. At $0\leadsto5$ the
held reading is empty. This is the crossing
at which the final record is needed.

\subsection{One threshold for the extended order}\label{sec:shifted}

Use the orientation of \eqref{eq:pq}. Our next
task is to bound the number of possibilities for the
following directed part of the ordinary cut.
\begin{equation}
 \Omega=\delta(P+O)\setminus E_{\rm ord}(J,O),
       \qquad \text{directed from }P+O\text{ to }L_*=R+J .
                                                               \label{eq:omega}
\end{equation}
Here $\delta$ is the ordinary edge cut. The table
knows $R,J$ and the labels at $J$, so it can compute
this contact without knowing $P$ or $O$.

\subsubsection{The source for word comparisons}

The complete order for the proof is as follows.
In the held case it is $P\leadsto U\leadsto H\to Y$.
In the full case it is $P\leadsto U\leadsto Y$
followed by the stated opposite auxiliary portion.
Write $Z_*$ for its final position, $B_*$ for the
last group, $H_*=Z_*-B_*$ and $F_*=\sites-Z_*$.
Thus in the held case
\[
                  Z_*=Y,\quad B_*=\lastgroup,\quad H_*=H,\quad F_*=T.
\]
In the full case $Y\subseteq H_*$ and we put
$S_*=H_*-Y\subseteq T$. In the held case put $S_*=\varnothing$. The \emph{source} supplied to the comparison is
the order of the movements before the last step
on the \emph{active} set
\begin{equation}
                   \mathcal A=H_*-P=R+J+S_* ,                 \label{eq:active}
\end{equation}
with breaks between these three portions. It
does not require $B_*$ or the other terminal labels.

\subsubsection{The paths to compare}

Use the same two partitions for both choices.
\begin{equation}
                      (U,J,O),\qquad (P+O,L_*).
                                                              \label{eq:wordparts}
\end{equation}
Their component counts are bounded by
Theorem~\ref{thm:uniform}, using the original
crossing and the first auxiliary reading.
In particular the held choice uses $O=\lastgroup+T$
as a single part here. A rim is
\emph{exceptional} if either partition has
at least three transitions there, and \emph{regular}
otherwise. On a regular rim each contact in
$\Omega$ continues to a contact of the same kind.
Indeed a rim meeting all three of $J,O,U$ is
exceptional. If it sees $J,O$ alone it contains no $\Omega$ edge.
The other rims meeting $\Omega$ are ordinary
two-transition rims of the second partition.
Hence $\Omega$ consists of a bounded number of simple
open dual paths, called \emph{words}, and individual
letters, after the breaks of Section~\ref{sec:geom}.
At an intervening rim the old interval is that of
$P+O$, the future interval that of $L_*$. Orient
dual paths by the convention of Section~\ref{sec:short}.

Name every letter incident with an exceptional
rim separately. Open each remaining cycle by
naming one letter separately as well. A word
of one letter is permitted. We compare all the
remaining words as a single family, using projections
of the proposed orders themselves. To justify these
tests we need a price at which the whole proposed
order crosses a single threshold. This price is for
the proof. Its evaluation could require knowledge
of sets not given in the table.

\subsubsection{The comparison price}

Write $g$ for the modified refined price.
Keep every refined weight $\tau_e$. The following
formulas are in units of that weight and use old
sets $W$. On steps, evaluate a negative containment
test at the lower end and a positive intersection
test at the upper end. In particular evaluate
$[e\cap U\not\subseteq W]$ at the lower end.
Leave ordinary mixed charges unchanged except as
specified.

\topic{Full case}
On a demand seeing $U,T$ but missing $J$ take
\begin{equation}
 g_e(W)=1+[e\cap U\not\subseteq W]
                         +[e\cap T\cap W\ne\varnothing].
                                                               \label{eq:fullprice}
\end{equation}
On a demand seeing $U,J,T$ take constant one.

\topic{Held case}
On a demand seeing $U,O$ take
\begin{equation}
 \begin{cases}
  1+[e\cap U\not\subseteq W]-[e\cap O\subseteq W]
                                  &\text{if it misses }J,\\
  1-[e\subseteq W]                 &\text{if it meets }J .
 \end{cases}                                                    \label{eq:heldprice}
\end{equation}
Omit the last subtraction in either line if the
demand sees $T$. Its $T$ arguments stay future on
the true order. Keep the same rule on trials even
if those arguments are selected.

The price $g$ satisfies the projection inequalities
by the fixed-argument interpretation in
Section~\ref{sec:sweep}. We have $f\le g$, including the corresponding
step inequalities. In \eqref{eq:heldprice} if
all $O$ arguments are already old but a $U$
argument is still absent, at least one unit
remains.

Write $d_g$ for the step price of $g$. We have, on states and the
corresponding steps,
\begin{align}
  g(W)&= f(U)+\psi(W)-\psi(U)
                           && (P\subseteq W\subseteq U),       \label{eq:gleft}\\
  g(W)&= f(W)              && (U\subseteq W\subseteq Y).
                                                               \label{eq:gcenter}
\end{align}
In the full case we also have
\begin{equation}
  g(\sites-W)=f(T)+f(W+U)-f(T+U)\qquad(W\subseteq T)              \label{eq:gright}
\end{equation}
with steps read in reversed coordinates. For
\eqref{eq:gleft} a pure $U,O$ demand has just
its missing-$U$ bracket variable, and a demand
seeing all three parts is constantly mixed also
in $\psi$. At the centre all $U$ arguments are
old and all $T$ arguments future. The last identity
follows by the same calculation at the opposite end.

For any two distinct comparable states of the
oriented rebase in the full case, or of $[P,Y]$
in the held case, the prices in $g$ are distinct. An ordinary edge on the
boundary of their difference has a nonzero change
in its own coordinate, even under \eqref{eq:fullprice}
or \eqref{eq:heldprice}. In changing one endpoint
of such an edge, no other test on that edge changes.
Their difference is proper since immutable sites
stay fixed. In the held case this uses that no site of
$T$ changes. Outside $[P,Y]$ in this case we use the
site code if refined prices tie.

\subsubsection{Why the entire order is forced}

Use the oriented rebase, with free sites $D$.
By a trial starting at $P$ in this domain we mean
a passage with originally permitted movements in
$D$ that only adds sites. Its ambient upper end
is $P\cup D$. For comparison in the full case
restrict the upper end further to
\[
                        C_{\max}=\sites-X_T ,
\]
where $X_T$ is the anchor on the opposite side.
Indeed $X_T$ contains every fixed future site of
this orientation, and the complete order stops
before or at this bound. In the held case keep the
whole ambient upper end. Use the same sign as the
peak for all increasing passages in this comparison.

\begin{lemma}[Peak bound]\label{lem:peakcomparison}
Let $m$ be a refined price satisfying the projections,
dominating $f$ on steps and states, and agreeing
with \eqref{eq:gleft} on the whole left interval,
including steps. Every gain in $m$ from $P$ in
the oriented rebase has a key at least $\kappa_s$.
\end{lemma}
\begin{proof}
The first auxiliary reading gives a minimum at
$P$ on $[P,U]$ with $m(P)=p$ and a passage
$P\leadsto U$ of $m$-steps strictly below $\kappa$.
Suppose a gain from $P$ ends at $M$ with all its
keys below $\kappa_s$. Replay $P\leadsto U$ by union
with $M$. The subtracted intersections in
\eqref{eq:join} have price at least $p$. Hence
every replay step is still strictly below $\kappa$,
and
\[
 f(M\cup U)\le m(M\cup U)
    \le m(M)+m(U)-m(M\cap U)<f(U).
\]
Precede the gain and replay by the clipped passage
from $X_U$ to $P$ of Lemma~\ref{lem:earlier}.
All physical keys are below $\kappa_s$. This contradicts
the exclusion at $U$ in that lemma.
\end{proof}

\begin{lemma}[Canonical extended order]\label{lem:shiftmin}
The complete order is the unique least gain
from $P$ in $g$ with the indicated upper end.
Its peak is $A\to Q$, and both auxiliary portions
have refined steps strictly below $\kappa$. We have
$g(Z_*)<g(P)=p$, and $P$ minimises on $[P,H_*]$
and $Z_*$ on $[P,Z_*]$.
\end{lemma}
\begin{proof}
The price identities \eqref{eq:gleft}--\eqref{eq:gright}
and the strict auxiliary caps give the stated
step bounds. The central portion has its original
keys and hence the indicated peak. The end saves
by \eqref{eq:ranges} in the held case and by the
opposite allowance crossing in the full case.
Take a least gain from $P$ in $g$. Its highest
key is at most $\kappa_s$ by this competitor and at
least $\kappa_s$ by Lemma~\ref{lem:peakcomparison}.
The site code forces exactly the step $A\to Q$.

\topic{Before the peak}
Compare passages from $A$ back to $P$ using
reversed coordinates. The successive departures
from $A$ down to $U$ in the reference are still
least gains in $g$. Indeed at the start of each
such departure $g=f$. Every competing $g$-gain
is therefore an $f$-gain with no larger list of
keys in $f$. The true steps have identical keys
in both prices, so Lemma~\ref{lem:gaps} for the
physical reference proves the assertion. From $U$
down to $P$, \eqref{eq:gleft} identifies the
remaining interval with part of the first auxiliary
reference up to constant price shifts. Its required
departures are least even in the larger auxiliary
domain. All these comparisons preserve the site
code up to common shifts by \eqref{eq:prices}.
Thus the complete prefix up to $A$ is optimal
for its fixed ends by Lemma~\ref{lem:gaps}.

\topic{After the peak}
The target is $g<p$. If $Q=Z_*$ nothing remains.
Otherwise the successive departures from $Q$
through $Y$ are least in $g$ by the same comparison
with $f$. They reach $Y$ because it minimises on
$[Q,Y]$, in either choice of orientation.
In the held case they first meet the target at $Y$,
since the preceding central gaps cost at least
$f(U)$. In the full case even $f(Y)>p$. From
$Y$ on, the entire interval $[Y,C_{\max}]$ is
the opposite auxiliary problem up to the shifts
in \eqref{eq:gright} and \eqref{eq:prices}. The
opposite auxiliary sign is $\sigma$, and its old
sets $J+(T-W)$ acquire just the fixed set $U$.
Its successive least gains first meet the target
at $Z_*$ by the stopping rule. Indeed between
successive departures' endpoints the intermediate
gaps are no cheaper than the preceding endpoint.
Lemma~\ref{lem:gaps} with threshold $p$ proves
optimality of the entire suffix.

With the peak fixed the two portions can be
optimised separately, since adding a common
multiset of keys preserves comparison. Both are
unique. The assertions about minima now follow
from Lemma~\ref{lem:gaps} and distinctness on
$[P,Z_*]$.
\end{proof}

For a nonempty $C_1\subseteq\mathcal A$, restrict
the source to its movements in $C_1$. Projection by meet with $P+C_1$ or join with $H_*-C_1$
gives the following respective bounds on every step,
by Lemma~\ref{lem:shiftmin}.
\begin{align}
 P\leadsto P+C_1&:\qquad d_g\le g(P+C_1)+q,\label{eq:projhi}\\
 H_*-C_1\leadsto H_*&:\qquad d_g\le g(H_*-C_1)+q.\label{eq:projlo}
\end{align}
Indeed all the subtracted sets are in $[P,H_*]$.
The reverse of the first passage gives a strict
saving since $g(P+C_1)>p$. We will give a condition
for a saving on the second passage below.

\section{Bounding the number of different boundaries}\label{sec:boundaries}

Consider two possible boundaries with the same end data. A path
of one boundary may agree with a path of the other for a while
and then leave it. We shall count the common portions at which the
second path extends the old side of the first at \emph{both} ends.
A single face at which the paths take different turns can also
give such an extension. We call these events violations.

We give a test which the boundary of an optimal crossing always
passes. If a second boundary also passes the test, we show that
the number of violations is bounded by an absolute constant.
Finally, we count the leaves of a tree of prefixes. This last
argument converts the bound on violations into a polynomial bound
on the number of different boundaries. None of the tests in this
section makes a recursive call to the gain algorithm.
\subsection{A local test for a family of paths}\label{sec:slit}

A proposed word is a simple dual path with distinct
end faces and a direction specifying old and future
ends on each crossed ordinary edge. On each intervening
face it specifies an old and a future rim interval
between the crossings, consistent at repeated sites.
Require that all specified site labels agree.
In a proposed family of words require also
that the paths be edge-disjoint, that no internal
face of one be used by another, and that no
crossing of the family be incident with an
exceptional rim specified at \eqref{eq:omega}.
The labels must agree across the family. Order
the words by their first directed letters in
some fixed total order. All these conditions
hold on the true data by the two-transition
property. Several words may end at one face, but
no end face or face incident with a named letter
may be used internally.

\subsubsection{The slit and the threshold}

The \emph{slit} of a family $\gamma$ marks
the crossed ordinary edges and intervening
charged faces of all its words. Each demand
is charged once. Separately named letters and
end faces are unmarked.
For a marked demand $e$, write $h_e$ for the set of its old
arguments and $l_e$ for the set of its future arguments. We call
these two sets the \emph{slots} of $e$. For a crossed ordinary
edge each slot consists of a single endpoint. On a selection step
$C\subseteq C'$ starting from the empty selection
use the following relative charges in units of
the demand weight,
\begin{equation}
 \begin{split}
 b_{\gamma,+,e}(C,C')&=[h_e\cap C'\ne\varnothing]-[l_e\subseteq C],\\
 b_{\gamma,-,e}(C,C')&=[l_e\cap C'\ne\varnothing]-[h_e\subseteq C].
 \end{split}                                                    \label{eq:slit}
\end{equation}
On all unmarked demands use the ordinary mixed price.
Either row of \eqref{eq:slit} may be used separately
for each marked demand, keeping that choice fixed
throughout a passage. Write $b$ for the sum with
refined weights, without the site code. States are stationary
steps. A \emph{slit gain} is a passage from the empty selection
with movements permitted in the original problem and avoiding the
pins specified below. We require each step price to be strictly
below $q$ and the relative price of the last state to be negative.

For $I\ne\varnothing$ in the original crossing we have
$q>0$. It has a nonzero ordinary coordinate. Indeed
an ordinary edge from the peak group $B$ to a later
site is paid at the peak and contributes zero at
$P$ in $g$, as $B\subseteq J$ in the full case
and $B\subseteq J$ or $B=\lastgroup$ in the held case.
For $B=\lastgroup$ such a later edge goes to $T$ and is
unchanged. If there is no such edge, $\kappa=f(A)$
by rim connectivity. Then $g(A)=f(A)$ differs
from $p=g(P)$ and an edge of the boundary of
$A-P$ witnesses a nonzero change.

Guess just the integer coordinate of $q$, its
first nonzero ordinary coordinate and the sign
there. There are polynomially many choices by
the numerical bounds on the weights and the
formulas \eqref{eq:pq}. Pin the two endpoints
of that edge in addition to $P_0$. Each tested
step has zero in this coordinate, since neither
endpoint is selected. Thus comparison is exact
with just these guesses. Also any bound by $q$
on a slit step avoiding the pins gives a strict
inequality. Only a bounded number of connected
sets are pinned.

\begin{lemma}[Safety]\label{lem:safe}
For a true family at its true threshold, no choice
of rows admits a slit gain.
\end{lemma}
\begin{proof}
Every such $b$ satisfies the projection inequalities
by the fixed-argument interpretation. Intersect
with the free domain $D$ of the rebase by
Lemma~\ref{lem:clip}. At the base $D$ the increment
for selections of $E$ dominates $b_E$. On unmarked
demands there is equality by complementation.
A marked demand has its future slot in $L_*\subseteq D$.
If that slot is negative the increment is nonnegative.
If it is positive the only possible decrement requires
all exterior arguments already selected, so $b_E$
saves at least as much. Thus by exterior pressure at
$q$ a gain would give one within $D$. We henceforth
use only such selections. A
marked demand seeing $O$ has nonempty $R$
arguments and misses $J$. Its old arguments
are in $P+O$ and its future arguments in $R$.

\topic{A price for additions}
Use a price $m$ equal to $f$ except on demands
seeing $U,O$, where
\[
  m_e(W)=
  \begin{cases}
     1+[e\cap U\not\subseteq W]-[e\cap O\subseteq W]
          &\text{if }e\text{ misses }J,\\
     1-[e\subseteq W] &\text{otherwise}.
  \end{cases}
\]
Use the lower end on steps there and write
$\widehat d$ for the step price. This is the
calculation in \eqref{eq:heldprice} with the
subtraction always included. It satisfies the
projections and dominates $f$ on steps and states.
Indeed a changed term is nonincreasing and can
vanish only when the whole demand is old.
On $[P,U]$ it agrees with \eqref{eq:gleft},
since $O$ stays future. In particular $m(P)=p$.

\topic{Intersect with $P$}
Apply Lemma~\ref{lem:clip} with the hypothetical
base $P$. For $a\subseteq a'\subseteq D-P$ we have
\begin{equation}
 \widehat d(P+a,P+a')-p
              \le b(P+a,P+a')-b(P,P).                         \label{eq:m-forward}
\end{equation}
On an unmarked demand the unchanged terms agree.
A changed term of $m$ never increases. Any ordinary
saving there requires the demand already wholly
old, in which case $m$ saves at least one unit too.

On a marked demand the left side in units of its
weight is exactly
\[
  -[l_e\subseteq a]
  -[e\cap O\ne\varnothing,\ e\cap O\subseteq a].
\]
Indeed if $O$ is missing, $h_e=e\cap P$ and
the ordinary term gives just the first saving.
If $O$ is present, $J$ is missing, $l_e=e\cap R$
is nonempty and the two credits come from $m$.
Either slit row can earn at most one of these
credits. Its positive term cannot decrease.
This proves \eqref{eq:m-forward}.

By Lemma~\ref{lem:peakcomparison} no gain from
$P$ in $m$ within the rebase can have relative
steps strictly below $q=\kappa-p$. Thus the intersection
would give a slit gain selecting only in $P\cap D$.

\topic{A price for deletions}
For $x\subseteq x'\subseteq P$ we have
\[
     d_\psi(P-x',P-x)-\psi(P)\le b(x,x').
\]
On unmarked demands use complementation and
\eqref{eq:join} with $\sites-(P+O)$, disjoint from $x'$.
On marked demands the left side is
$-[h_e\subseteq x]$ since $h_e$ is initially old
and $l_e$ stays future. Either row is at least this.
The same selections therefore give a deletion gain
at $P$ in $\psi$.

Finally intersect these selections with $P-X$,
where $X=X_U$. At that base the increment on
$X$ is deletion at $X+O$ in $f$. It dominates
deletion at $X$ by \eqref{eq:meet}, intersecting
with $X$ so that the subtracted union is $X+O$.
By \eqref{eq:anchors} and \eqref{eq:q} there is
no deletion gain at $X$ in $f$ with relative steps
below $q\le \kappa-f(X)$. Lemma~\ref{lem:clip} now
gives a deletion gain in $\psi$ within the range
of the first auxiliary reading. This contradicts
its terminality at $P$ under that relative cap.
\end{proof}

\subsection{Comparing families of paths}\label{sec:words}

We next show that enough competing families are
rejected to bound the number we need to keep.
Only the supplied sources \eqref{eq:active} are
used to search for slit gains. They are pooled
before any deletion.

\subsubsection{The algorithmic test}

For each family $\gamma$ and threshold guess test
it against every supplied source. The eligible
sites in a source are all its active sites, even
when some other arguments of a demand are absent.
Form an undirected graph on these sites as follows.
\begin{itemize}
\item Keep the ordinary edges unmarked by $\gamma$,
omitting also edges between $R$ and $S_*$.
\item On a rim named exceptional by the family
join all its active sites, even across $R,S_*$.
\item On any other charged rim meeting $S_*$,
join all its sites in $J+S_*$ if they lie in
a single rival slot. For this instruction an
unmarked demand has a single slot.
\end{itemize}
A join makes the indicated sites connected.
For each connected component try the restriction
of the source order in both directions.

On each marked demand touched by the component,
make the slot of the first argument moved in the
trial its \emph{negative slot}. This means taking
the row of \eqref{eq:slit} whose subtracted bracket
uses that slot. Break ties in a movement by site
index. Keep the row for the whole trial. Untouched
demands contribute zero. Thus we make one choice per
demand with no search over signs. In the forward
direction $R$ moves first, in reverse $S_*$ moves
first, when present.

Reject the family if any trial passes the movement,
pin, step and final saving tests of Section~\ref{sec:slit}.
Use every original demand, including omitted edges.
By Lemma~\ref{lem:safe} the true family passes even
in the presence of extraneous sources.

Compare passing families at a common threshold
guess, with the same exceptional data and separate
letters. Require the same number of words with the
same directed first and last letters
in each position. At a letter order the possible
followers by walking around the next face through
its old end. Call a later one \emph{farther}.
Order predecessors analogously at the preceding
face. Each order is strict on different choices,
using corner occurrences. Count two kinds of
\emph{violation} for $\pi$ against $\gamma$.
\begin{enumerate}
\item In a maximal common segment of a word in
each family there are different predecessors and
different followers within the two words, and
$\gamma$ is farther in both comparisons. The
words can have different indices, and the segment
can start at different positions.
\item At a face visited internally by both
families, the old interval of $\gamma$ strictly
extends that of $\pi$ at \emph{both} ends. This
is the case of an empty common segment. All four
crossings there are distinct.
\end{enumerate}
Each directed letter occurs at most once per
family and each internal face is used only once.
We count the violations over all words.
Figure~\ref{fig:violation} illustrates the first case.

\begin{theorem}[Bound on violations]\label{thm:words}
Let $\pi$ be the family of paths of a true crossing, and suppose
that its source has been included. At the correct threshold guess,
every family $\gamma$ passing the test gives at most $4\,750$
violations for $\pi$.
\end{theorem}

We prove the theorem here and in
Section~\ref{sec:count}. Test $\gamma$ with the
source of $\pi$. We first give a plane drawing.
Each violation will account for one run of a
component along a path. Too many such runs would
force a component giving a gain in one of the
two tests.

\begin{figure}[htbp]
\centering
\resizebox{.94\linewidth}{!}{%
\begin{tikzpicture}[x=1bp,y=1bp,line cap=round,line join=round]
\path[use as bounding box] (0,0) rectangle (440,155);
\path[draw=black!58,line width=0.9bp] (29,125) -- (29,38);
\path[draw=black!38,line width=1.3bp] (29,125) -- (99,125);
\path[draw=black!38,line width=1.3bp] (29,38) -- (99,38);
\path[draw=black!58,line width=0.9bp] (99,125) -- (99,38);
\path[draw=black!38,line width=1.3bp] (99,125) -- (170,125);
\path[draw=black!38,line width=1.3bp] (99,38) -- (170,38);
\path[draw=black!58,line width=0.9bp] (170,125) -- (170,38);
\path[draw=black!38,line width=1.3bp] (170,125) -- (270,125);
\path[draw=black!38,line width=1.3bp] (170,38) -- (270,38);
\path[draw=black!58,line width=0.9bp] (270,125) -- (270,38);
\path[draw=black!38,line width=1.3bp] (270,125) -- (341,125);
\path[draw=black!38,line width=1.3bp] (270,38) -- (341,38);
\path[draw=black!58,line width=0.9bp] (341,125) -- (341,38);
\path[draw=black!38,line width=1.3bp] (341,125) -- (411,125);
\path[draw=black!38,line width=1.3bp] (341,38) -- (411,38);
\path[draw=black!58,line width=0.9bp] (411,125) -- (411,38);
\node[anchor=base west,inner sep=0pt,text=black,font={\bfseries\fontsize{9bp}{11.25bp}\selectfont}] at (18,143) {old side};
\node[anchor=base west,inner sep=0pt,text=black!78,font={\bfseries\fontsize{9bp}{11.25bp}\selectfont}] at (18,14) {future side};
\path[draw=white,line width=0.7bp,fill=black] (29,125) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black] (99,125) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black] (170,125) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black] (270,125) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black] (341,125) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black] (411,125) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black!78] (29,38) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black!78] (99,38) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black!78] (170,38) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black!78] (270,38) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black!78] (341,38) circle[radius=3.8bp];
\path[draw=white,line width=0.7bp,fill=black!78] (411,38) circle[radius=3.8bp];
\path[draw=black,line width=2.5bp] (16,84) -- (423,84);
\path[draw=black,line width=2.5bp] (407,84) -- (421.8,84);
\path[fill=black] (426,84) -- (420,87.12) -- (420,80.88) -- cycle;
\path[draw=black!60,line width=1.3bp,dash pattern=on 4bp off 2.6bp] (82,16) -- (135,38);
\path[draw=black!60,line width=1.3bp,dash pattern=on 4bp off 2.6bp] (135,38) -- (170,84);
\path[draw=black!60,line width=1.3bp,dash pattern=on 4bp off 2.6bp] (170,84) -- (270,84);
\path[draw=black!60,line width=1.3bp,dash pattern=on 4bp off 2.6bp] (270,84) -- (305,38);
\path[draw=black!60,line width=1.3bp,dash pattern=on 4bp off 2.6bp] (305,38) -- (358,16);
\path[draw=black!60,line width=1.35bp,fill=black!14] (99,38) circle[radius=5.6bp];
\node[anchor=base,inner sep=0pt,text=black!60,font={\bfseries\fontsize{9bp}{11.25bp}\selectfont}] at (99,52) {flank};
\path[draw=black!60,line width=1.35bp,fill=black!14] (341,38) circle[radius=5.6bp];
\node[anchor=base,inner sep=0pt,text=black!60,font={\bfseries\fontsize{9bp}{11.25bp}\selectfont}] at (341,52) {flank};
\path[draw=black,line width=1.2bp,fill=white] (170,84) circle[radius=3.2bp];
\path[draw=black,line width=1.2bp,fill=white] (270,84) circle[radius=3.2bp];
\node[anchor=base,inner sep=0pt,text=black,font={\bfseries\fontsize{9.4bp}{11.75bp}\selectfont}] at (220,98) {common letters};
\path[draw=black,line width=2bp] (223,145) -- (244,145);
\node[anchor=base west,inner sep=0pt,text=black,font={\fontsize{9bp}{11.25bp}\selectfont}] at (250,142) {true contour};
\path[draw=black!60,line width=2bp,dash pattern=on 4bp off 2.6bp] (334,145) -- (355,145);
\node[anchor=base west,inner sep=0pt,text=black!60,font={\fontsize{9bp}{11.25bp}\selectfont}] at (362,142) {rival};
\node[anchor=base,inner sep=0pt,text=black,font={\bfseries\fontsize{8.8bp}{11.0bp}\selectfont}] at (220,50) {one run};
\path[draw=black,line width=2bp] (170,38) -- (270,38);
\path[draw=black,line width=0.9bp] (170,31) -- (170,25) -- (270,25) -- (270,31);
\end{tikzpicture}}
\caption{The solid path and its dashed rival have two common crossings.
At both ends the rival extends the old side. The two flanking sites
are on the future side of the solid path and on the old side of the
rival. The intervening sites give one run in the test graph.}\label{fig:violation}
\end{figure}

\subsubsection{Two parts of the active set on a rim}

Use the original drawing. Its rims have distinct
sites since the input is simple and triconnected.
On each regular rim divide its active sites as
in the following table, intersecting the entries
with the rim. Use the same convention on ordinary
edges. An empty part needs no action.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Rim or edge & Boundary part $A_X$ & Terminal part $A_Y$\\
\midrule
Misses $O$ & $R+J$ & $\varnothing$\\
Sees $O$, misses $U$ & $\varnothing$ & $J+S_*$\\
Sees $U,O$ & $R$ & $S_*$\\
\bottomrule
\end{tabular}
\end{center}

The last row has no $J$ by regularity. It is
precisely the changed case in the definition
of $g$. Here the $U,O$ intervals are contiguous by
the first partition of \eqref{eq:wordparts}.
When $A_X$ occurs it is one interval or the
whole rim by the second partition. Whenever
it is a proper nonempty interval there is a
boundary contact through this face in $\Omega$.
For $A_Y$ there need be no contiguity. For
example the sites of $S_*$ can be interspersed
with sites of the last group.

At a rival internal visit use its two slots
also on an uncharged face. A part is
\emph{uniform} if all its sites lie in one
rival slot, counting a face without an internal
visit as having just one slot.

\begin{lemma}[One slot per part]\label{lem:slot}
For either part on a regular rim, a component
of the test graph meets it in at most one
rival slot. Consecutive sites in the part
in the same slot are joined. On an actual
demand, all sites of a uniform part are in
one component.
\end{lemma}
\begin{proof}
Take the symmetric difference of the ordinary
edges crossed by the words of $\pi$ and $\gamma$.
It is even in the dual since the end traversals
agree. Thus it is an ordinary cut. Its two-colouring
is constant along the retained ordinary edges.
Indeed the only $\Omega$ edges between active
sites run between $R,S_*$.

On a regular rim $A_X$ is in an interval
without a true crossing in its interior. The
same is true of $A_Y$. In the second row there
is no true crossing anywhere. In the third use
the $O$ interval. Thus along either interval the
colouring changes precisely at rival crossings.
At an internal visit these are the changes of
rival slot. In the absence of an internal visit
any crossing there is a common end traversal,
so none can occur inside the interval. This also
proves the ordinary adjacency assertion, since
no $R,S_*$ edge is within one part.

Consequently the colouring also respects all
extra joins. On an exceptional rim there are
no word crossings. Any extra join on a regular rim
meeting $S_*$ is on one uniform $A_Y$.
Thus the colouring is constant on whole test
components, proving the slot assertion.
For the last assertion of the lemma, the only
possibility not already covered by ordinary
adjacency is a charged rim with noncontiguous
$A_Y$. It must meet $S_*$ since $J$ alone is
contiguous by the first partition. Use the
extra join there. On a marked ordinary edge
the same argument just uses its two ends.
\end{proof}

\subsubsection{Three kinds of networks}

We will draw a bipartite graph. On one side put
the components of the test graph, each realised
by a spanning tree. On the other side put paths
called \emph{tracks} for the true boundary, and
two types of connected networks called \emph{terminals}.
These use the following conventions.

Follow a contact through the regular faces,
stopping at every exceptional rim. Use the whole
pieces before setting letters aside. A track has
one point on each crossing edge and a chord on
each intervening face, including uncharged faces.
A single crossing gives a point track. Use a
separate open disk for each face interior.
When joining a rim interval to a chord, connect
its corners in order to distinct points of the
chord. This can be done without crossings in
the portion of the disk facing the interval.

\topic{Boundary tracks}
Use all the pieces of $\Omega$, with their
points at the edge midpoints. Connect each
midpoint to the end of its edge in $L_*$.
On each intervening rim connect \emph{all}
corners of the true future interval $L_*$
to the chord. Each such incidence joins a
boundary track to a component of the test graph.

\topic{Terminal types}
In both cases take the connected group $B_*$
as the terminal of type zero. Every component
of $F_*$ will be part of a terminal of type one.
In the held case just use those components
themselves.

In the full case use also tracks for the
$U,T$ contacts, of type one. Place their
points strictly on the $T$ side of the midpoint
of each edge. Join each point to the $T$ end
of its edge if active. For each ordinary component
of $F_*$ having an ordinary edge to $U$, attach
it to one such track along the $T$ portion of
such an edge. Each remaining component is a
separate terminal. There are at most
$\cc(F_*+U)$ remaining components.

If a boundary chord also occurs on such a
face it faces the $R$ interval within $U$.
The two chords can be drawn disjointly, even
when both use points of the same ordinary edge.
After drawing the chords the whole $T$ interval
is still accessible from the side facing $T$.

\topic{Incidences with terminals}
Keep each ordinary edge joining an $A_Y$
site to a site of $B_*$ or $F_*$. Thus from
an $A_Y$ site every ordinary exit from this
part along a regular rim gives a terminal
incidence. It gives type zero at $B_*$, type
one at $F_*$, and type one at $U$ in the last
row by the track on that edge.

On each regular charged face with uniform
nonempty $A_Y$ draw a star joining all its
$A_Y$ corners. Give the centre to their test
component. Join that centre also to a corner
of $B_*$ and to a corner of $F_*$ when
present, and to the type-one track if present.
These connections fit in one disk. In the
second row of the table use the face itself.
In the last row use the disk facing $T$. That
row with $A_Y$ nonempty occurs only in the full
case. When the part is nonuniform draw no star
and retain the ordinary incidences alone.

Figure~\ref{fig:slots} shows how incidences with the two
terminal types can be drawn in the same face.

\begin{figure}[htbp]
\centering
\resizebox{.84\linewidth}{!}{%
\begin{tikzpicture}[x=1.18cm,y=.95cm,font=\small]
\fill[black!4] (0,0) rectangle (8,1.56);
\fill[black!14] (0,2.1) rectangle (8,4.35);
\draw[black!58,thick] (0,0) rectangle (8,4.35);
\foreach \x in {0,2,4,6,8}{
  \draw[black,thick] (\x,0)--(\x,1.56);
  \fill[black] (\x,0) circle (.078);
  \fill[black] (\x,1.56) circle (.057);}
\draw[black,thick] (0,0)--(.44,1.56) (8,0)--(7.56,1.56);
\draw[black,very thick] (-.45,1.56)--(8.67,1.56);
\draw[black!60,very thick] (-.45,2.1)--(8.67,2.1);
\draw[black!60,thick] (0,4.35)--(0,2.1) (8,4.35)--(8,2.1);
\draw[black!60,thick] (4,3.05)--(4,2.1) (4,3.05)--(2,4.35)
                                (4,3.05)--(6,4.35);
\foreach \x in {0,4,8}{
  \draw[black,thick] (\x,4.35)--(4,3.05);
  \fill[black] (\x,4.35) circle (.078);
  \fill[black!60] (\x,2.1) circle (.057);
  \node[above,black] at (\x,4.44) {$S_*$};}
\fill[black] (4,3.05) circle (.078);
\foreach \x/\lab in {2/B_*,6/F_*}{
  \fill[black!60] (\x,4.35) circle (.078);
  \node[above,black!60] at (\x,4.44) {$\lab$};}
\node[below,black] at (4,-.14) {$U$ interval in $R$};
\node[right,black] at (8.75,1.43) {boundary track};
\node[right,black!60] at (8.75,2.23) {type one};
\end{tikzpicture}}
\caption{A full $U,T$ face. The three $S_*$ corners are in one
slot of the rival. The star joining them in the test graph is
incident with both terminal types. The boundary track below has
its own ordered list of incidences.}\label{fig:slots}
\end{figure}

\topic{The drawing}
Use a single star for each exceptional rim,
which no track enters. These and the regular
stars realise all extra joins. Thus the networks
are disjoint and can be drawn simultaneously
with the indicated incidences. In particular
the test graph uses no ordinary edge carrying
a track point, and the portions of an ordinary
edge used for attachments are disjoint when
two tracks occur. We make no drawing assumption
on the rival.

\subsubsection{Counting runs}

Each boundary track carries a list of components
in the order of its incidences. Use the cyclic
list, closing at the ends for an open track.
A \emph{run} is a maximal cyclic interval of one
component, counting a constant list as one run.
This is the cyclic order at the contracted track,
up to reversal. Indeed the attachments are all
on the same side, the future side. For a closed
track first open it at a point between incidences.

Write $w$ for the number of boundary tracks
and $y$ for the number of terminals. Keep only
components $D_2$ with at least one boundary
incidence. Write $r(D_2)$ for their numbers
of runs over all boundary tracks, and $y(D_2)$
for the numbers of different terminal types
they contact. Thus $y(D_2)$ is zero, one or two.
We have
\begin{equation}
              \sum_{D_2}\big(r(D_2)+y(D_2)-2\big)
                           \le 2(w+y).                         \label{eq:runs}
\end{equation}
Indeed contract the networks, using spanning trees
inside the terminals. Keep one edge per run and
one edge per contacted type at each component.
The resulting bipartite plane multigraph has
no digon with two distinct edges. Parallel edges
at a boundary track cannot be consecutive there.
Euler's formula gives at most twice as many edges
as vertices, also allowing isolates and components
with just one edge.

\begin{lemma}[Violations give runs]\label{lem:run}
Every violation gives a different run. At each
edge or face incidence in such a run the component's
sites in $L_*$ on that edge or face are exactly the
whole rival future slot.
\end{lemma}
\begin{proof}
At either end of a nonempty common segment the
rival old interval strictly contains the true old
interval, by the order of the two choices at
the shared crossing. Starting from that crossing,
the true future interval on this face begins
with the whole rival future interval, followed
by one or more rival old corners. Call the first
such old corner the flank. Between the two flanks,
the remaining incidences are at common crossings
or intervening faces with identical intervals.
For an empty segment the one true future interval
has rival labels old, future, old in three nonempty
stretches. Take the two corners immediately
flanking its middle stretch.

In either case all the incidences strictly between
the flanks belong to one component. The relevant
rim stretches are connected by unmarked ordinary
edges and consecutive stretches share the future
end of a common crossing. The list includes
uncharged faces, so even an empty segment gives
a nonempty stretch. Neither flank is in this
component by Lemma~\ref{lem:slot}. Thus we have
one whole cyclic run, and the slot assertion follows
from the same lemma. At a full $U,T$ face it
concerns $R$, and all $T$ arguments there are
rival old.

Different violations cannot use the same stretch.
Each letter occurs at most once in each family.
A face of departure from a common segment has
exactly one common crossing and fixes the alignment.
A second common crossing there would continue
the segment. With four distinct crossings only
the empty comparison is possible, and each
family uses the internal face only once.
\end{proof}

\subsection{From the comparison to a polynomial list}\label{sec:count}

We complete the proof of Theorem~\ref{thm:words}.
All estimates are at steps and also at stationary
end states. Relative prices subtract the state
at which the indicated movement starts.

Fix a rival at the true data as in the preceding
subsection. For a component $D_2$ with a boundary
incidence let $v(D_2)$ count its runs given by
violations. Thus $v(D_2)\le r(D_2)$. Call the
component exceptional if it meets an exceptional
rim or one of the two extra pins. It automatically
misses $P_0$ since its sites are active.

\begin{lemma}\label{lem:testgain}
For a passing rival, every nonexceptional component
under consideration contacts at least one terminal
type. If it contacts just one, then
$v(D_2)<r(D_2)$, with at most three exceptions
over the whole drawing.
\end{lemma}
\begin{proof}
Suppose $D_2$ is nonexceptional. We compare
the tested order with two projections.
\begin{itemize}
\item If $y(D_2)=0$, use the reverse test.
Delete $D_2$ from $P+D_2$, using
\eqref{eq:projhi} backwards.
\item If $y(D_2)=1$ and $v(D_2)=r(D_2)$,
use the forward test. Add $D_2$ at $H_*-D_2$
using \eqref{eq:projlo}.
\end{itemize}
In either case we show that the relative slit
price is at most the corresponding relative price
in $g$. Write
$C\subseteq C'\subseteq D_2$ for the selection
step. Set
\[
 a(W)=[W\cap C'\ne\varnothing],\qquad
 \chi(W)=[W\ne\varnothing]\,[W\subseteq C].
\]
Work in units of one demand $e$ and write
$D=e\cap D_2$. Demands with $D=\varnothing$
give zero. On a marked demand either row of
\eqref{eq:slit} costs at most $a(D)$. It is
nonpositive when $D$ lies within the negative
slot, and is $-\chi(D)$ when $D$ equals that slot.

In these comparisons we use one more consequence
of the drawing. Suppose $A_Y$ is met by the
component. In the uniform case the component
contains it all and contacts every terminal type
present there, including type one in the changed
case. For an ordinary edge use its direct contact.
For a charged rim use the star. In the nonuniform
case the demand is marked and the component
contains only a proper part of $A_Y$. If no
ordinary exit from this part along the rim leads
from the component to a terminal, then
\begin{equation}
                      D\cap A_Y\text{ is a whole rival slot}.
                                                               \label{eq:internal}
\end{equation}
Indeed starting from any of its sites, within
that slot one cannot leave $A_Y$ since this would
give just such a terminal incidence. The unmarked
edges along it therefore stay in the component,
and Lemma~\ref{lem:slot} excludes the other slot.

\topic{Unchanged demands}
In movement coordinates the fixed old and future
sets on the two passages are as follows.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Test & Fixed old & Fixed future\\
\midrule
Reverse & $\sites-(P+D_2)$ & $P$\\
Forward & $H_*-D_2$ & $\sites-H_*$\\
\bottomrule
\end{tabular}
\end{center}
For unchanged demands the following conditions
therefore suffice for the slit price to be at most
the indicated relative price in $g$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Fixed sites in $e$ & Relative price & Sufficient condition\\
\midrule
Neither & ordinary mixed price & unmarked\\
Only future & $a(D)$ & none\\
Only old & $-\chi(D)$ & $D$ is the whole negative slot\\
Both & zero & $D$ lies in the negative slot\\
\bottomrule
\end{tabular}
\end{center}
Apply the table as follows.
\begin{itemize}
\item On a wholly active demand $D=e$ forces
the demand to be unmarked. Otherwise it is
marked and $D$ is a whole slot, since the
two slots are contiguous and joined internally.
Here all sites are in just one part.
\item With inactive arguments all fixed future,
use the activation bound if all active arguments
are in $D$. Otherwise the demand is marked and
$D$ lies in one slot by Lemma~\ref{lem:slot}.
Our first moved argument makes it negative.
\item For the remaining forward case the demand
meets $P$. It has a boundary incidence and all
active sites on it are in $L_*$. Every run
of the component comes from a violation, so
Lemma~\ref{lem:run} gives $D$ as the whole
rival future slot.
\item For the remaining reverse case the inactive
arguments are terminal sites. Since the component
contacts no terminal, $A_Y$ must be nonuniform.
Use \eqref{eq:internal}.
\end{itemize}

\topic{Changed demands}
Now $e$ sees $U,O$ and misses $J$. Write
$D_R=D\cap R$, $D_T=D\cap S_*$. The latter
is empty in the held case. By \eqref{eq:fullprice}
and \eqref{eq:heldprice} the relative step prices
in $g$ are
\begin{equation}
 \begin{array}{ll}
 \text{Reverse}&[D_R=e\cap R]\,a(D_R)-\chi(D_T),\\
 \text{Forward}&[D_T=e\cap S_*]\,a(D_T)-\chi(D_R).
 \end{array}                                                    \label{eq:twoslot}
\end{equation}
For instance the missing-$U$ bracket in reverse
can start charging only if every $R$ argument
was initially present. The held subtraction on
$O$ is constant throughout both projections.

In either line, if the set in the subtracted
term is empty, the activation bound suffices
when the other set is the whole active part
on its side. A proper selection lies in one
slot on a marked demand by Lemma~\ref{lem:slot},
so the slit price is nonpositive.

If the set in the subtracted term is nonempty,
it is a whole slot. In reverse this is
\eqref{eq:internal}, since a uniform $A_Y$
would give a type-one contact. In the forward test it
is Lemma~\ref{lem:run} at the boundary incidence.
The other active part therefore lies in the
opposite slot and, if met, is selected in full.
In reverse $S_*$ moves first, in the forward test $R$
moves first. Thus the whole slot for the
subtraction is negative and the slit price
agrees with \eqref{eq:twoslot}.

\topic{Strict savings}
The reverse passage ends at $P$ and saves strictly
by Lemma~\ref{lem:shiftmin}. For the forward passage
let $b_{\rm end}$ be the final slit price. We claim
\begin{equation}
 -b_{\rm end}\ge
 \begin{cases}
  g(Z_*-D_2)-g(Z_*) & \text{if type zero is missing},\\
  f(B_*+D_2)-f(B_*) & \text{if type one is missing}.
 \end{cases}                                                    \label{eq:lowsign}
\end{equation}
By the step comparisons the negative slit price
already dominates $g(H_*-D_2)-g(H_*)$ term by term.

First consider a demand where the component
does not meet a nonuniform $A_Y$. If type zero
is missing, no variable term involves both the
component and $B_*$. Indeed such a term would
give a contact to $B_*$ from a uniform $A_Y$.
On a changed demand the missing-$U$ term is
separate. Thus the increase at $H_*$ equals
that at $Z_*$. If type one is missing, any
unchanged demand meeting the component misses
$F_*$. Its increase at $H_*$ equals the group
increase by complementation. On a changed demand
meeting the component we have $D_T=\varnothing$,
so the increase is one, sufficient in all cases.

It remains that the component meets a nonuniform
$A_Y$. On a changed demand $D_R$ must now be
empty by Lemma~\ref{lem:run}. Thus in either case
$D$ lies in just the negative slot. The final
slit charge is nonpositive. Consider when the
right side of \eqref{eq:lowsign} can be positive.
\begin{itemize}
\item If type zero is missing, a changed demand
cannot give an increase at $Z_*$ since only
$T$ sites are deleted. On an unchanged demand
a positive increase requires absence of $F_*$.
Thus all ordinary exits from $A_Y$ would have
type zero.
\item If type one is missing, a positive increase
at the group requires absence of $B_*$. Thus
all ordinary exits from $A_Y$ would have type
one, including those to $U$ on a changed demand.
\end{itemize}
In each instance \eqref{eq:internal} now gives
a whole slot and the final charge is minus one.
This proves \eqref{eq:lowsign}.

The first line of \eqref{eq:lowsign} is strictly
positive by Lemma~\ref{lem:shiftmin}. The second
is positive with at most three exceptions by
Lemmas~\ref{lem:global} and~\ref{lem:group-pack},
since these components are pairwise disjoint
and avoid $B_*$.

In both directions the trial movements are
permitted by heredity. Our comparisons on
stationary pairs give a strict saving, and those
on steps give prices at most $q$. Pin avoidance
makes the bound strict by Section~\ref{sec:slit}.
Thus the indicated trials reject, proving the lemma.
\end{proof}

\subsubsection{An explicit violation bound}

Let $s$ count the exceptional components.
Every test component under consideration
apart from those $s$ contributes at most
$r(D_2)+y(D_2)-2$ violations, with at most
three single-unit exceptions by
Lemma~\ref{lem:testgain}. For an exceptional
component two extra units always suffice.
Summing and applying \eqref{eq:runs} gives
\begin{equation}
                 \sum v(D_2)\le 2(w+y)+2s+3.                   \label{eq:losses}
\end{equation}
In particular the bound is absolute, as we now
verify. Write $r_i$ for the total component count
of partition $i$ of Section~\ref{sec:shifted}.
By Theorem~\ref{thm:uniform} and Lemma~\ref{lem:rough},
\[
 r_1\le 194+6+189+1=390,\qquad
 r_2\le194+6=200 .
\]
In the first partition one outside shore is an
initial-direction future. The second uses the
two shores of one auxiliary gap. In the full
case we also have $f_*=\cc(F_*+U)\le6$ since
this is the future at the last gap used in the
opposite auxiliary reading.

At an exceptional rim let $d_i$ count transitions
of partition $i$ and $x_i=\max(0,d_i-2)$.
With $c_i$ interface components, Lemma~\ref{lem:dual}
gives $\sum x_i=2(r_i-1-c_i)$ over the rims.
Write $a,b$ for the numbers of incident boundary
and terminal track points there, with $b=0$ in
the held case. We have
\[
          a\le x_1+2x_2,\qquad
          a+b+2\le4(x_1+x_2),\qquad a+2\le3(x_1+x_2).
\]
For total excess at least two use $a\le d_2\le2+x_2$
and $b\le d_1\le 2+x_1$. For total one, $x_2$ is
even, so $d_1=3$. The rim has one interval each
of $U,J,O$, and the $J,O$ transition is omitted
from $\Omega$. Thus $a\le1$ and $b\le1$.

Each open track contributes two ends and each
untouched cycle is a whole interface component.
Each exceptional rim meets at most one test
component because of the join there. Including
the two extra pins we get
\[
 2w\le\sum a+2c_2,\qquad s\le 2+\sum 1,
\]
summing just over exceptional rims. Thus
$w\le r_1+2r_2\le790$. In the full case
$2y\le\sum b+2c_1+2f_*+2$. In the held case
$y=1+\cc(T)\le195$. Hence \eqref{eq:losses}
gives
\[
 \sum v(D_2)\le
 \begin{cases}
  8(r_1+r_2)+2f_*+9 & \text{in the full case},\\
  6(r_1+r_2)+390+7 & \text{in the held case}.
 \end{cases}
\]
Both bounds are below $4\,750$.
This proves Theorem~\ref{thm:words}.
\hfill\(\square\)

In both cases we have at most $790$
pieces in $\Omega$. Naming letters incident
with exceptional rims and one on each untouched
cycle leaves at most this many words. The number
of named letters is also bounded, by twice the
number of pieces.

\subsubsection{Converting the comparison to a list}

Discard a family if any passing rival gives it
more than $c_0=4\,750$ violations. Compare all
passing rivals before making these deletions.
Every true family with its source survives at
its threshold.

Concatenate the words of a surviving family
in their prescribed order. In each class these
strings have common first and last letters, and
none repeats a letter. Their breaks can be read
from the prescribed end letters. If there are
no words there is just the empty string. Extend
the local predecessor and follower orders to
total orders if needed for artificial joins.

Count maximal common segments of a pair of
strings that have distinct predecessors and
distinct followers, with the same string taking
the farther choice on both sides. A segment
contained within one word has both disagreements
in that word and in a single word of the other
family, since the joins use prescribed letters.
Every other such segment contains a join.
At most one can contain any particular join by
uniqueness of the letters. Include also all
empty-segment violations in both directions.
Thus the pairwise count is at most
\[
                        j=2c_0+790=10\,290 .
\]

\begin{lemma}[Counting strings]\label{lem:stringcount}
In a fixed class, a family of distinct strings
over the $a$ directed letters, with the pairwise
bound $j$ above, has size at most $a^{j+1}$
for $a\ge1$.
\end{lemma}
\begin{proof}
Prove the assertion also for any collection
of nonempty prefixes with common last letter,
retaining the face turns and prescribed joins
within each prefix. All the first letters agree.
No prefix can properly contain another as an
initial or final segment, since its last or its
first letter would repeat. Write $c(A,B)$
for the count in two prefixes, using only
witnesses wholly inside them. A nonempty
comparison requires both predecessors and
followers, and an empty one requires both turns.
Every such comparison persists on any extensions.

Form the tree of prefixes of this collection.
The number of leaves is one plus the sum of
$d-1$ over nodes with $d\ge1$ children. The
root contributes zero. At each branching node
order the children by the follower order of
its last letter and record each child letter
except the last. There are at most $a-1$ possible
records since the first letter cannot recur. A branch is always a turn inside a
word, since the joins use prescribed letters.

Fix a record $q$. Use the distinct prefixes
through those children, including $q$ at their
ends. Take any two, say $Aq,Bq$. Starting
from their \emph{parents} $A,B$, we can
complete to members of the current collection
by replacing one last $q$ by a later child.
This gives an additional counted comparison.
\begin{itemize}
\item If the letters immediately before $q$
are the same, take the longest common suffix
of the parents. Its predecessors are distinct
since one parent cannot be a proper suffix of
the other. Use the later child on the side
with the farther predecessor and keep $q$ on
the other. The suffix becomes a counted segment.
\item Otherwise these two letters enter the same
face, the start face of $q$. The two old intervals
ending at $q$ are strictly nested because they
both start from the old corner at $q$ when
traced backwards. On the side with the larger
interval take the later child. It extends that
interval beyond $q$. On the other side keep
$q$. We now have a strict extension at both ends,
an empty-segment violation.
\end{itemize}
No previous comparison was lost. In fact
$c(Aq,Bq)=c(A,B)$ since no count in these
prefixes can use their last letter. The turns into $q$ share a
crossing, and each prefix visits that internal
face just once. Also if a counted nonempty
segment used $q$ as one of its followers,
the preceding letter would occur in the other
prefix. There it must enter this same internal
face, so it too would be followed by $q$,
a contradiction. These arguments use the
common end data of the class, so an internal
face cannot serve as an end face in another
string.

Consequently for $j=0$ at most one node
contributes each record. For $j>0$ the prefixes
through a fixed $q$ have pairwise bound $j-1$.
Induction bounds the number of leaves by
$1+(a-1)a^j\le a^{j+1}$, as required.
\end{proof}

Given a proposed $R,J$ and the labels at $J$,
form \eqref{eq:omega} from the ordinary cut of
$L_*$. Enumerate the exceptional rims, breaks
and individual letters. At the exceptional rims
guess the transitions of \eqref{eq:wordparts},
hence also the $P,R$ labels in $U$. This includes
all demands meeting $U,J,O$. In the held case
their separate $\lastgroup,T$ labels are used only later.
Outside the breaks the continuations are determined
by degree two in the contact. On intervening faces
the ordinary crossings give the two intervals.
Reject guesses failing the stated format or bounds.

Use the comparisons on these assembled families,
retaining just the families that survive together
with their class data. There are polynomially many
threshold guesses, endpoint choices, individual
letters and exceptional data. The alphabet consists
of directed ordinary edges. By Lemma~\ref{lem:stringcount}
we obtain a polynomial bound on the number of
distinct surviving descriptions of $\Omega$,
\emph{independent of the size of the pool}.
The work is polynomial in the size of the pool
and the numerical input. Both the number of named positions
and the exponent in the string bound grow linearly
with the component bounds.

\section{Selecting the orders and computing the table}\label{sec:choose}

A polynomial bound on the number of boundaries does not yet bound
the number of entries. For a fixed boundary we have to compare
orders obtained from different pairs of entries, and even orders
in which the first and last groups of the original crossing occur
at different positions. We compare the \emph{whole extended orders}.
In this way the choice between two orders is independent of where
the original crossing starts.

The price $g$ of Section~\ref{sec:shifted} was chosen so that the
desired order is optimal. The algorithm cannot in general evaluate
$g$. We give a price computed from the available data and show in
Lemma~\ref{lem:select} that a minimum for this price gives the
desired order whenever the correct data have been tried.
\subsection{Local prices for comparing orders}\label{sec:prices}

We work in the orientation of~\eqref{eq:pq}. An \emph{offer} is
a trial extended order with the data used to price it. We partition
the offers into classes. The data common to a class must have only
polynomially many possibilities. In particular they cannot specify
the set of sites on the old side of every hidden contact.

\subsubsection{Data shared by a class}

Give $\Omega$ with its two slots $h_e,l_e$ on
every corresponding demand, including those at the
breaks. These are all the demands seeing $P+O,L_*$
and missing at least one of $J,O$. At a regular
rim the slots are intervals specified by two
directed edges. At the breaks the guesses of
Section~\ref{sec:count} suffice. Give separately
the $P,R,J,O$ labels on demands seeing $U,J,O$.
In the held case further specify which $O$ sites
there are in $\lastgroup$ and which in $T$, using the
incident labels at $J$.

In the held case supply the listed $\lastgroup,T$ contact with its
incident labels, a seed $v$ in $\lastgroup$ and an
original marked upper mask containing $\lastgroup$. Try
every seed. For the proof choose the site with
\emph{highest index in $\lastgroup$}.
Give the full labels on all demands seeing
$U,\lastgroup$ and a third part of $(U,J,\lastgroup,T)$.
Call these the \emph{supplied} $U,\lastgroup$ demands.
These occur only at exceptional rims of this
finer partition, which need not have been breaks
of $\Omega$. Use Lemma~\ref{lem:dual} to guess
the rim transitions, including those of the
second partition in \eqref{eq:wordparts} to
distinguish $P,R$ within $U$. The $\lastgroup$ arguments
of those demands
and of all demands seeing $\lastgroup,T$ are covered
by a bounded number of specified connected pieces
in $\lastgroup$. On a regular $\lastgroup,T$ arc take the joined
rim intervals on the $\lastgroup$ side. Additional
bounded sets of runs deal with exceptional faces.

Call \emph{every} pure $U,\lastgroup$ contact hidden,
including one meeting $R$. We give neither its
identity nor its individual labels. Its price
will be handled in two parts. Where $R$ occurs,
a completion credit can already be read from
$\Omega$. A separate saving at the final state
will be accounted for collectively.

\subsubsection{Computing the last movement from visible contacts}

Work in the held case. On each hidden demand $e$
let $\alpha_e$ be the indicator of its $U$ arguments,
taking all other $\alpha_e$ zero. Write
$\rho=\Phi(\alpha)$. Let $Z$ be the
union of the supplied connected pieces in $\lastgroup$ and
the seed. This union is known. Protect
\[
               P_{\rm fix}=P_0\cup Z\cup(\sites-U_{\mathcal L}),
\]
where ${\mathcal L}$ is the chosen marked name for $\lastgroup$.
This is a bounded union of specified connected
sets. Require $Z\subseteq A_0\cap U_{\mathcal L}$.

For each offer separately form labels $b$.
On a demand seeing $\lastgroup$ and at least one of $J,T$
use the indicator of its $\lastgroup$ arguments, and use
zero on the other demands. These labels are
available. We have the incident labels at $J$
from the proposal and those at the $\lastgroup,T$ contact
from the common data. Check agreement on overlaps.

Minimise \eqref{eq:signed} on the input
$\xi=b-\one_Z$, getting a potential $z$. Require
the following format.
\begin{itemize}
\item The input satisfies the three conditions of
Lemma~\ref{lem:short} for the protected sets, with
incidence differences at most two in absolute
value and at most $6(r-1)$ nonzero entries each
in the signed boundary and discrepancies. Here
$r$ can be any stated upper bound on the number
of ordinary components in $(U,J,\lastgroup,T)$.
\item The vector $\one_Z-z$ is the indicator of a
set $C\subseteq A_0\cap U_{\mathcal L}$.
\end{itemize}
Use $C$ as the final, \emph{distinguished} movement.
Keep the normalised incidence vector
\begin{equation}
                 a=b-\one_{C}\pmod{\text{demand constants}},
                                                               \label{eq:visible}
\end{equation}
subtracting the minimum on each demand. Require
all entries to be bits. For any incidence labels
$u$ put
\[
        L(u)=\sum_{e=xy\ {\rm ordinary}}|u_e(x)-u_e(y)|.
\]
Include just $a$ and the integer $L(b)$ in the
class, keeping $b,z,C$ private. The count $L(b)$
is at most the ordinary edge count.

\begin{lemma}[Displacement]\label{lem:displace}
The possible $a$ have a polynomial bound independent
of the number of offers. On true data the format
checks pass and there is $D'\subseteq \lastgroup-Z$ with
\[
            C=\lastgroup-D',\qquad a=\alpha+\one_{D'}
                    \pmod{\text{demand constants}} .
\]
\end{lemma}
\begin{proof}
The vector $a$ consists of the normalised minimising
labels on $\xi$, so Lemma~\ref{lem:short} and the
format checks give the bound even on false offers.

For true data the crucial identity is
\[
                    b=\alpha+\one_{\lastgroup}
                         \pmod{\text{demand constants}} .
\]
On a hidden demand the right side is constant
one. Otherwise it records membership in $\lastgroup$,
up to a constant on demands lying wholly there.
Thus $\xi$ differs from $\alpha$ by the site
shift $\one_{\lastgroup-Z}$, zero on $P_{\rm fix}$.
The true $\alpha$ satisfies the tree, boundary
and discrepancy conditions for exactly the
reason in Section~\ref{sec:short}. Its ordinary
differences cross between $U$ and $\lastgroup$, so vanish
within each protected tree, including the ones
inside $\lastgroup$. A site shift zero on the protected
sites preserves all three conditions.

By Lemma~\ref{lem:confine} the minimising
potential on $\alpha$ is $\one_{D'}$ for some
$D'\subseteq \lastgroup-Z$. On $\xi$ it is therefore
$z=\one_{D'}-\one_{\lastgroup-Z}$. The claimed formula
for $C$ and the bit condition on $a$ follow.
\end{proof}

This part takes at most \emph{two} ordinary
minimum cuts per offer. Indeed on a true trial the
potential has values in $\{-1,0\}$, so a translate
lies in the very first unit box of
Section~\ref{sec:short}. A second box cut at its
minimum certifies global optimality. Discard a
trial if that cut gives a strict improvement.
Always normalise the potential back to zero on
the protected sites.

On a supplied
$U,\lastgroup$ demand or a demand seeing $\lastgroup,T$
there is no displacement because the $\lastgroup$ arguments
were protected. On a hidden demand the bits before
normalisation are one on its $U$ and $D'$ arguments,
zero on $\lastgroup-D'$. On all nonhidden demands the
bits before normalisation are the indicator of
$D'$.

\subsubsection{Permission from the visible length}

Consider any offer in the true class, with labels
$\widetilde b$ and distinguished movement
$\widetilde C$. By \eqref{eq:visible} and
Lemma~\ref{lem:displace},
\[
    \one_{D'}+\one_{\widetilde C}
        =\widetilde b-\alpha\pmod{\text{demand constants}}.
\]
Clipping the sum of the two indicators to bits
does not increase any ordinary difference in
absolute value. Thus
\begin{equation}
 \begin{split}
        2\ell(D'\cup\widetilde C)
             &\le L(\widetilde b)+L(\alpha)\\
             &=L(b)+L(\alpha)=2\ell(\lastgroup).
 \end{split}                                                    \label{eq:localcover}
\end{equation}
The last equality splits the ordinary exits of
$\lastgroup$ into visible and hidden ones. Both $D'$ and
$\widetilde C$ are in $A_0\cap U_{\mathcal L}$ for the
same marked name. The whole union is therefore
permitted by \eqref{eq:marked}, as is every
subset. Overlap creates no problem.

\subsubsection{The trial orders and their prices}

Use local selections $s$ starting at $\varnothing$,
with disjoint nonempty movements in $A_0$. The order
in a full proposal extends through $Z_*$, including
$B_*$. In a held proposal use the order on $R+J$
followed by the distinguished movement $C$ computed
above. Require original permission for every
nondistinguished movement.

The following price makes sense on the entire
selection lattice. Call a demand special if it
belongs to $\Omega$, sees $U,J,O$, or is a supplied
$U,\lastgroup$ demand. On such demands use two slots as
given in the table, taking the first applicable row.
\begin{center}\small
\begin{tabular}{@{}llcc@{}}
\toprule
Case & Demand & $H_e$ & $K_e$\\
\midrule
Full & On $\Omega$ & $h_e$ & $l_e$\\
Held & On $\Omega$ & $\varnothing$ & $l_e$\\
Held & Sees $U,J,O$ and misses $T$ & $\varnothing$ & $e-P$\\
Either & Other special demand & $\varnothing$ & $\varnothing$\\
\bottomrule
\end{tabular}
\end{center}
For a step $s\to s'$ the charge in units of
the demand weight is
\begin{equation}
  [H_e\cap s'\ne\varnothing]
       -[K_e\ne\varnothing,\ K_e\subseteq s].                 \label{eq:local}
\end{equation}
For instance, in the third row $O$ is met through
$\lastgroup$ and we get a credit once all the $R,J,\lastgroup$
arguments on that demand are old.

Use the ordinary mixed charge on every other demand.
In the held case replace each argument $x$ on
such a demand with $a_e(x)=1$ by the seed $v$.
Let $d_{\phi^\circ}$ be the sum of all the charges
with their refined weights. The local step price is
\begin{equation}
 d_\phi(s,s')=d_{\phi^\circ}(s,s')-
 \begin{cases}
     0 &\text{in the full case},\\
     [v\in s]\Phi(a) &\text{in the held case}.
 \end{cases}                                                    \label{eq:credit}
\end{equation}
Both prices satisfy the projection inequalities
of Section~\ref{sec:sweep}. They use ordinary
mixed charges, possibly with repeated arguments,
and positive intersection or negative containment
tests. The coefficient $\Phi(a)$ is nonnegative.
As usual a state is a stationary step.

\topic{Further tests in the held case}
The seed is in the distinguished movement by
protection. Thus on an actual order the last
subtraction in \eqref{eq:credit} affects only the
final state. On each nonspecial demand forbid the
selection of all original arguments with $a_e(x)=1$.
This leaves the seed to represent these incidences
at the designated time. On every special demand
prescribe two traces, the arguments selected
before the distinguished movement and those
selected by it. Require exact agreement.
\begin{itemize}
\item On a demand seeing $U,J,O$ or a supplied
$U,\lastgroup$ demand prescribe the $R,J$ arguments first,
the $\lastgroup$ arguments last. Use the supplied labels
and, when $J$ is absent, use $l_e$ for the
$R$ arguments if present. All these $\lastgroup$ sites
are protected.
\item On every remaining $\Omega$ demand prescribe
$l_e$ first. Prescribe the zeros of $a_e$ in
$h_e$ last when $a_e\ne0$, and nothing last when
$a_e=0$.
\end{itemize}

On the true offer the two traces are exactly
$e\cap(R+J)$ and $e\cap C$. Indeed a remaining
$\Omega$ demand with $a_e\ne0$ must meet $\lastgroup$,
miss $T$ by protection and miss $J$ by definition
of $\Omega$. Thus it is hidden and sees $R$.
All its $R$ arguments are ones and the zeros
in $h_e$ are precisely its $\lastgroup-D'$ arguments.
If a hidden demand on $\Omega$ normalises to
zero, all its $\lastgroup$ arguments are displaced. On
a nonspecial demand any ones of $a_e$ belong
to $P$ or $D'$, neither of which moves in the
true local order.

\subsubsection{Order and saving comparisons}

Require $\phi(s)<0$ at the final selection $s$.
On every local step, including the
distinguished one, append the site code of
\eqref{eq:prices} to its refined step price,
using the sets actually selected. Even on
the last step there is no correction to the code
for displacement.

Use the sign, the held or full choice, the
bit indicating reversal of a full crossing, the
screened boundary and incidence data, and the
common held data including $a,L(b)$ when applicable
as class parameters.
All except the proposed orders have fixed
polynomial lists. In particular neither the
set $R$ nor an internal subdivision of an
order is a class parameter. For each class
keep all offers minimising the entire decreasingly
sorted list of keys. They have one common local
order but can use different breaks.
Check the format on all trials and discard
invalid offers. The comparisons below concern
the class with the correct guesses, even in
the presence of arbitrary other offers.

\subsection{Retaining a complete order}\label{sec:retain}

Fix a true class of Section~\ref{sec:prices}. We
will map any competitive local offer to a gain in
the price $g$ of Section~\ref{sec:shifted}. On
the true offer all relative step prices will be
exact. On any rival they can only drop. At equal
refined prices, the choice of seed will preserve
the comparison of site codes.

\subsubsection{Comparing prices after restoring the true sites}

In the full case take $D'=\varnothing$ and otherwise
use the true displacement. Write $M=P+D'$.
For selections $s$ disjoint from $M$ put
\[
  W(s)=P+s+
       \begin{cases}
           D'&\text{in the held case with }v\in s,\\
           \varnothing&\text{otherwise}.
       \end{cases}
\]

\topic{Full case}
For arbitrary $s\subseteq s'\subseteq \sites-P$ we have
\begin{equation}
          d_\phi(s,s')=d_g(P+s,P+s')-p .                       \label{eq:exactfull}
\end{equation}
This holds also on stationary pairs, without any
restriction on the order in which the sets $R,J,T$
are selected.
On a pure $U,T$ demand meeting $R$, the interval
$l_e$ is its $R$ sites, while $h_e$ consists of
its $P,T$ sites. The $P$ sites are never selected.
Thus \eqref{eq:local} is the activation of the
$T$ sites less the completion of the $R$ sites.
When it misses $R$ the ordinary selection price
already gives the activation of the $T$ sites
since a $P$ site stays at zero. A demand with
$P$ and active arguments, without $T$, has its
completion credit. Other demands are unchanged
or constant. In particular \eqref{eq:exactfull}
applies to the true full order.

\topic{Held case}
Consider steps and states of a local offer after
removing selections in $E\cup M$, possibly stopping
early. Include also the true offer, which avoids
these sites. If the distinguished step remains
it still selects the seed. Then
\begin{equation}
 \begin{split}
 d_g(W(s),W(s'))-p
    &\le d_{\phi^\circ}(s,s')-[v\in s]\rho\\
    &\le d_\phi(s,s').
 \end{split}                                                    \label{eq:restored}
\end{equation}
The first inequality is equality on the true
offer. The second follows from $\Phi(a)\le\rho$,
by optimality with the true hidden input, and is
equality on every actual step. To prove the first,
allocate the $\rho$ term to the hidden demands.

\begin{itemize}
\item Special demands give the exact changes
in \eqref{eq:heldprice} or the ordinary price.
Their prescribed selections survive removal
since they are in $R+J+C$, disjoint from $E+ D'$
and from $P$. On a demand seeing $U,J,O$ but
missing $T$, the prescribed $\lastgroup$ arguments can
only move last. Thus completion outside $P$
is the required saving. A hidden demand seeing
$R$ has the completion credit on $l_e$ and one
extra saving when the seed is old. Its $\lastgroup$
arguments all move last after restoration.
The other special demands have just the indicated
completion credit or zero, by the table in
Section~\ref{sec:prices}.
\item On a nonspecial demand missing $P$,
the price $g$ is ordinary. The substitution of
the seed gives the restored selected bits,
up to a constant on a demand contained in $D'$.
On a nonspecial demand meeting $P$ and contained
in $P+T$ the proof price stays constant. The local
charge is nonnegative, zero on the true offer.
\item The remaining nonspecial demands meeting
$P$ are hidden and miss $R$. Until the seed is
old the relative proof charge is nonpositive
and the local charge nonnegative. Both are zero
on the true offer. When the seed is old, every
displaced site is present. If some $\lastgroup$ argument
is still missing, it is a zero of a nonconstant
$a_e$. The $P$ arguments have become the old seed,
so the local mixed unit pays for the missing saving.
Otherwise the proof saves one. This includes the
case of a constant vector before normalisation,
when every $\lastgroup$ argument is displaced.
\end{itemize}

\subsubsection{Why the computed credit suffices}

On the true order each local step price is exactly
the relative price in $g$. Their maximum is $q$ by
Lemma~\ref{lem:shiftmin}. In the full case the
end is a saving by \eqref{eq:exactfull}. In the held
case the true local terminal price \emph{before}
subtracting $\Phi(a)$ is
\begin{equation}
     r=f(T)-p+\rho\ \le\ d(H,Y)-p\ \le\ q .                    \label{eq:beforecredit}
\end{equation}
Indeed $g(Y)=f(T)$ and every hidden demand pays
on the last step but is uncut at $Y$.
We need $r<\Phi(a)$.

If $D'=\varnothing$, then $\Phi(a)=\rho$ and
$f(T)<p$ by \eqref{eq:ranges}. Otherwise
$\Phi(a)<\rho$ by uniqueness of the protected
minimum. Apply \eqref{eq:arc-step} with $U$
as the old shore, the hidden collection and
$D'$ as the selection. This gives
\[
  f(U+D')-f(U)\le\Phi(a)-\rho<0,\qquad
  d(U,U+D')-f(U)\le\Phi(a).
\]
The movement is permitted in $D\cap O$. Insertion
at the attained position $P$ excludes a saving below
$q=q_U(P)$ by Lemma~\ref{lem:insert}, so $\Phi(a)\ge q$.
There cannot be equality. Connected $\lastgroup$ has an
ordinary edge from $D'$ to $C$, since $C$ contains
the seed. In its coordinate $\Phi(a)$ is one. Both
$\kappa$ and $p$ are zero in that coordinate, since all
of $\lastgroup$ moves together and lies on one side at every
gap used to compute $p$. Hence $q=\kappa-p$ is zero there.
This proves $r\le q<\Phi(a)$, as required.

\subsubsection{Intersecting a rival order with the required domain}

Consider a passing offer in the true class with
a sorted list no larger than the true one. Each
relative refined step is at most $q$. We apply
Lemma~\ref{lem:clip} with the same local price $\phi$
and $s_0=\varnothing$ throughout. Each time, stop
at the first saving after intersection. All movements
are permitted by heredity and \eqref{eq:localcover}.
The base in each application can contain unavailable
sites.

\topic{Intersect with $D$}
At base $D$ the increment for additions in $E$
dominates $b_E$. Ordinary unchanged demands give
equality by complementation. Every special demand
has $K_e\subseteq D$, hence nonnegative increment,
and meets $D$. A nonspecial demand changed by seed
substitution and meeting $E$ must be hidden and miss
$R$. Indeed $D'$ meets no demand seeing $T$,
and $\lastgroup$ is in $D$. Its exterior arguments are
replaced by the seed. The global credit stays
fixed. Thus no demand wholly in $E$ changes its
rule. Pressure at $\beta-f(J_0)>q$ and strictness
from the immutable $P_0$ give the projection,
with strict drops for changed upper ends.

\topic{Intersect with $\sites-M$}
For possible extra selections $x\subseteq x'\subseteq M\cap D$
at the base $F_1=\sites-M$ we have
\begin{equation}
 d_\phi(F_1+x,F_1+x')-\phi(F_1)=d(T+x,T+x')-f(T).
                                                               \label{eq:excludeP}
\end{equation}
In the full case $M=P$ and $F_1=L_*+T$.
Both increments vanish on demands missing $P$.
Within $P+T$ the ordinary rule is unchanged. For
a demand meeting $P,L_*$ but missing $T$, the low
slot is already complete and the high slot charges
just when some $P$ argument has been selected by
the end of the step. On a demand seeing $P,L_*,T$
both increments vanish. The physical demand stays
mixed, and any high slot already meets selected $T$.

In the held case every demand on which a selected
extra occurs is an unchanged ordinary charge on
arguments in $M+T$. Indeed no special trace permits
an extra. A nonspecial demand seeing $P$ is inside
$P+T$ or is hidden with no $R$. In the latter
case any $C$ argument would make all the $P,D'$
arguments forbidden ones. A demand meeting $D'$
cannot meet $T$. If it misses $P$ and is nonspecial,
any argument outside $D'$ would again make its
$D'$ arguments forbidden ones. Thus both bases
in \eqref{eq:excludeP} have identical bits on
every demand involved. The seed lies outside $M$.

In both cases we have fixedness for additions
at $T$ with some relative bound $h^\dagger>q$.
\begin{itemize}
\item In the full case put $X'=X_T$ and
$W^\dagger=\sites-Z_*$, the opposite auxiliary position
after the departure that crossed the allowance.
Use Lemma~\ref{lem:insert} with
\[
              q<h^\dagger=q_T(W^\dagger)\le \kappa-f(X')
\]
by \eqref{eq:q}.
\item In the held case take $h^\dagger=a_T>q$ by
\eqref{eq:ranges}. Inward from $T$, a first saving
requires the peak since $Y$ minimises from $Q$
through $Y$. Apply Lemma~\ref{lem:gaps}.
\end{itemize}
Every nonempty selection so reached has strictly
positive relative price by refinement, since $J$
is nonempty and stays outside $T+x$. This proves
the strict version of Lemma~\ref{lem:clip}.

\topic{In the full case intersect also with $C_{\max}-P$}
Use $F_1=C_{\max}-P$. For $a\subseteq a'\subseteq X'\cap D$,
\begin{align*}
 d_\phi(F_1+a,F_1+a')-\phi(F_1)
    &= d\big((X'-a')+U,(X'-a)+U\big)-f(X'+U)\\
    &\ge d(X'-a',X'-a)-f(X').
\end{align*}
The equality follows from \eqref{eq:exactfull} and
\eqref{eq:gright}. For the inequality intersect
the first step with $X'$ in \eqref{eq:meet}.
Use the last line for the comparison price. A
saving below $h^\dagger$ would give a deletion gain
at $X'$ with absolute refined steps below $\kappa$,
contradicting \eqref{eq:anchors}. Again $J$ stays
outside the sets compared. Lemma~\ref{lem:clip}
applies with strict price drops.

Now apply $W$ to the surviving passage. The
result is a gain in $g$ by \eqref{eq:exactfull}
or \eqref{eq:restored}, within the domain of
Lemma~\ref{lem:shiftmin}. The only possible
enlargement is at the distinguished step and
is permitted by \eqref{eq:localcover}. A step
remaining at exact relative refined price has
made no extra selection through its upper end.
It acquires exactly $P$ as old and, only on the
held distinguished step, $D'$ as moving.

\subsubsection{The single selection rule}

\begin{lemma}[Retention]\label{lem:select}
If the true offer is present, all winners in its
class have its complete local order.
\end{lemma}
\begin{proof}
For a winning offer, map the steps as above to
obtain a gain in $g$ on the domain of
Lemma~\ref{lem:shiftmin}. A step either disappears,
strictly improves in refined price relative to $p$,
or survives at the exact relative price. All true
steps are of the last kind.

On the combined collection of exact survivors and
true steps the map preserves and reflects key order.
The refined coordinate acquires $p$, and all the
steps restore $P$ as old, shifting the code by
$\sigma\nu(P)$. In the held case a distinguished
step additionally restores $D'$ as moving, where
these sites were locally future. In a comparison
of two distinguished steps the same digits change
in both. In comparing a distinguished step with
an ordinary one, the digits already differ at
the seed $v$, which is moving on the former and
future on the latter. Every site in $D'$ has
smaller index than $v$, by the choice of seed
and its protection. Thus the highest differing
digit is unchanged in either sign. No comparison
of codes is needed for a step that dropped in
refined price.

Compare the local lists from the largest remaining
key down. Whenever the current keys agree and the
winning step survives at its exact relative price,
cancel them. The real images of those keys agree.
If the winner runs out first, has a strictly smaller
current key, or loses that step to a drop or a
deletion, every remaining real key of the winner
is strictly smaller than the current real key of
the true order. Indeed exact survivors have this
property by the preceding paragraph and strict
ordering within a passage. The others drop in
refined price from at most the current true local
refined price, or disappear. This would strictly
improve the true gain, contrary to
Lemma~\ref{lem:shiftmin}. The winning list cannot
be larger locally, so the two lists coincide.
Injectivity and ordering by inclusion recover the
whole local passage.
\end{proof}

\subsubsection{What to keep}

For every offer tied for the minimum in its class,
keep only the order on $I$. Discard duplicates.
For any class, true or false, all minimising
lists encode the same extended order.
In the held case the ordered $I$ is obtained by
dropping the distinguished movement and removing a
prefix. In the full case take a consecutive portion,
reverse if the crossing was reversed, and remove
the last movement in the original orientation.
These conditions are enforced by the construction
of the offers. They give $O(n_{\rm s}^2)$ possible orders
per class. The sign, contact, seed and exit labels
are all tried afresh when needed.

Thus the true order on $I$ appears in the output
as soon as its true offer is made and survives
boundary screening. The number of distinct outputs
is bounded independently of how many offers entered
the comparison.

\subsection{The gain algorithm and its running time}\label{sec:table}

We give the algorithm for the remaining subproblem in
Corollary~\ref{cor:decision}. We first describe one round. The
induction proving that the desired entries occur in the table
uses the rank in~\eqref{eq:rank}. A separate argument bounds the
size of the table after an arbitrary round.

\begin{theorem}\label{thm:search}
The marked gain search of Definition~\ref{def:search}
has a deterministic polynomial-time algorithm.
\end{theorem}

\begin{proof}
\emph{One round of the algorithm.}

Perform the initial tests of Section~\ref{sec:instances}.
Construct the fixed contact list of
Section~\ref{sec:short}. Fix in advance the absolute
bounds in the component, exceptional data, splitting,
and violation estimates above, enlarging them if
necessary. They are effective constants. Each arises
by addition and multiplication of fixed bounds,
the displayed planar counts and the fixed numerical
ratios in \eqref{eq:constants}. In particular
Theorem~\ref{thm:uniform} never reuses a component
bound at a smaller depth to define that same bound
at the next depth. The assertions about bounded
guesses can be implemented by loops over subsets
or sequences up to the corresponding bounds.

Start with an empty table. Use $\floor{|A_0|^2/4}+1$
rounds. Each round reads only the preceding
table $\mathcal B$ and writes a new table
$\mathcal B'$ of ordered proper prefixes.
Carry out the following operations.

\begin{enumerate}
\item Include the empty order in $\mathcal B'$.
Form new nonempty prefixes by \eqref{eq:transition}
from pairs of entries in $\mathcal B$. For these
form proposals by trying both signs, the listed
contacts, seeds and all stated incidence choices.
Require the prescribed formats, in particular
disjoint ordered movements.

\item For each new proposal read the held auxiliary
order as in Lemma~\ref{lem:read}, trying the records
obtained by expanding the entries of $\mathcal B$.
Use every stopping choice, including
the empty one. Try the held offers. Also try
all listed full contacts to recover $\lastgroup$ as in
Lemma~\ref{lem:visible}, and read both full
auxiliary orders. Try the two orientations and
all pairs of stopping choices with at least one
opposite departure. Form the extended proposals
and the sources of \eqref{eq:active}. None of
these loops tests the inequalities between the
unknown allowances.

\item Form the proposed boundaries \eqref{eq:omega}
with all stated breaks. Pool the sources. For each
threshold guess run the component tests of
Section~\ref{sec:words} against all these sources.
Apply the pairwise deletion of Section~\ref{sec:count}
using the passing families. Keep the surviving boundary
descriptions.

\item At each surviving boundary try the common
data of Section~\ref{sec:prices}. In the held case
compute the distinguished movement and the vector
$a$ on each offer by Lemma~\ref{lem:displace}.
Include $a$ and $L(b)$ in the class. Compare the whole
sorted lists within each class. Add the underlying
orders on $I$ of all minimisers to $\mathcal B'$,
discarding duplicates as in Section~\ref{sec:retain}.
\end{enumerate}

At the end of the round replace $\mathcal B$ by
$\mathcal B'$. All trials use the original graph
and permission tests. False guesses can be present
in the table. If data are ill-formed, a predicted
component or run bound fails, or a required trial
cannot be made, omit that trial. Keep all proposals tied
for the final minimum in each class. Elsewhere
resolve any remaining choices deterministically.

\topic{Correctness}

We claim that after round $i$ the table contains
the ordered proper prefix of every requested crossing
of rank \eqref{eq:rank} at most $i$. We regenerate
even the orders proved present in earlier rounds.

For the induction take such a crossing. If its
proper prefix is empty the first step suffices.
Otherwise the two crossings of Lemma~\ref{lem:cross}
are requested in the same reference on strictly
fewer moving sites. Thus the previous table supplies
both inputs to \eqref{eq:transition}. The auxiliary
readings need the orders for base departures in
references with at most $m-b$ free sites.
By \eqref{eq:rank} these are available as well.

The transition and coverage arguments of
Section~\ref{sec:orders} produce the actual offer
and its source before screening. The true boundary
survives by Lemma~\ref{lem:safe} and
Theorem~\ref{thm:words}. By Lemma~\ref{lem:select}
the actual offer is one of the minimisers in its
class. Its underlying order therefore appears in
the new table. This proves the induction.

After the final round expand the entries into
records of the original sign and try them directly
from $P_0$ up to $\sites$.
Use the seed component after deleting the listed
last contact. Check the original permission, actual
affordability of all steps, and the strict saving.
Return any passage so verified, and otherwise
report absence. If a solution exists, the canonical
first gain satisfies the cap by Lemma~\ref{lem:gaps}
and is recovered on its true record. An accepted
passage is always valid independently of the guesses.

\topic{Running time}

Let $N_1$ bound the size of the original numerical
instance, including the drawing, demand incidences,
original integer weight sum and marked name list.
These are polynomial in the original graph size
with absolute exponents. Individual records,
proposals and orders use polynomially many bits.
The refined prices, signed keys and the min-cut
calculations for representatives all use polynomial
bit lengths. No loop ranges over all edge vectors
or site codes.

Recall that $n_{\rm s}=|\sites|$. Let $M=|\mathcal B|$ be the number
of entries in the preceding table. The work in a round is
polynomial in $N_1,M$. Each of $M^2$ pairs gives
a bounded product of fixed lists and component
calculations. A reading scans the table at most
$n_{\rm s}+1$ times and emits at most $n_{\rm s}+1$ choices,
including a possible final unsuccessful scan.
Each scan expands each entry by only a fixed
polynomial factor. Only a bounded number of readings
and prefix indices
are combined per trial. Pooling, component tests,
pairwise comparisons and minimisation are
polynomial in the input and generated size.

The key point is the stronger size bound on the
output. Boundary descriptions after the two
deletions have a polynomial bound in $N_1$ alone
by Section~\ref{sec:count}. For the remaining
class data use fixed contact lists, bounded
incidence data, $L(b)$ and the polynomial
bound for $a$ of Lemma~\ref{lem:displace}. Each class
gives only one minimising order and therefore at
most $O(n_{\rm s}^2)$ underlying ordered prefixes.
There is just one empty order. Consequently
$|\mathcal B'|$ is bounded by a fixed polynomial
in $N_1$ independent of $M$. The same bound applies at every round. As the number of rounds
is quadratic, the total running time is polynomial.
\end{proof}

\section{The treewidth algorithm}\label{sec:result}

\subsection{The decision algorithm}

We summarise the algorithm for a triconnected piece at threshold
$K\ge10\,000$. The disk tree occurs only in the proof of correctness.
For the algorithm we use the carving of the medial graph.

\begin{enumerate}
\item Test for a carving tree of the medial graph with
      edge cut sizes at most $2K$. On failure return
      $\tw(G)\ge K$. Build the bags from the
      successful tree.
\item Starting with all bags of size above $K$, perform
      the replacements of Section~\ref{sec:outer}.
      For each final candidate $W$ with its chosen
      representatives, construct the partitions
      of Section~\ref{sec:pins} and the names of Section~\ref{sec:rules}.
      Initialise
      marks for this candidate and close the rules.
\item While there is no conflict at this candidate, scan the
      unmarked names. For each such ${\mathcal N}$ and each $t_0$,
      find the minimum in \eqref{eq:terminal} if feasible.
      Retain only those $Z$ which are low disks and are
      not direct, as in Section~\ref{sec:progress}. For each survivor
      $Z$ start with $P=\sites-Z$.
      \begin{enumerate}
      \item While $P\ne \sites$, ask for a gain with steps
            strictly below $\mathfrak b$. On failure skip this $Z$.
            Otherwise intersect the gain with its interval
            minimum and advance $P$ to that minimum.
      \item When $P=\sites$, check the reversed certificate
            and mark ${\mathcal N}$. Close the rules and restart
            step 3 with the new marks.
      \end{enumerate}
      If the scan finishes without a success, return
      $\tw(G)\ge K$. A conflict ends work at this
      candidate and sends the algorithm to the next candidate.
\item After exhausting the candidates return $\tw(G)<K$.
\end{enumerate}

In Step~3 a successful scan marks ${\mathcal N}$ directly. Its member
$Z$ has been proved losing, so this is sound by
\eqref{eq:name}. The more general marking procedure of
Theorem~\ref{thm:outer} works too. Each success consumes
one unmarked name, and a failed scan excludes every
progress passage by Theorem~\ref{thm:terminal}.

\subsection{Constructing a tree decomposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We return to the original input graph $G$, with $n=|V(G)|$.
Theorem~\ref{thm:search} and Corollary~\ref{cor:decision} give
a polynomial-time decision algorithm. The reduction of
Section~\ref{sec:outer} gives polynomially many pieces. Each has
a medial graph of linear size. The weight sums, the number of
choices of representatives made by the algorithm and the number
of names for each such choice are polynomial in $n$. In particular,
the exponent in Lemma~\ref{lem:pins} is independent of $K$.
We can now find $\tw(G)$ by binary search on the threshold.

It remains to construct a decomposition. There is a difficulty with
the usual self-reduction. Eliminating a vertex makes its neighbours
a clique, and the resulting graph may no longer be planar.
We use the planar self-reduction of~\cite[Lemmas~2.4 and~2.5]{VZ}.
We give the details to make clear that all calls to the decision
algorithm are on planar graphs.

For an edgeless graph use singleton bags joined in a path, with
the empty graph handled as in Section~\ref{sec:outer}. Let the
optimum be $k\ge1$. After eliminating the vertices of a set $S$,
the filled graph on the remaining vertices is obtained by making
the neighbours of each component of $G[S]$ a clique. Indeed,
two remaining vertices are adjacent exactly when they were joined
by a path with all internal vertices in $S$. This follows by
induction on $|S|$, by concatenating paths at the last eliminated
vertex.
At each stage try vertices of current degree at most
$k$ until the next filled graph still has treewidth
at most $k$. To see that some trial succeeds, consider
a tree decomposition of width at most $k$ with as few
bags as possible. Take a vertex exclusive to a leaf bag,
or any vertex if there is just one bag. Such a vertex
exists since a leaf bag contained in its neighbour could
be removed. All neighbours of the chosen vertex lie in
that bag. Deleting the vertex from the bag leaves a
decomposition covering every edge added by its elimination.
The neighbours of the component just formed by
eliminating the trial vertex are exactly its current
neighbours, by the description of the filled graph.
The newly formed component therefore has at most
$k$ neighbours in every trial, and each previous
component not merged retains the bound.

For each trial contract every eliminated component
in the original graph and simplify. Replace a contracted
vertex with $m>0$ neighbours by an $m$-column grid of
$k+2$ rows, attaching one neighbour per column on the
first row in cyclic order. Delete contracted vertices
without neighbours. This is planar and has $O(kn)$
vertices since the sum of the degrees is $O(n)$.
Figure~\ref{fig:grid} illustrates the construction.
A decomposition for the filled graph extends from a
bag containing the neighbourhood clique, exchanging
successive rows one vertex at a time starting with the
neighbours as row zero. In each column introduce the new
vertex before forgetting the old one. This covers the edges
between rows, and each whole row appears together in a
bag. Added bags have size at most $m+1$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\foreach \i in {1,...,4}{
 \draw (1.05,-1.55)--(\i*.7-.7,0);
 \node[site,label=above:$v_{\i}$] at (\i*.7-.7,0) {};
}
\node[point,label=below:$C$] at (1.05,-1.55) {};
\draw[-{Stealth[length=2.3mm]}] (3,-1.35)--(4.6,-1.35);
\begin{scope}[xshift=5.45cm]
\foreach \i in {0,...,3}{
 \draw (\i,0)--(\i,-2.95);
 \pgfmathtruncatemacro{\lab}{\i+1}
 \node[site,label=above:$v_{\lab}$] at (\i,0) {};
}
\foreach \r in {1,...,6}{
 \draw (0,-.55-.4*\r)--(3,-.55-.4*\r);
 \foreach \i in {0,...,3}\node[point] at (\i,-.55-.4*\r) {};
}
\draw[decorate,decoration={brace,amplitude=4pt}] (3.3,-.95)--(3.3,-2.95)
 node[midway,right=6pt] {$k+2$ rows};
\end{scope}
\end{tikzpicture}
\caption{Replacing a contracted component $C$ by a grid for $m=k=4$.
A bag separating two columns would have to meet all six rows.}
\label{fig:grid}
\end{figure}

Conversely, in any decomposition of width at
most $k$ the subtrees of any two distinct columns
of the same grid intersect.
Otherwise every row subtree would contain the path
between them, forcing some bag to meet $k+2$ disjoint
rows. Replace column vertices by their attached neighbour
in every bag. The attachment edges give connected
occurrences, and the column intersections supply
every clique edge. This proves equivalence for the
test at $K=k+1$. At most $n(n+1)/2$ trials are needed.
Undo accepted eliminations in reverse, attaching each
vertex with its recorded neighbours to a bag containing
that clique. Such a bag exists by the tree Helly
property. Each new bag has size at most $k+1$ and
contains the required edges at that stage of the
reconstruction. The planar decision instances have
polynomial size.
This preserves the claimed total time.
\end{proof}

\clearpage
\appendix
\section{Treewidth and brambles}\label{app:bramble}

We give Mazoit's proof~\cite{mazoitduality} of the duality theorem
of Seymour and Thomas~\cite{st93}. See also Bellenbaum and
Diestel~\cite{bd} for a proof using a related separation argument.

\begin{proof}[Proof of Theorem~\ref{thm:bramble}]
By Section~\ref{sec:bramble} every bramble is met by some bag.
Conversely, suppose that $G$ has no tree decomposition in which
all bags are small, i.e., of size at most $K$. A \emph{partial
decomposition} has at least one small bag and all large bags at
leaves. Each large leaf bag $X_i$ has a small neighbour $X_j$.
The vertices of the \emph{flap} $X_i-X_j$ occur only at $i$,
and its external neighbourhood lies in $X_j$. Every partial decomposition has a flap.

Consider two partial decompositions with flaps $A,B$ that do
not touch. Let $S$ be a smallest set meeting every path from $A$
to $B$, including paths with an end in $S$. Since $N(A)$ suffices,
$|S|\le K$. Let $L$ be the union of $S$ and the components
of $G-S$ meeting $A$, and put $R=(V(G)-L)\cup S$. By Menger's
theorem there are $|S|$ vertex-disjoint paths from $A$ to $B$.
Each contains exactly one vertex of $S$. For $s\in S$, let $P_s$
be the part of its path from $A$ to $s$. All vertices of $P_s$
other than $s$ are in $L-S$.

Take the decomposition with flap $A$, intersect its bags with $R$,
and add each $s\in S$ along the tree path from a bag containing
$s$ to the leaf of $A$. No bag increases in size. Indeed, the
nodes whose original bags meet $P_s$ induce a subtree containing
both ends of this tree path. Any bag newly receiving $s$ has
therefore lost a vertex of $P_s$, and the vertices lost for
different $s$ are distinct. At the leaf of $A$ we can now reduce
the bag to $S$, since every other remaining vertex there also
occurs in the adjacent bag. All remaining flaps are contained in
old flaps other than $A$. This gives a decomposition of $G[R]$.
Interchanging the roles of the two decompositions and using the
other parts of the disjoint paths gives a decomposition of $G[L]$
with a leaf bag $S$. Join the two leaf bags $S$. The result is a
partial decomposition of $G$ in which each flap is contained in
a flap of one of the original decompositions other than its chosen
flap.

Take an inclusion-minimal family $\mathcal B$ of flaps that is
upward closed among flaps and contains a flap of every partial
decomposition. The family of all flaps has both properties. If two members do not touch, take inclusion-minimal
members $A$ and $B$ contained in them. Removing $A$ preserves
upward closure, so there is a partial decomposition whose only
flap in $\mathcal B$ is $A$. Similarly we find one for $B$.
Combining them as above gives a partial decomposition with no
flap in $\mathcal B$, a contradiction.

Finally, for each set $S$ of at most $K$ vertices, take $S$ as
a central bag and attach $C\cup N(C)$ as a leaf bag for each
component $C$ of $G-S$. Some flap is in $\mathcal B$, and every
flap of this decomposition is such a component $C$. Thus the
connected members of $\mathcal B$ form a bramble of order
greater than $K$.
\end{proof}

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{2pt}

\bibitem{amnt}
O.~Amini, F.~Mazoit, N.~Nisse and S.~Thomass\'e.
\href{https://doi.org/10.1016/j.disc.2009.04.033}{Submodular partition functions.}
\emph{Discrete Mathematics} 309 (2009), 6000--6008.

\bibitem{acp}
S.~Arnborg, D.~G. Corneil and A.~Proskurowski.
\href{https://doi.org/10.1137/0608024}{Complexity of finding embeddings in a $k$-tree.}
\emph{SIAM Journal on Algebraic and Discrete Methods} 8 (1987), 277--284.

\bibitem{bd}
P.~Bellenbaum and R.~Diestel.
\href{https://doi.org/10.1017/S0963548302005369}{Two short proofs concerning tree-decompositions.}
\emph{Combinatorics, Probability and Computing} 11 (2002), 541--547.

\bibitem{bs}
D.~Bienstock and P.~D. Seymour.
\href{https://doi.org/10.1016/0196-6774(91)90003-H}{Monotonicity in graph searching.}
\emph{Journal of Algorithms} 12 (1991), 239--245.

\bibitem{bod}
H.~L. Bodlaender.
\href{https://doi.org/10.1137/S0097539793251219}{A linear-time algorithm for finding tree-decompositions of small treewidth.}
\emph{SIAM Journal on Computing} 25 (1996), 1305--1317.

\bibitem{cubic}
H.~L. Bodlaender, \'E.~Bonnet, L.~Jaffke, D.~Knop, P.~T. Lima, M.~Milani\v{c}, S.~Ordyniak, S.~Pandey and O.~Such\'y.
\href{https://doi.org/10.37236/13205}{Treewidth is NP-complete on cubic graphs.}
\emph{Electronic Journal of Combinatorics} 32(3) (2025), \#P3.36.

\bibitem{bjt}
H.~L. Bodlaender, L.~Jaffke and J.~A. Telle.
\href{https://doi.org/10.1007/s00224-021-10030-3}{Typical sequences revisited --- computing width parameters of graphs.}
\emph{Theory of Computing Systems} 67 (2023), 52--88.

\bibitem{bk}
H.~L. Bodlaender and T.~Kloks.
\href{https://doi.org/10.1007/3-540-54233-7_162}{Better algorithms for the pathwidth and treewidth of graphs.}
In \emph{ICALP 1991}, Lecture Notes in Computer Science 510, 544--555.

\bibitem{bk06}
H.~L. Bodlaender and A.~M.~C.~A. Koster.
\href{https://doi.org/10.1016/j.disc.2005.12.017}{Safe separators for treewidth.}
\emph{Discrete Mathematics} 306 (2006), 337--350.

\bibitem{bmt}
V.~Bouchitt\'e, F.~Mazoit and I.~Todinca.
\href{https://doi.org/10.1016/S0012-365X(03)00230-9}{Chordal embeddings of planar graphs.}
\emph{Discrete Mathematics} 273 (2003), 85--102.

\bibitem{bt}
V.~Bouchitt\'e and I.~Todinca.
\href{https://doi.org/10.1137/S0097539799359683}{Treewidth and minimum fill-in: grouping the minimal separators.}
\emph{SIAM Journal on Computing} 31 (2001), 212--232.

\bibitem{cdo}
E.~W. Chambers, A.~de Mesmay and T.~Ophelders.
\href{https://doi.org/10.1137/1.9781611975031.73}{On the complexity of optimal homotopies.}
In \emph{Proceedings of the 29th Annual ACM--SIAM Symposium on Discrete Algorithms (SODA 2018)}, 1121--1134.

\bibitem{cks}
C.~Chekuri, S.~Khanna and F.~B. Shepherd.
\href{https://doi.org/10.1145/1060590.1060618}{Multicommodity flow, well-linked terminals, and routing problems.}
In \emph{STOC 2005}, 183--192.

\bibitem{do}
R.~Diestel and S.~Oum.
\href{https://doi.org/10.1007/s00493-019-3798-5}{Tangle-tree duality: in graphs, matroids and beyond.}
\emph{Combinatorica} 39 (2019), 879--910.

\bibitem{dpbf}
F.~Dorn, E.~Penninkx, H.~L. Bodlaender and F.~V. Fomin.
\href{https://doi.org/10.1007/s00453-009-9296-1}{Efficient exact algorithms on planar graphs: exploiting sphere cut decompositions.}
\emph{Algorithmica} 58 (2010), 790--810.

\bibitem{ft}
F.~V. Fomin and D.~M. Thilikos.
\href{https://doi.org/10.1002/jgt.20121}{New upper bounds on the decomposability of planar graphs.}
\emph{Journal of Graph Theory} 51 (2006), 53--81.

\bibitem{gktz}
A.~Grigoriev, Y.~Kobayashi, H.~Tamaki and T.~C. van der Zanden.
\href{https://doi.org/10.4230/LIPIcs.IPEC.2025.21}{A polynomial delay algorithm generating all potential maximal cliques in triconnected planar graphs.}
In \emph{20th International Symposium on Parameterized and Exact Computation (IPEC 2025)}, LIPIcs 358, 21:1--21:17.

\bibitem{gutamaki}
Q.-P. Gu and H.~Tamaki.
\href{https://doi.org/10.1145/1367064.1367070}{Optimal branch-decomposition of planar graphs in $O(n^3)$ time.}
\emph{ACM Transactions on Algorithms} 4(3) (2008), Article 30.

\bibitem{ht}
J.~E. Hopcroft and R.~E. Tarjan.
\href{https://doi.org/10.1137/0202012}{Dividing a graph into triconnected components.}
\emph{SIAM Journal on Computing} 2 (1973), 135--158.

\bibitem{htplanar}
J.~E. Hopcroft and R.~E. Tarjan.
\href{https://doi.org/10.1145/321850.321852}{Efficient planarity testing.}
\emph{Journal of the ACM} 21 (1974), 549--568.

\bibitem{jin}
C.~Jin, M.~Purohit, Z.~Svitkina, E.~Vee and J.~R. Wang.
New tools for peak memory scheduling.
Preprint, \href{https://arxiv.org/abs/2312.13526}{arXiv:2312.13526}, 2023.

\bibitem{la}
J.~Lagergren and S.~Arnborg.
\href{https://doi.org/10.1007/3-540-54233-7_161}{Finding minimal forbidden minors using a finite congruence.}
In \emph{ICALP 1991}, Lecture Notes in Computer Science 510, 532--543.

\bibitem{lawler}
E.~L. Lawler.
\href{https://doi.org/10.1002/net.3230030306}{Cutsets and partitions of hypergraphs.}
\emph{Networks} 3 (1973), 275--285.

\bibitem{lmt}
L.~Lyaudet, F.~Mazoit and S.~Thomass\'e.
\href{https://doi.org/10.1016/j.ejc.2009.09.004}{Partitions versus sets: a case of duality.}
\emph{European Journal of Combinatorics} 31 (2010), 681--687.

\bibitem{mazoit}
F.~Mazoit.
\href{https://doi.org/10.1016/j.disc.2005.12.007}{Listing all the minimal separators of a 3-connected planar graph.}
\emph{Discrete Mathematics} 306 (2006), 372--380.

\bibitem{mazoitduality}
F.~Mazoit.
A simple proof of the tree-width duality theorem.
Preprint, \href{https://arxiv.org/abs/1309.2266}{arXiv:1309.2266}, 2013.

\bibitem{murota}
K.~Murota.
\href{https://doi.org/10.1137/1.9780898718508}{Discrete convex analysis.}
SIAM, Philadelphia, 2003.

\bibitem{op}
T.~Ophelders and S.~Parsa.
\href{https://doi.org/10.4230/LIPIcs.SoCG.2022.55}{Minimum height drawings of ordered trees in polynomial time: homotopy height of tree duals.}
In \emph{SoCG 2022}, LIPIcs 224, 55:1--55:16.

\bibitem{gm10}
N.~Robertson and P.~D. Seymour.
\href{https://doi.org/10.1016/0095-8956(91)90061-N}{Graph minors. X. Obstructions to tree-decomposition.}
\emph{Journal of Combinatorial Theory, Series B} 52 (1991), 153--190.

\bibitem{st93}
P.~D. Seymour and R.~Thomas.
\href{https://doi.org/10.1006/jctb.1993.1027}{Graph searching and a min-max theorem for tree-width.}
\emph{Journal of Combinatorial Theory, Series B} 58 (1993), 22--33.

\bibitem{ratcatcher}
P.~D. Seymour and R.~Thomas.
\href{https://doi.org/10.1007/BF01215352}{Call routing and the ratcatcher.}
\emph{Combinatorica} 14 (1994), 217--241.

\bibitem{thomas}
R.~Thomas.
\href{https://doi.org/10.1016/0095-8956(90)90130-R}{A Menger-like property of tree-width: the finite case.}
\emph{Journal of Combinatorial Theory, Series B} 48 (1990), 67--76.

\bibitem{vdzone}
T.~C. van der Zanden.
Computing the treewidth of planar graphs in time $2^{O(\sqrt n\log\log n)}$.
Preprint, \href{https://hexagonmath.org/2612.00702v1}{Hexagon 2612.00702v1}, December 2026.

\bibitem{vdz}
T.~C. van der Zanden.
Computing the treewidth of planar graphs in time $2^{O(\sqrt n)}$.
Preprint, \href{https://hexagonmath.org/2612.00702v2}{Hexagon 2612.00702v2}, December 2026.

\bibitem{VZ}
T.~C. van der Zanden.
A polynomial-time approximation scheme and a $2^{O(n^{1/4}\log n)}$-time algorithm for treewidth on planar graphs.
Preprint, \href{https://hexagonmath.org/2612.01494v2}{Hexagon 2612.01494v2}, December 2026.

\end{thebibliography}
\end{document}